\documentclass[10pt,a4paper,twoside]{article}
\usepackage[hmargin=18.5mm,vmargin=18mm,headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\title{Explicit count for the representations of $N$ as a sum\\ of three distinct odd primes exceeding $N/1000$}
\author{Tianze Wang and Xiaodong Zhao}
\date{}
\newcommand{\authormail}{zhaoxiaodong@hnas.ac.cn}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}\vskip 10pt
    {\large\@author\par}%
  \endgroup\vskip 11pt}
\renewenvironment{abstract}
  {\centerline{\small\bfseries Abstract}\vskip 4pt
   \list{}{\leftmargin=1.65em\rightmargin=\leftmargin
           \topsep=0pt\parsep=0pt}\item\relax\small\noindent\ignorespaces}
  {\endlist}
\def\ps@paper{%
  \def\@evenhead{\hfil\small\scshape\@author\hfil}%
  \def\@oddhead{\hfil\small\scshape Ternary Goldbach representations with a lower cutoff\hfil}%
  \def\@evenfoot{\hfil\thepage\hfil}\let\@oddfoot\@evenfoot}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-2.6ex plus -0.9ex minus -.2ex}{1.25ex plus .2ex}%
  {\centering\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.1ex plus -.8ex minus -.2ex}{.85ex plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex plus -.5ex minus -.1ex}{.65ex plus .2ex}%
  {\normalfont\normalsize\itshape}}
\def\@seccntformat#1{\csname #1prefix\endcsname\csname the#1\endcsname.\enspace}
\def\@biblabel#1{#1\hfil}
\renewcommand*\l@section[2]{%
  \addpenalty{\@secpenalty}\vskip1.5pt
  {\bfseries\@dottedtocline{1}{0em}{1.9em}{#1}{#2}}}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.9em}{2.65em}}
\renewcommand{\tableofcontents}{%
  \par\vspace{11pt}\centerline{\normalsize\bfseries Contents}\vspace{3pt}%
  \begingroup\leftskip=1.65em\rightskip=1.65em
  \fontsize{10}{11.15}\selectfont
  \@starttoc{toc}\endgroup}
\makeatother
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{hidelinks,bookmarksnumbered=true,bookmarksopen=false,
  bookmarksdepth=3,pdftitle={Counting representations of N as a sum of three distinct odd primes exceeding N/1000},
  pdfauthor={Tianze Wang and Xiaodong Zhao},
  pdfsubject={Quantitative estimates for the ternary Goldbach problem},
  pdfkeywords={ternary Goldbach problem, circle method, exponential sums, large sieve}}
\newtheoremstyle{result}{5pt plus 1pt minus 1pt}{5pt plus 1pt minus 1pt}%
  {\itshape}{}{\normalfont\scshape}{.}{.55em}{}
\theoremstyle{result}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{observation}{8pt}{8pt}{}{}{\normalfont\scshape}{.}{.55em}{}
\theoremstyle{observation}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\begin{document}
\setlength{\abovedisplayskip}{3.1pt plus 1.5pt minus 1.6pt}
\setlength{\belowdisplayskip}{3.1pt plus 1.5pt minus 1.6pt}
\setlength{\abovedisplayshortskip}{1.5pt plus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 1.8pt minus 1.5pt}
\setlength{\jot}{1.45pt}
\maketitle
\begin{abstract}
We prove that the number of the ordered representations $N=p_1+p_2+p_3$
by pairwise distinct odd primes with $p_i\ge N/1000$ exceeds $cN^2/(\log N)^3$ for each odd integer 
$N\ge(14/5)e^l$, with $(l,c)=(70,1/40),(93,1/30),(850,0.04102)$, unconditionally.
We then give a genuine proof for odd Goldbach conjecture that every odd integer $N>5$ is a sum of three primes.
We use a common scale for all three exponential sums, sharpen the
large sieve over a restricted range of denominators and differentiate
an integral with a moving endpoint. An upper-bound sieve is used to control
the loss from small summands uniformly in $N$. Cyclic averaging
then converts the weighted lower bound into a count.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\tableofcontents

\section{Introduction}
We consider in this paper the explicit count for the representations of an odd integer by three distinct primes,
with the same lower cutoff on each summand as Liu and Wang \cite[(3.9)]{LW} in their logarithmically weighted sum.

For odd $N>3$ let $R_{\rm odd}(N)$ count ordered triples of odd
primes of sum $N$. Let $R_{\rm dist}(N)$ count those with pairwise
distinct entries and $R_{\rm cut}(N)$ those with both distinct entries
and $\min_i p_i\ge N/1000$. All logarithms are natural throughout the paper. Put
\[
 x={5N}/{14},\quad L=\log x.
\]
\begin{theorem}\label{thm:analytic}
Let $N_A=\frac{14}5 e^{70}$. Then for every odd integer $N\ge N_A$ we have
\begin{equation}\label{eq:ordinary-count}
 R_{\rm cut}(N)>cN^2(\log N)^{-3},
\end{equation}
where $c=0.02505>1/40$ if $70\le L<93$, $c=0.03348>1/30$ if $93\le L<850$, and $c=0.04102>1/25$ if $L\ge850$. 
Without the lower cutoff, we have $R_{\rm dist}(N)>cN^2(\log N)^{-3}$ with $c$ replaced by $0.02506$,
$0.03369$ and $0.04121$, respectively, in these ranges.
\end{theorem}
Each unordered triple counted here has six orderings. The three
fractional bounds in \eqref{eq:ordinary-count} therefore give
$1/240,1/180,1/150$ for unordered triples with the same cutoff.

The strategy is as follows. We first allow repetitions and estimate the weighted sum
\begin{equation}\label{eq:weight-main}
 W_{\rm odd}(N)=\sum_{\substack{p_1+p_2+p_3=N\\ p_i\ {\rm odd\ primes}}}
 \eta_+(p_1/x)\eta_+(p_2/x)\eta_*(p_3/x)\prod_{i=1}^3\log p_i ,
\end{equation}
with the weights of Section~\ref{sec:setup}. We impose the cutoff
before removing the weights. For large $L$ a direct estimate for
the loss would grow like $\log N$ after division by $x^2$.
Section~\ref{sec:finish} replaces it by a uniform bound using a
Selberg sieve on pairs of integers. The remaining set is invariant under cyclic
permutations, which allows us to bound the mean of three products
in place of the product of three suprema.

\vskip 0.2cm
The problem goes back to Goldbach's letter to Euler of 7 June 1742
\cite{Goldbach}. Following Liu and Wang \cite[pp.~133--134]{LW},
call $V\ge9$ a \emph{Vinogradov bound} if $R_{\rm odd}(N)>0$ for
every odd integer $N\ge V$. The target is $V=9$.
Hardy and Littlewood \cite{HL} obtained an asymptotic formula in 1923
under the generalized Riemann hypothesis (GRH). Vinogradov
\cite{VinNote,Vin} removed this hypothesis in 1937. The asymptotic
formula in \cite[p.~194]{Vin} left the threshold unspecified.
Liu and Wang \cite[p.~133]{LW} record $3^{3^{15}}$.
Borozdkin \cite{Bor} announced $\exp(\exp(16.038))$ in 1956
(see \cite[\S1.1]{H}). For three primes Chen and Wang obtained
$\exp(\exp(11.503))$ in 1989 \cite{CW89}, with a subsequent note
\cite{CW91}, and $\exp(\exp(9.715))$ in 1996 \cite{CW96}.
Saouter \cite{Saouter} checked the three-prime assertion from $7$
to $10^{20}$ for odd integers. Such a representation may use
$2+2+(N-4)$ when $N-4$ is prime. For three odd primes Liu and Wang
\cite[Theorem~1]{LW} proved in 2002 that $V=e^{3100}$ suffices.

Deshouillers, Effinger, te Riele and Zinoviev \cite{DERZ} announced
the existence theorem under GRH. Helfgott \cite{Hproof,H} combined
the circle method with finite verification. The analytic argument
of \cite[Ch.~14]{H} reaches $10^{27}$, with corrections to intermediate
estimates discussed below. Our starting point $N_A\simeq7.04323\cdot10^{30}$
is larger but still within the range of Helfgott and Platt \cite{HP}.
We use their verification only for the following consequence. 

\begin{corollary}\label{cor:complete}
Every odd integer $N>5$ is a sum of three primes.
\end{corollary}
\vskip 0.2cm
Write $s=\log N$, $\mathcal G(N)=(s/\log(N/3))^3$ and
$\Delta(N)=3s^3/N$. Put
\[\mathcal D(N)={s^3}N^{-2}R_{\rm dist}(N),\qquad
 \mathcal D_{\rm cut}(N)={s^3}N^{-2}R_{\rm cut}(N).
 \] 
As shown in Section~\ref{sec:finish}, a lower
bound $bN^2$ for an ordered odd-prime sum with weight $\prod_i\log p_i$
gives $b\mathcal G(N)-\Delta(N)$ for the normalized distinct count
with the same cutoff. We use this conversion to compare the constants.

For $s\ge3100$, Liu and Wang \cite[(3.9), p.~174]{LW} obtain
$I(N)\ge0.03N^2$ with $p_i\ge N/1000$. Their unrounded difference
is $0.5437-0.5033(1.001102)=0.0398453634$ before the prime-power
correction. We record two deductions retaining the cutoff in Parseval's
identity. In \cite[(3.8)--(3.12), Lemma~4.3 and p.~174]{LW}
let $S(\alpha)=\sum_{0.001N\le n\le N}\Lambda(n)e(n\alpha)$.
Their major integral is at least $0.5437N^2$ and
$|S(\alpha)|\le0.5033N/s$ on the complement.
The cutoff in the expansion of $S^3$ applies to $n=p^j$.
By Lemma~\ref{lem:elementary-primes}, proper powers contribute at most
$3Ns^2(\psi(N)-\theta(N))\le27N^{3/2}s^2$.
Since $0.001N$ is nonintegral, Parseval gives
$\|S\|_2^2\le s(\psi(N)-\psi(0.001N))$. Hence
\[
 I(N)/N^2\ge0.5437-0.5033\,\frac{\psi(N)-\psi(0.001N)}N
                   -27s^2e^{-s/2}.
\]
First, $\theta(N)<1.001102N$ as on p.~174 of \cite{LW} and
$\psi(N/1000)\ge0.00092N$ by Lemma~\ref{lem:elementary-primes}.
Restoring prime powers at the upper endpoint gives a quotient at most
$1.000182+9/\sqrt N$, hence a lower bound
$0.0403083994-(27s^2+4.5297)e^{-s/2}$ for $I(N)/N^2$.
Second, $|\psi(t)/t-1|\le6.95\cdot10^{-9}<10^{-8}$ for $t\ge e^{46}$
\cite[Theorem~2 and the paragraph following (1.3)]{BKLNW}.
Applying the weaker $10^{-8}$ at both endpoints gives a quotient
at most $0.99900001001$. These estimates yield, respectively,
$\mathcal D_{\rm cut}(N)>0.04030$ and $>0.04090$ since $\mathcal G\ge1$
and $(27s^2+5)e^{-s/2}+3s^3e^{-s}<10^{-6}$ by decrease from $s=100$.

Even retaining the logarithmic gain and dropping the subtracted
errors, the second lower-bound expression is bounded above by
\[
 (0.5437-0.5033\cdot0.99900001001)
 \left(\frac{3100}{3100-1.099}\right)^3<0.04095 ,
\]
as $\log3<1.099$. Theorem~\ref{thm:analytic} gives $0.04102$
with the same restriction from $s=850+\log(14/5)$ onwards.
This compares two explicit deductions, without optimizing the earlier method.

Write $h=\eta_2*_M\phi$. Both choices use $\eta_+$ with $H=200$.
Helfgott \cite[(14.3), (14.15), (14.21) and \S14.4]{H} takes
$h(49t)$ as third weight and $x=\alpha_H N$, where
$\alpha_H=(2+9/(196\sqrt{2\pi}))^{-1}$. We use $h(t)$ and $x=5N/14$.
If the odd-prime sum is at least $bN^2$, $b>0$, and $P>0$ bounds the
cyclic mean of the absolute weight products, then
$\mathcal D(N)\ge b\mathcal G(N)/P-\Delta(N)$ by Section~\ref{sec:finish}.
A common bound from separate suprema is $P_0=ma^2$, with
$m=1.226723$ and $a=1.000027$ by \eqref{eq:sharp-sup}.

Let $W_H,W_{H,\rm odd}$ be the sums in \eqref{eq:orthogonality}
and \eqref{eq:weight-main} with $x=\alpha_H N$ and third weight
$h(49t)$. For the comparison alone we assume
\[
 W_H\ge (1.049-1.0072)x^2/49\qquad(N\ge10^{27},\ N\ \mathrm{odd}).
\]
This is the weighted input in the normalization of
\texttt{repSum\_lower\_bound} of Reams and Helfgott \cite{Reams}.
Their \texttt{PlattGRH}
places all zeros $\rho$ with $0<\Re\rho<1$ and $|\Im\rho|\le T_q$
of primitive Dirichlet $L$-functions of conductor $q$ on the
critical line, where
\[
 T_q=\begin{cases}
 10^8/q & (q\ \text{odd},\ q\le300000),\\
 \max(10^8/q,200+7.5\cdot10^7/q) & (q\ \text{even},\ q\le400000).
 \end{cases}
\]
That theorem also takes \texttt{RamareMoebius},
$|\sum_{n\le u}\mu(n)/n|\le0.03/\log u$ for $u\ge11815$,
which the project derives from \texttt{PlattGRH}. In our notation the
two relevant convolutions at $t>0$ are
\[
 \eta_+(t)=te^{-t^2/2}\int_0^2 h_0(u)F_H(t/u)\,\frac{du}{u},
 \qquad h(49t)=\int_{1/4}^1\eta_2(u)\phi(49t/u)\,\frac{du}{u}.
\]
They follow from Section~\ref{sec:setup} by $u=t/w$ or $u=49t/w$.
The value of $F_H$ at $1$ is immaterial to integration, and zero
summands contribute nothing. No binary Goldbach verification is used.
By \eqref{eq:bad} below, $|W_H-W_{H,\rm odd}|<4.56N^{3/2}\log N$.
We retain the larger constant $7.3306$ of \cite{Reams} for comparison,
obtaining $W_{H,\rm odd}\ge B_NN^2$ with
\[
 B_N=0.0418\alpha_H^2/49-7.3306(\log N)/\sqrt N .
\]
The coefficient $0.0002443$ printed after
\cite[(14.51)]{H} would yield $0.0002443/(1.31a^2)=0.00018647\ldots$
before the diagonal loss with the coarser separate bound and
$\mathcal G(N)\ge1$. The comparison below uses $B_N$ throughout the first row.

To bound $F=\frac13\sum_{\rm cyc}|\eta_+(t_i)\eta_+(t_j)|h(49t_k)$,
order $0\le t_1\le t_2\le t_3$ by symmetry. Lemma~\ref{lem:local-positive-norms}
and its proof give $|\eta_+(t)|\le d(t):=(t(2-t))^3+0.000027$ on
$[0,1]$, where $d$ increases, and
$h(w)\le g(w):=4e^{-w^2/2}/w^2$ for $w>0$, where $g$ decreases.
If $t_1\ge0.034$, then $F\le a^2g(49\cdot0.034)<0.36$.
Otherwise put $d_0=d(0.034)$ and $d_1=d(1/4)$.
For $t_2\le1/4$ we get $F\le m(d_0d_1+d_0a+d_1a)/3<0.035$.
For $t_2>1/4$, $g(49/4)<10^{-30}$, giving
$F\le a^2(m+2\cdot10^{-30})/3<0.40893$.
This bound is nearly attained on the real simplex. At
$t_1=0.6614408/49$, $t_2=t_3=v=(\alpha_H^{-1}-t_1)/2\in(1,1.00241)$,
the term with $h(49t_1)>1.226722$ alone gives
$F\ge(1.226722/3)(\eta_\circ(v)-0.000027)^2>0.40886$
by $e^{-s}\ge1-s$.

As functions of real $N$ with $\log N>3$, $B_N$ increases and
$\Delta(N)$ decreases. Thus for odd $N\ge10^{27}$ use
$B_{10^{27}}>0$, $\mathcal G(N)\ge1$ and
\[
 \mathcal D(N)\ge B_N/0.40893-\Delta(N)
 \ge B_{10^{27}}/0.40893-\Delta(10^{27})>0.00051209 .
\]
Both count columns bound $\mathcal D(N)$ from below without a
cutoff on the primes. Here $w_L$ is defined in
Section~\ref{sec:uniform-common-scale}. Only comparisons within a row
isolate the effect of cyclic averaging.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Third weight & Range & $b$ & Separate & Cyclic $P$ & Cyclic bound\\
\midrule
$h(49t)$ & $N\ge10^{27}$ & $B_N$ & $0.00017069$ & $0.40893$ & $0.00051209$\\
$h(t)$ & $N\ge N_A$ & $w_L/7.84$ & $0.02012568$ & $0.98487$ & $0.02506$\\
\bottomrule
\end{tabular}\\[3pt]
{\small The first row assumes the weighted lower bound for $W_H$.
Theorem~\ref{thm:analytic} is independent of it.}
\end{center}

\vskip 0.2cm
Equation numbers in \cite{Hmin,Hmaj,H} refer to the versions in the
bibliography. Reams and Helfgott \cite{Reams} document two corrections.
For $v=2$, \cite[(4.32), (4.36)]{Hmin} and \cite[(5.32), (5.36)]{H}
fail at $T=4$ (Remark~\ref{rem:T4}). For the function $H_2$ of
Appendix~\ref{app:pointwise} we prove
$\int_1^T H_2(S)\,dS/S\le0.15107\log T+0.0231$ for $T\ge1$.
The Type~II factor thus contains $4\cdot0.0231=0.0924$.
The derivation of \cite[(9.94)]{H} omits the factor two in a mixed
term. The stated bound can be recovered separately \cite{Reams}.
Section~\ref{sec:prime-mass} keeps the factor two in the one-sided
logarithmic moment estimate used here.

In the residue $R$ following \cite[(4.7)]{Hmaj}, the factor $x^s$
matters \cite[\S1]{Hub}. For even nonprincipal primitive characters,
$L'/L=1/s+O(1)$ near zero. If the Mellin transform has expansion
$\eta(0)/s+O(1)$, the linear term of $x^s=1+s\log x+O(s^2)$
adds $\eta(0)\log x$ to $R$, which enters the formula as $-R$.
Our weights vanish at zero, but
\eqref{eq:direct-formula} still accounts for the simple-pole
contribution $-M(0)/x$.

The proof of \cite[Theorem~13.2.1]{H} uses arcs at scales $x$ and
$x/\kappa$. In \cite[Proposition~11.2.3]{H}, replacing $x$ by $wx$
changes $\delta$ to $w\delta$ for a fixed rational approximation.
See \cite[README]{Reams}, which credits the latter correction to
Helfgott and uses fresh approximations and radii of order $x^{3/10}$.
We take $\kappa=1$ and use the same arcs for the cubic integral
and square mass. At each Mellin scale we reselect the fraction and
combine two pointwise bounds before integration. A better sieve
ratio for $150000\le r\le2000000$ saves mass in the range where
the pointwise bound is largest. We track the moving endpoint
$x^{3/10}/5$ to offset the decrease of $\mathcal G(N)$.
The prime blocks use only the elementary estimates for normalized
sums in Appendix~\ref{app:direct-prime-sieve}, independently of its
expanding-arc conclusion.

Theorem~\ref{thm:analytic} uses the following external estimates.
Zeros are counted with multiplicity.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item For primitive characters of conductor $3\le m\le300000$ with
$m/\gcd(2,m)\le150000$, we use the critical-line verification to
height $\max(10^8/m,200+3.75\cdot10^7\gcd(2,m)/m)$ from \cite{P}.
Section~\ref{sec:direct-explicit} gives the versions and endpoint convention.
\item For $\zeta$ we use the verification for $0<\Im s\le10^8$ from
\cite[Theorem~1]{PT} and handle the real segment directly.
\item For $y\ge617990$ we use
$\left|\sum_{n\le y}\mu(n)/n\right|
\le(0.010032\log y-0.0568)/\log^2 y$ from
\cite[Corollary~1.2]{RZ}. Appendix~\ref{app:pointwise} handles the smaller arguments.
\end{enumerate}
No hypothesis on higher zeros is needed. Theorem~\ref{thm:analytic}
uses neither the weighted input of above 
nor the finite verification in Corollary~\ref{cor:complete}.
All terminating decimals in inequalities are exact rationals.
Section~\ref{sec:certificate} describes the calculations.

\section{Weights, arcs and orthogonality}\label{sec:setup}

\subsection{The weights}

Write $e(t)=\exp(2\pi i t)$, and let $\Lambda,\mu,\varphi$ denote
the von Mangoldt, M\"obius and Euler totient functions.
We use absolute Lebesgue norms.
Put $\psi(t)=\sum_{n\le t}\Lambda(n)$ and $\theta(t)=\sum_{p\le t}\log p$,
with $p$ prime. On the positive half-line put
\[
 (f*_M g)(t)=\int_0^\infty f(t/w)g(w)\,\frac{dw}{w},\qquad
 \widehat f(\xi)=\int_0^\infty f(t)e(-\xi t)\,dt.
\]
The latter is the Fourier transform after zero extension to the
negative half-line. Define
\begin{align*}
 \eta_1(t)&=2\ind_{[1/2,1]}(t),&
 \eta_2(t)&=(\eta_1*_M\eta_1)(t)
      =4\max\{\log2-|\log(2t)|,0\},\\
 \phi(t)&=t^2e^{-t^2/2},&
 \eta_*(t)&=(\eta_2*_M\phi)(t),\\
 h_0(t)&=t^2(2-t)^3e^{t-1/2}\ind_{[0,2]}(t),&
 F_H(t)&=\frac{\sin(H\log t)}{\pi\log t},\qquad H=200,\\
 \eta_+(t)&=(h_0*_M F_H)(t)t e^{-t^2/2},&
 \eta_\circ(t)&=t^3(2-t)^3e^{-(t-1)^2/2}\ind_{[0,2]}(t).
\end{align*}
Set $F_H(1)=H/\pi$ and extend the weights by zero for $t\le0$.
The logarithmic length of $[1/2,1]\cap[t,2t]$ gives $\eta_2/4$,
supported on $[1/4,1]$. Substitution $t=wv$ gives
$\int\eta_2=(\int\eta_1)^2=1$.
For $t>0$, $h_H(t):=(h_0*_M F_H)(t)=\int_0^2h_0(v)F_H(t/v)\,dv/v$
is bounded and continuous by dominated convergence, since $|F_H(t/v)|\le H/\pi$ and
$h_0(v)/v=O(v)$ at zero. Thus $\eta_+$ is continuous, including
at zero, and we allow it to change sign. Its untruncated version is
$\eta_\circ(t)=h_0(t)t e^{-t^2/2}$. For $\eta_*$ continuity follows
from the integrable majorant $4(\log2)\phi(w)/w$.

\subsection{Rational points on the circle}

For $u>0$ put $S_\eta(\alpha,u)=\sum_{n\ge1}\Lambda(n)\eta(n/u)e(\alpha n)$.
For $r>0$ use the following open arcs on $\R/\Z$, with positive
denominators and reduced classes including $0/1$ once.
\[
 \mathfrak M_{r,u}=\bigcup_{1\le q\le r\gcd(q,2)}
 \ \bigcup_{\substack{a\bmod q\\ (a,q)=1}}
 \left(\frac aq-\frac{4r\gcd(q,2)}{qu},
       \frac aq+\frac{4r\gcd(q,2)}{qu}\right)\pmod1.
\]
For a positive integer $N$ set $r_0=150000$, $x=5N/14$ and
$\mathfrak m_{r_0,x}=(\R/\Z)\setminus\mathfrak M_{r_0,x}$.
Doubling $a/q$ reduces its denominator to $q/\gcd(q,2)$.
For $r\ge3$ the arcs at $1/3$ and $5/6$ have equal half-width
$4r/(3u)$ and their centers have the same double modulo one.
We use this pairing in Appendix~\ref{app:direct-prime-sieve}.

\subsection{Orthogonality}
For fixed $x>0$ both sums converge absolutely and uniformly in
$\alpha$. For $\eta_+$ use boundedness of $h_H$ and Gaussian decay.
For $\eta_*$ use Tonelli, $\eta_2(t)\le4(\log2)\ind_{[1/4,1]}(t)$
and $\psi(y)\le2y$ for $y\ge0$ by Lemma~\ref{lem:elementary-primes}
and the empty sum below one.
\[
 \sum_{n\ge1}\Lambda(n)\eta_*(n/x)
 \le 4\log2\int_0^\infty\psi(wx)\phi(w)\,\frac{dw}{w}
 \le 8(\log2)\sqrt{\pi/2}\,x<8x.
\]
Termwise integration and orthogonality give
\begin{align}
 W(N)&:=\int_{\R/\Z} S_{\eta_+}(\alpha,x)^2
 S_{\eta_*}(\alpha,x)e(-N\alpha)\,d\alpha\nonumber\\
 &=\sum_{n_1+n_2+n_3=N}\Lambda(n_1)\Lambda(n_2)\Lambda(n_3)
 \eta_+(n_1/x)\eta_+(n_2/x)\eta_*(n_3/x).
 \label{eq:orthogonality}
\end{align}
The sum runs over ordered triples of positive integers. We estimate
the two parts of the integral in Propositions~\ref{prop:complete-major}
and~\ref{prop:uniform-minor-numerical}.

\subsection{Elementary estimates for primes and the totient}
\begin{lemma}\label{lem:elementary-primes}
For real $y\ge1$ we have $\psi(y)\le2y$ and
$0\le\psi(y)-\theta(y)\le9\sqrt y$. If $y\ge27\,000\,000$,
then $0.92y\le\psi(y)\le1.106y$. For real $r\ge1$ and integers
$1\le q\le r$ we have $q/\varphi(q)\le\nu(r):=4.1+0.112\log r$.
\end{lemma}
\begin{proof}
In the $p$-adic valuation of $\binom{n}{\lfloor n/2\rfloor}$,
the term from $p^a$ is
$\lfloor n/p^a\rfloor-\lfloor\lfloor n/2\rfloor/p^a\rfloor
-\lfloor\lceil n/2\rceil/p^a\rfloor$.
It is nonnegative and equals one for $\lceil n/2\rceil<p^a\le n$.
Hence $\psi(n)-\psi(\lceil n/2\rceil)\le n\log2$.
Induct from $1,2,3$ using $2\lceil n/2\rceil+n\log2\le2n$ for
$n\ge4$, then take $n=\lfloor y\rfloor$.
Adding the contributions with exponents at least two gives
\[
 \psi(y)-\theta(y)\le 2\sqrt y+2y^{1/3}\log y/\log2
 \le (2+12/(e\log2))\sqrt y<9\sqrt y,
\]
since $\theta(y^{1/a})\le 2y^{1/3}$ for $a\ge3$, at most
$\log y/\log 2$ exponents contribute, and
$\max_{s\ge0}s e^{-s/6}=6/e$.

Put $F(y)=\log(\lfloor y\rfloor!)$ for $y\ge0$. For
$n=\lfloor y\rfloor\ge1$ both $F(y)-\int_1^n\log t\,dt$ and
$\int_n^y\log t\,dt$ lie in $[0,\log y]$ by comparison on unit
intervals. Hence $|F(y)-y\log y+y|\le1+\log y$.
For $0<y<1$ the error is $y(1-\log y)\le1$. The function
\[
 D(t)=\lfloor t\rfloor-\lfloor t/2\rfloor-\lfloor t/3\rfloor
        -\lfloor t/5\rfloor+\lfloor t/30\rfloor
\]
has period $30$ since $30-15-10-6+1=0$.
For $0\le t<30$ direct evaluation gives
\[
 D(t)=\ind_{\{1,2,3,4,5,7,8,9,11,13,14,17,19,23,29\}}(\lfloor t\rfloor).
\]
In particular $D=1$ on $[1,6)$ and $D(6)=0$.
Summing $\log m=\sum_{n\mid m}\Lambda(n)$ over $m\le y$ gives
$F(y)=\sum_{n\le y}\Lambda(n)\lfloor y/n\rfloor$.
The middle expression below is $\sum_{n\le y}\Lambda(n)D(y/n)$, so
\[
 \psi(y)-\psi(y/6)\le
 F(y)-F(y/2)-F(y/3)-F(y/5)+F(y/30)\le\psi(y).
\]
Since $1-1/2-1/3-1/5+1/30=0$, the middle expression is
$c_*y$ up to $5(1+\log y)$ for $y\ge1$, where
\[
 0.9212<c_*=\tfrac12\log2+\tfrac13\log3+\tfrac15\log5
                         -\tfrac1{30}\log30<0.9213 .
\]
Iterating the left inequality at $y,y/6,\ldots$ until the argument
falls below one uses at most $1+\log y/\log6$ errors and main terms
totaling at most $6c_*y/5$. Hence
\[
 c_*-\frac{5(1+\log y)}{y}\le\frac{\psi(y)}y\le1.10556+
 \frac{5(1+\log y)(1+\log y/\log6)}{y}.
\]
At $y=27\,000\,000$ these bounds exceed $0.92119$ and fall below
$1.10560$, respectively. Both errors decrease thereafter, since
their logarithmic derivatives in $s=\log y$ are $1/(1+s)-1$ and
$1/(1+s)+1/(\log6+s)-1$.

For $q$ with $k$ distinct prime factors the product $P_k$ of the
first $k$ primes ($P_0=1$) satisfies
$P_k\le q$ and $q/\varphi(q)\le P_k/\varphi(P_k)$ since $p/(p-1)$ decreases.
For $0\le k\le10$ the minimum of $\nu(P_k)-P_k/\varphi(P_k)$ exceeds
$0.032$ at $P_7=510510$. Indeed iterate $(P,R)\mapsto(pP,pR/(p-1))$
from $(1,1)$ over primes $p\le29$ using Section~\ref{sec:certificate}
for the logarithms. For the next prime $p\ge31$,
the increase in $P_k/\varphi(P_k)$ is at most
\[
 \frac{4.1+0.112\log P_k}{p-1}
 \le\frac{4.1}{p-1}+0.224\le0.112\log p
\]
by the induction hypothesis and $\log P_k=\theta(p-1)\le2(p-1)$.
The last comparison holds at $31$ and strengthens as $p$ increases.
The result follows since $P_k\le q\le r$.
\end{proof}

\begin{lemma}\label{lem:discard-powers}
For $N\ge10^{27}$, either choice of weights in
Section~\ref{sec:comparison} and any positive scale, the sum
$W_{\rm bad}$ of the terms in \eqref{eq:orthogonality} containing
$2$ or a proper prime power, counted once, satisfies
\begin{equation}\label{eq:bad}
 |W_{\rm bad}|<4.56N^{3/2}\log N .
\end{equation}
\end{lemma}
\begin{proof}
As in the decomposition leading to \cite[(14.51)]{H}, put
$\mathcal E_N=\{2\}\cup\{p^j\le N:j\ge2,\ p\ \mathrm{prime}\}$.
Lemma~\ref{lem:elementary-primes} gives, with $s=\log N$,
\[
 \sum_{b\in\mathcal E_N}\Lambda(b)
 \le\log2+1.106\sqrt N+2N^{1/3}s/\log2<1.12\sqrt N .
\]
Indeed $\sqrt N>27\,000\,000$, $se^{-s/6}$ decreases for $s>6$,
and at $10^{27}$ we have $s/\log2<108$, $N^{1/6}>30000$.
Fixing one position and its value $b$ leaves
$\sum_{i+j=N-b}\Lambda(i)\Lambda(j)\le s\psi(N)\le1.106Ns$.
Taking absolute values and allowing multiple counting in the upper
bound, \eqref{eq:sharp-sup} below gives the coefficient
$3(1.000027)^2(1.226723)(1.12)(1.106)<4.56$.
\end{proof}

\section{The real and arithmetic densities}\label{sec:densities}

The principal term $x^2 C_0(N)C(14/5)$ separates the local congruences
from the real density on $t+s+v=N/x$. We evaluate the latter with
$\eta_\circ$ and bound the change from $\eta_+$ in Section~\ref{sec:major}.

\subsection{The real convolution}
Write $h=\eta_*=\eta_2*_M\phi$, extended by zero to nonpositive
arguments, and take $\kappa=1$, $\rho=14/5$.
\begin{lemma}\label{lem:new-main-convolution}
We have
\[
 C(14/5):=\int_0^2\int_0^2\eta_\circ(t)\eta_\circ(s)h(14/5-t-s)\,dt\,ds
 >0.59444.
\]
With weak derivatives on $\mathbb R$,
\begin{equation}\label{eq:major-derivatives}
\begin{aligned}
 \|\eta_\circ\|_\infty&=1,& \|\eta_\circ'\|_\infty&<2.01,&
 \|\eta_\circ''\|_\infty&\le7,&\|\eta_\circ'''\|_1&<32.503,\\
 \|h\|_\infty&<1.5,&\|h'\|_\infty&\le4,&\|h''\|_\infty&\le18.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For $0<t<2$ put $u=t-1$, $v=u^2$. Then
$\eta_\circ(1+u)=(1-v)^3e^{-v/2}$. Its cubic endpoint zeros
give a $C^2$ extension with third derivative zero off $[0,2]$.
Since $\sqrt v(1-v)^2$ is maximal at $v=1/5$ on $[0,1]$,
\[
 |\eta_\circ'(1+u)|=|u|(7-v)(1-v)^2 e^{-v/2}
 \le\frac{112}{25\sqrt5}<2.01 .
\]
Differentiating twice more gives
\begin{align*}
 \eta_\circ''(1+u)&=(-7+52v-60v^2+16v^3-v^4)e^{-v/2},\\
 \eta_\circ'''(1+u)&=u(111-292v+156v^2-24v^3+v^4)e^{-v/2}.
\end{align*}
Denote the two polynomials by $Q,P$ respectively, so $2Q'-Q=P$.
On $[0,1]$, $P''\ge180$ and $P'(1)=-48$, hence $P$ decreases.
Rational substitution gives opposite signs $+,-$ at $0.50696012014$
and $0.50696012015$. Evaluating $Q(v)e^{-v/2}$ on this bracket
places its maximum $M$ in $(0,4.62557)$. Thus $\eta_\circ''$
runs from $0$ up to $M$, down to $-7$ at $t=1$ and symmetrically
back to $0$. Its total variation is
$\|\eta_\circ'''\|_1=14+4M<32.503$.

For $t>0$ we have
\[
 e^{t^2/2}\big(\phi'(t),\phi''(t),\phi'''(t)\big)
 =\big(t(2-t^2),\,2-5t^2+t^4,\,-t(12-9t^2+t^4)\big).
\]
At the positive critical points of $\phi'$ with
$t^2=(5\pm\sqrt{17})/2$, its squared values are below $0.690,0.313$
in increasing order of $t$. For $\phi''$ the corresponding data are
$t^2=(9\pm\sqrt{33})/2$ and $2.391,0.239$, by interval substitution.
Both derivatives vanish at infinity. Since $\phi'(0+)=0$ and
$\phi''(0+)=2$, the suprema in modulus are at most $1,2$.
Continuity of $\phi,\phi'$ excludes an atom at zero in $\phi''$.

For $i=0,1,2$, Mellin convolution and weak differentiation give
\begin{align*}
 \int_{1/4}^1\frac{\eta_2(a)}{a^{1+i}}\,da
    &=\left(2\int_{1/2}^1a^{-1-i}\,da\right)^2,\\
 h^{(i)}(w)&=\int_{1/4}^1\eta_2(a)\phi^{(i)}(w/a)\,\frac{da}{a^{1+i}}.
\end{align*}
The first equality follows by substitution, the second by testing
against smooth compactly supported functions and using Fubini
($a\ge1/4$). The moments $(2\log2)^2,4,9$ and
$(2/e)(2\log2)^2<1.5$ give \eqref{eq:major-derivatives} for $h$.
Thus $h\in W^{2,\infty}(\mathbb R)$ with $h(0)=h'(0)=0$.

For $F(t,s)=\eta_\circ(t)\eta_\circ(s)h(14/5-t-s)$ on $[0,2]^2$,
each slice lies in $W^{2,\infty}$, also across $t+s=14/5$.
The product rule gives
$|F_{tt}|,|F_{ss}|\le7(1.5)+2(2.01)(4)+18=44.58$ almost everywhere.
On a panel of width $\Delta$ and midpoint $c$, the linear term
integrates to zero and absolute continuity of $f'$ bounds the
Taylor remainder by $\|f''\|_\infty |t-c|^2/2$. For $n$ equal
panels of width $\Delta=2/n$ the error per slice is therefore at
most $44.58n\Delta^3/24$. For integration $I$ and midpoint rule
$Q$, write $I_t I_s-Q_t Q_s=I_s(I_t-Q_t)+Q_t(I_s-Q_s)$.
The operators $I_s,Q_t$ are positive of mass two, giving
\begin{equation}
 \left|C(14/5)-\frac4{n^2}
 \sum_{i,j=0}^{n-1}\eta_\circ\left(\frac{2i+1}{n}\right)
 \eta_\circ\left(\frac{2j+1}{n}\right)
 h\left(\frac{14}{5}-\frac{2(i+j+1)}n\right)\right|
 \le\frac{59.44}{n^2}. \label{eq:major-midpoint}
\end{equation}

For $w>0$ invert both variables in $\eta_1*_M\eta_1*_M\phi$
and use $\phi(wuv)/u=-\partial_u e^{-w^2u^2v^2/2}$ to obtain
\[
 h(w)=4\int_1^2\int_1^2\phi(wuv)\,\frac{du}{u}\frac{dv}{v}
 =4\int_1^2\left(e^{-w^2v^2/2}-e^{-2w^2v^2}\right)\frac{dv}{v}.
\]
With $A=w^2/2$ and $\ell=m+1$, Taylor expansion gives
\begin{equation}\label{eq:major-h-series}
 h(w)=2\sum_{k=1}^m\frac{(-1)^{k+1}A^k(4^k-1)^2}{k\,k!}
 +R_m(w),\qquad
 |R_m(w)|\le\frac{2A^\ell(16^\ell-1)}{\ell\,\ell!}.
\end{equation}
Indeed the two absolute remainders total at most
$(1+4^\ell)(Av^2)^\ell/\ell!$ before integration, and
$\int_1^2v^{2\ell-1}dv=(4^\ell-1)/(2\ell)$.
For $w\le0$ take $h(w)=0$.

At $n=600$ the positive arguments are $w=(839-i-j)/300$, $i+j<839$.
For each, \texttt{major.py} evaluates \eqref{eq:major-h-series}
with $m=320$ by enclosing $(16A)^k/k!$ in units of $10^{-76}$,
multiplying by $2(4^k-1)^2/(k16^k)$ and reversing endpoints for
negative terms. The remainder bound $2(16A)^{321}/(321\cdot321!)$
is below $4\cdot10^{-93}$. Each lower endpoint remains nonnegative
after its deduction with outward rounding, so like endpoints suffice
for products. The midpoint sum including $4/n^2$ lies in
$[0.5946101695804656,0.5946101695804658]$. Subtracting $59.44/600^2$
gives $C(14/5)>0.59444505846935$.
\end{proof}

\subsection{The singular series}\label{sec:arithmetic}

Put $c_q(m)=\sum_{(a,q)=1}e(ma/q)$, with $a$ running over
residue classes modulo $q$. Define the singular series by
\[
 C_0(N)=\sum_{q\ge1}\frac{\mu(q)^3c_q(-N)}{\varphi(q)^3}
 =\prod_{p\mid N}\left(1-\frac1{(p-1)^2}\right)
       \prod_{p\nmid N}\left(1+\frac1{(p-1)^3}\right).
\]
The bound $|c_q(-N)|\le\varphi(q)$ gives absolute convergence
by comparison with $\prod_p(1+(p-1)^{-2})$. The Chinese remainder
theorem and permutation of reduced classes by units give
multiplicativity in $q$. The geometric sum gives $c_p(-N)=p-1$
for $p\mid N$ and $-1$ otherwise, proving the product. The factor
at $2$ vanishes for even $N$. For odd $N$, take $P=100000$ and
use $\prod(1-a_j)\ge1-\sum a_j$ for $0\le a_j\le1$ with
$\sum_{p>P}(p-1)^{-2}\le\int_{P-1}^\infty t^{-2}\,dt$. Then
\begin{equation}\label{eq:major-singular}
 C_0(N)\ge 2\left(1-\frac1{P-1}\right)
 \prod_{2<p\le P}\left(1-\frac1{(p-1)^2}\right)
 >1.3203114875545299>1.32031
\end{equation}
by the integer sieve and directed products in \texttt{major.py}.

The programs enclose $\pi$ by the alternating series in
$\pi=16\arctan(1/5)-4\arctan(1/239)$, reversing endpoints for
subtraction (Section~\ref{sec:certificate}). Indeed, for $a=\arctan(1/5)$
we have $\tan(2a)=5/12$, $\tan(4a)=120/119$ and $0<4a<\pi/2$,
so $\tan(4a-\pi/4)=1/239$ proves the identity.

\section{The major arcs}\label{sec:major}

Let $r=150000$, $Q=2r$, $H=200$, $\rho=14/5$,
$L=\log x\ge70$, $d_q=\gcd(q,2)$ and $D_q=4rd_q/q$.
The square norm estimates hold for every such real $x$.
For the cubic integral we take $x=N/\rho$. Both estimates use
\begin{equation}\label{eq:complete-major-arcs}
 \mathfrak M=\mathfrak M_{r,x}
 =\bigcup_{q\le r d_q}\ \bigcup_{\substack{a\bmod q\\(a,q)=1}}
    \left\{a/q+\delta/x\bmod1:\ |\delta|<D_q\right\}.
\end{equation}
Distinct centers have circular distance at least $1/(qq')$,
and $qq'(D_q+D_{q'})=4r(q'd_q+qd_{q'})\le32r^2<x$.
Thus the arcs are disjoint, with $d\alpha=d\delta/x$ also at
zero by periodicity.

\subsection{Norms and convergence}

\begin{lemma}\label{lem:local-positive-norms}
The real functions of Section~\ref{sec:setup} satisfy
\begin{equation}\label{eq:complete-norm-inputs}
\begin{aligned}
 \|\eta_+\|_1&\le1.062319,&
 \|\eta_+\|_2&\le U_+:=0.800132,\\
 \|\eta_+\|_\infty&\le1.079955,&
 \|t\eta_+\|_\infty&\le1.19073,\\
 0.8001287\le\|\eta_\circ\|_2&\le0.8001288,&
 \|\eta_+-\eta_\circ\|_2&\le d:=2.42942\cdot10^{-6}.
\end{aligned}
\end{equation}
For the third weight we have
\begin{equation}\label{eq:complete-star-norms}
\begin{aligned}
 \|\eta_*\|_1&=\Phi=\sqrt{\pi/2},&
 \|\eta_*\|_\infty&<1.414,\\
 \|t\eta_*\|_\infty&<1.16,&
 \|\eta_*\|_2^2&<1.77082 .
\end{aligned}
\end{equation}
For counting unweighted representations we shall also use
\begin{equation}\label{eq:sharp-sup}
 \|\eta_+\|_\infty\le 1.000027,\qquad \|\eta_*\|_\infty<1.226723,\qquad \eta_*(w)\le 4e^{-w^2/2}/w^2\quad(w>0).
\end{equation}
\end{lemma}
\begin{proof}
For the normalization see \cite[Appendix~A and Chapter~14]{H}.
By $u=t-1$, $\|\eta_\circ\|_2^2=2\int_0^1(1-u^2)^6e^{-u^2}\,du$.
Alternating Taylor sums for $e^{-u^2}$ through $u^{2m}$ give
lower and upper bounds at $m=15,16$ respectively. Six integrations
by parts for each moment give the following rational bounds for both.
\[
 (0.8001287)^2<
 \sum_{j=0}^{m}\frac{(-1)^j}{j!}
  \frac{2^7\,6!}{\prod_{i=0}^6(2j+2i+1)}
 <(0.8001288)^2.
\]

Set $P_0(t)=t^2(2-t)^3$, $P_{j+1}=P_j+P_j'$.
On $(0,2)$ we have $h_0^{(j)}(t)=e^{t-1/2}P_j(t)$. Put
$C_4=\int_0^2 |h_0^{(4)}(t)|t^3\,dt+192e^{3/2}$.
Since $t^jh_0^{(j)}(t)\to0$ at zero for $0\le j\le3$,
$h_0,h_0',h_0''$ vanish at $2$ and $h_0'''(2-)=-24e^{3/2}$,
four integrations by parts give, for $\tau\ne0$,
\[
 \left|\int_0^\infty h_0(t)t^{i\tau}\frac{dt}{t}\right|
 \le \frac{C_4}{\prod_{j=0}^3|i\tau+j|}\le C_4|\tau|^{-4}.
\]
The polynomial $P_4=-48+88t+56t^2-36t^3-14t^4-t^5$ has at most
two positive roots by Descartes' rule of signs. Evaluation at rational
endpoints locates them at $\alpha\in[0.45839599852,0.45839599853]$ and
$\beta\in[1.54626346975,1.54626346976]$.
For $B(t)=e^{t-1/2}(t^3P_3-3t^2P_2+6tP_1-6P_0)$ we have
$B'=t^3h_0^{(4)}$ with signs $-,+,-$, $B(0)=0$ and
$B(2)=-192e^{3/2}$. Hence
\[
 C_4=2\bigl(B(\beta)-B(\alpha)\bigr)+384e^{3/2}<2013.182.
\]
Indeed \texttt{major.py} gives $B(\alpha)>-0.092900$,
$B(\beta)<87.433274$ and $384e^{3/2}<1720.968604$ by Horner
evaluation with the enclosures of Section~\ref{sec:certificate}.

Write $H_0(v)=\int_0^2h_0(a)a^{-iv}\,da/a$.
By $F_H(t)=(2\pi)^{-1}\int_{-H}^H t^{iv}\,dv$ and absolute
integrability of $h_0(a)/a$,
$h_H(t)=(2\pi)^{-1}\int_{-H}^H H_0(v)t^{iv}\,dv$.
The continuous function $u\mapsto h_0(e^u)$ belongs to
$L^1\cap L^2$, and $H_0$ is integrable by the fourth-order bound.
Fourier inversion and Parseval in $u=\log t$ give, on including both tails,
\[
 \|h_H-h_0\|_\infty\le\frac{C_4}{3\pi H^3}<0.000027,\qquad
 \int_0^\infty |h_H-h_0|^2\frac{dt}{t}
 \le\frac{C_4^2}{7\pi H^7}.
\]
Maximizing $t^3e^{-t^2}$ at $\sqrt{3/2}$ gives
$\|\eta_+-\eta_\circ\|_2^2\le (3/(2e))^{3/2}C_4^2/(7\pi H^7)<d^2$
by squaring with $C_4<2013.182$, $\pi>3.1415926$ and
$e>\sum_{j=0}^{12}1/j!>2.7182818$. Thus $\|\eta_+\|_2\le U_+$.
For the other bounds, including \eqref{eq:sharp-sup}, use
$|\eta_+-\eta_\circ|\le0.000027\,t e^{-t^2/2}\le0.000027$,
$\|\eta_\circ\|_\infty=1$,
$\|\eta_\circ\|_1\le\int_0^2 P_0(t)t\,dt=32/35$ and
$\|t\eta_\circ\|_\infty\le(8/7)^4(6/7)^3$.

Positivity and a change of variable give
$\|\eta_*\|_1=\|\eta_2\|_1\|\phi\|_1=\Phi$ and
$\|t\eta_*\|_\infty\le\|\eta_2\|_1\|t\phi\|_\infty=(3/e)^{3/2}<1.16$.
For $h=\eta_*$ the integral preceding \eqref{eq:major-h-series} gives
$h(w)\le4\int_1^\infty v e^{-w^2v^2/2}\,dv=4e^{-w^2/2}/w^2$ for $w>0$.
In the original integral over $[1,2]$ put $s=wv$ and differentiate the endpoints.
For $z=w^2/2$ and $y=e^{-3z}$ this gives
\[
 wh'(w)=4(2e^{-4z}-e^{-16z}-e^{-z})=4e^{-z}(2y-y^5-1).
\]
The polynomial is strictly concave on $(0,1)$, has values $-1,0$
at $0,1$ and derivative $-3$ at $1$. Thus $h$ increases and then
decreases, with maximum between $l=0.6614408$ and $r_*=0.6614409$
since $h'(l)>0>h'(r_*)$ (\texttt{count.py}).
Write $P_m(z)$ for the sum in \eqref{eq:major-h-series}.
For $q=zv^2$ write $e^{-q}-e^{-4q}=q\int_1^4 e^{-sq}\,ds$.
Integrating the Taylor polynomial in $q$ of degree $m-1$ for
$e^{-sq}$ first in $s$ and then with weight $4q\,dv/v$ gives $P_m(z)$.
The remainder has sign $(-1)^m$ for $q>0$. Consequently, by
\eqref{eq:major-derivatives} and rational evaluation,
\[
 1.226722<P_{30}(l^2/2)\le h(l)\le\|h\|_\infty
 \le P_{31}(l^2/2)+4(r_*-l)<1.226723 .
\]
Cauchy--Schwarz in $da/a$, followed by $t=au$ in the square
integral of $\phi(t/a)$, gives
\[
 \|\eta_*\|_2^2\le
 \left(\int_{1/4}^1\eta_2(a)^2\frac{da}a\right)
 \left(\int_{1/4}^1a\frac{da}a\right)\|\phi\|_2^2
 =\left(32\int_0^{\log2}v^2\,dv\right)\frac34\frac{3\sqrt\pi}{8}
 =3\sqrt\pi(\log2)^3<1.77082 .
\]
Also $0\le\eta_*(t)\le9t^2e^{-t^2/2}$ for $t>0$, since $a\le1$
on the support of $\eta_2$ and $\int_{1/4}^1\eta_2(a)a^{-3}\,da=9$.
\end{proof}

\subsection{Explicit formulae on the major arcs}\label{sec:direct-explicit}

As in \cite{Hmaj} we exploit Gaussian decay to shift a Mellin contour,
also for the square weight of Section~\ref{sec:prime-mass}. Write
$S_{\eta,\xi}(\beta,x)=\sum_{n\ge1}\Lambda(n)\xi(n)\eta(n/x)e(\beta n)$.

\begin{lemma}\label{lem:direct-explicit}
Let $x\ge e^{70}$, let $\xi$ be a primitive Dirichlet character of
conductor $m\ge1$ with $m\le150000d_m$, where $d_m=\gcd(2,m)$,
and let $\delta\in\mathbb R$ satisfy $|\delta|\le600000d_m/m$.
For $\eta=\eta_+,\eta_*$ we have
\begin{equation}\label{eq:direct-primitive}
 \begin{aligned}
 S_{\eta,\xi}(\delta/x,x)
  &=\mathbf1_{m=1}x\widehat\eta(-\delta)+x\epsilon_{\eta,\xi}(\delta,x),\\
 \sqrt m\,|\epsilon_{\eta,\xi}(\delta,x)|&\le10^{-7}.
 \end{aligned}
\end{equation}
For the trivial character of conductor one we also have
\begin{equation}\label{eq:direct-square}
 \left|\frac1{xL}\sum_{n\ge1}\Lambda(n)(\log n)\eta_+(n/x)^2
 -\int_0^\infty\eta_+(t)^2\left(1+\frac{\log t}{L}\right)\,dt\right|
 \le10^{-7}.
\end{equation}
\end{lemma}

\subsubsection{Zeros in intervals of length one}
Put $b=(1-\xi(-1))/2$, $a=\mathbf1_{m=1}$. Define the completed function by
\[
 \Xi(s)=(s(s-1))^a(m/\pi)^{(s+b)/2}
       \Gamma((s+b)/2)L(s,\xi).
\]
It is entire of order at most one with
$\Xi(s)=w_\xi\overline{\Xi(1-\bar s)}$, $|w_\xi|=1$. Indeed put
\[
 \Theta_\xi(y)=\sum_{n\in\mathbb Z} n^b\xi(n)e^{-\pi n^2y/m},
 \qquad w_\xi=i^{-b}\tau(\xi)/\sqrt m,
\]
where the term at zero is $a$ and
$\tau(\xi)=\sum_{c\bmod m}\xi(c)e(c/m)$.
For $f(t)=t^b e^{-\pi t^2y/m}$ the whole-line transform is
$\widehat f(v)=(-imv/y)^b\sqrt{m/y}\,e^{-\pi mv^2/y}$.
Poisson summation on residue classes gives
\[
 \Theta_\xi(y)=\frac1m\sum_{j\in\mathbb Z}\widehat f(j/m)
           \sum_{c\bmod m}\xi(c)e(jc/m).
\]
For units $j$ the inner sum is $\bar\xi(j)\tau(\xi)$ by substitution.
Otherwise reduction of units modulo $m/(m,j)$ is surjective by
the Chinese remainder theorem. By primitivity some kernel element
has $\xi\ne1$ and preserves the phase under multiplication, so the
sum vanishes. Finite Parseval gives
$\varphi(m)|\tau(\xi)|^2=m\varphi(m)$, with $\tau(\xi)=1$ for $m=1$.
Thus $\Theta_\xi(y)=w_\xi y^{-b-1/2}\Theta_{\bar\xi}(1/y)$.
For $\Re s>1$, integrating the terms for $\pm n$ in
$\frac12\int_0^\infty(\Theta_\xi(y)-a)y^{(s+b)/2}\,dy/y$
gives the completed gamma and $L$ factors. Splitting at one yields
\[
 \begin{aligned}
 \frac{\Xi(s)}{(s(s-1))^a}
  &=a\left(\frac1{s-1}-\frac1s\right)\\
  &\quad+\frac12\int_1^\infty
   \left((\Theta_\xi(y)-a)y^{(s+b)/2}
    +w_\xi(\Theta_{\bar\xi}(y)-a)y^{(1-s+b)/2}\right)\frac{dy}{y}.
 \end{aligned}
\]
Both integrals converge locally uniformly. The prefactor cancels
the poles, and reflection interchanges the integrals since $|w_\xi|=1$.
For $|s|\le R$ exponential decay in $y$ gives the bound
$\exp(O_m((R+1)\log(R+2)))$ by comparison with a gamma integral.

Write $\varrho=\beta+i\gamma$ for a zero of $\Xi$. We show $0<\beta<1$.
The Euler product excludes $\beta>1$. On the line $\Re s=1$ use
\[
 \zeta(\sigma)^3|L(\sigma+it,\xi)|^4
     |L(\sigma+2it,\xi^2)|\ge1\qquad(\sigma>1).
\]
At each prime power coprime to $m$ the logarithm uses
$3+4\cos v+\cos(2v)=2(1+\cos v)^2$. Primes dividing $m$
contribute only through $\zeta$. By reduction to the primitive
character and finitely many Euler factors, the last factor can
have a pole at the limit only for $t=0$ and $\xi^2$ principal.
Otherwise a zero of $L(1+it,\xi)$ would force the product to
tend to zero as $\sigma\downarrow1$.
For a real nonprincipal $\xi$ such a zero at $1$ would make
$Z(s)=\zeta(s)L(s,\xi)$ entire. Its coefficients
$c_n=\sum_{d\mid n}\xi(d)$ are nonnegative and $c_{j^2}\ge1$
by the three possibilities $\xi(p)=0,1,-1$. Differentiating
the absolutely convergent series at $2$ and applying Tonelli to
the Taylor expansion would give
\[
 Z(1/2)=\sum_{k\ge0}\sum_{n\ge1}
    \frac{c_n}{n^2}\frac{((3/2)\log n)^k}{k!}
   =\sum_{n\ge1}\frac{c_n}{\sqrt n}
   \ge\sum_{j\ge1}\frac1j,
\]
a contradiction. For $\zeta$ the residue at $1$ is nonzero.
The functional equation now excludes zeros of $\Xi$ in $\Re s\le0$.

By Hadamard factorization, for real $v$,
\begin{equation}\label{eq:direct-kernel}
 \sum_{\varrho}\frac{2-\beta}{(2-\beta)^2+(v-\gamma)^2}
   =\Re\frac{\Xi'}{\Xi}(2+iv).
\end{equation}
Indeed $\Xi(0)\ne0$ and $\sum_\varrho|\varrho|^{-2}<\infty$
by the order bound. The genus-one product gives
\[
 \frac{\Xi'}{\Xi}(s)=B_\xi+
   \sum_{\varrho}\left(\frac1{s-\varrho}+\frac1{\varrho}\right).
\]
Off the zeros both series of real parts converge absolutely
since $0<\beta<1$. Thus $\Re(\Xi'/\Xi)(s)$ differs from
$\sum_{\varrho}\Re(1/(s-\varrho))$ by a constant. At a nonzero
value of $\Xi$ on $\Re s=1/2$ the functional equation makes
the logarithmic derivative purely imaginary and pairs the zeros
$\varrho,1-\bar\varrho$ with multiplicity. Their real parts in
the sum cancel, proving \eqref{eq:direct-kernel} also for complex characters.

Put $\Psi=\Gamma'/\Gamma$. For $1/4\le\Re z\le3/2$ and
$|\Im z|\le |v|/2$ we shall use
\[
 \Re\Psi(z)\le2+\log(|v|+3),\qquad
 |\Psi(z)|\le 8+2\log(|v|+3).
\]
With $\gamma_{\rm E}$ denoting Euler's constant, use the series
$\Psi(z)=-\gamma_{\rm E}+\sum_{j\ge0}(1/(j+1)-1/(j+z))$,
split at $k=\lceil|v|+2\rceil$.
Since $|j+z|\ge j$ for $j\ge k$, the absolute tail is at most
$|z-1|\sum_{j\ge k}1/(j(j+1))=|z-1|/k\le1$.
For the head the real part is at most $H_k=\sum_{j=1}^k1/j$,
and the absolute value is at most $2H_k+4$, using $|z|^{-1}\le4$.
Both assertions follow from $H_k\le1+\log k$,
$k\le |v|+3$ and $0<\gamma_{\rm E}<1$.
For $\sigma=2,3/2$, the Euler product and monotonicity of
$(\log t)t^{-\sigma}$ on $[2,\infty)$ give
\[
 \left|\frac{L'}L(\sigma+iv,\xi)\right|
 \le\frac{\log2}{2^\sigma}+\int_2^\infty\frac{\log t}{t^\sigma}\,dt
 \le\begin{cases}2,&\sigma=2,\\5,&\sigma=3/2.\end{cases}
\]
At $s=2+iv$, the logarithmic derivative
\[
 \frac{\Xi'}{\Xi}(s)=a\left(\frac1s+\frac1{s-1}\right)
   +\tfrac12\log(m/\pi)+\tfrac12\Psi((s+b)/2)+\frac{L'}L(s,\xi)
\]
therefore has real part at most
$4.5+\tfrac12\log(m(|v|+3))$, using $1/2+1$ for the rational terms.
Each zero with $|\gamma-v|\le1/2$ contributes at least $8/17$ to
\eqref{eq:direct-kernel}, the minimum of $u/(u^2+1/4)$ on $[1,2]$.
For $T\ge1$, $m(T+4)\le1.4\cdot10^8$, $j\ge0$ and $|v|\le T+1+j$,
the count with multiplicity therefore satisfies
\begin{equation}\label{eq:direct-count}
 \#\{\varrho:|\gamma-v|\le1/2\}
 \le\frac{17}8\left(4.5+\tfrac12\log(1.4\cdot10^8)\right)
       +\frac{17}{16}\log(1+j/(T+4))\le40(1+j/T).
\end{equation}

\subsubsection{Mellin transforms and the contour shift}
Use one of the three weights
\[
 w(t)=\eta_+(t)e(\delta t),\qquad
 \eta_*(t)e(\delta t),\qquad
 \eta_+(t)^2(1+\log t/L).
\]
For the last take $m=1$, $\delta=0$ and the analytic square
on rotated rays. At $t=n/x$ the last factor is $(\log n)/L$.
Write $M(s)=\int_0^\infty w(t)t^{s-1}\,dt$.
The weights at zero are respectively $O(t)$, $O(t^2)$ and
$O(t^2(1+|\log t|))$. Their Gaussian bounds at infinity then
give holomorphy for $\Re s>-1$ by locally uniform convergence.
For $|\theta|<\pi/4$ use the principal logarithm on the ray
$t=u e^{i\theta}$. The finite frequency integral for $h_H$
extends it analytically to this sector. Cauchy--Schwarz and
Parseval for $H_0$ give
\[
 |h_H(u e^{i\theta})|\le
  e^{H|\theta|}\sqrt{H/\pi}
  \left(\int_0^2 h_0(t)^2\frac{dt}t\right)^{1/2}
  <40e^{H|\theta|}.
\]
Here $\int_0^2t^3(2-t)^6dt=1024/840$ and
$e^{2t-1}\le e^3$ on $[0,2]$. On the positive ray the earlier uniform
approximation by $h_0$ gives
$|h_H(t)|\le e^{3/2}(4/5)^2(6/5)^3+0.000027<5$.

For the second weight substitute $t=a'u$, $1/4\le a'\le1$,
and use absolute convergence to obtain for $s=\sigma+i\tau$
\begin{equation}\label{eq:direct-gaussian}
 M(s)=\int_{1/4}^1 \eta_2(a') (a')^s
  \int_0^\infty u^{s+1}e^{-u^2/2}e(\delta a'u)\,du\,\frac{da'}{a'} .
\end{equation}
For $\theta\in[0,\pi/4)$ rotate the ray through
$\theta\operatorname{sgn}\tau$, choosing either sign if $\tau=0$.
In \eqref{eq:direct-gaussian} rotate only the inner ray.
For fixed $s$ the three small circular arcs of radius $y$ contribute
$O_s(y^{\sigma+1})$, $O_s(y^{\sigma+2})$ and
$O_s(y^{\sigma+2}(1+|\log y|))$, respectively. On large arcs
the Gaussian modulus is at most $\exp(-y^2\cos(2\theta)/2)$,
which dominates the growth $\exp(2\pi|\delta|y)$ and every
fixed power. The estimates for the inner ray are uniform in $a'$.
The factor from $t^{i\tau}$ is $e^{-\theta|\tau|}$. After removing
this factor and $e^{200\theta}$ for the first weight, the first
two transforms are bounded by integrals over $u>0$ of
\begin{equation}\label{eq:direct-ray}
  40u^\sigma e^{-C u^2/2+Au},\qquad
  4u^{\sigma+1}e^{-C u^2/2+Au},\qquad
  C=\cos(2\theta),\quad A=2\pi|\delta|\sin\theta .
\end{equation}
For the second use $\int_{1/4}^1\eta_2(a')(a')^{\sigma-1}\,da'\le
\int_{1/4}^1\eta_2(a')\,da'/(a')^2=4$ for $\sigma>-1$.
For the square weight use $|1+(\log u\pm i\theta)/L|\le2+u+u^{-1}$.
After removing $e^{-\theta(|\tau|-400)}$ the integrand is bounded by
$1600u^{\sigma+1}(2+u+u^{-1})e^{-Cu^2}$.
Taking $\theta=10^{-8}$ gives uniform exponential decay as
$|\tau|\to\infty$ for $-1/2\le\sigma\le2$ and, for $-1/2\le\sigma\le1$,
\begin{equation}\label{eq:direct-vertical}
 |M(\sigma+i\tau)|\le 2\cdot10^5e^{-10^{-8}|\tau|}.
\end{equation}
Indeed $|\delta|\le1200000$ gives $A<0.076$.
Set $a_0=(1-2\theta^2)/2-1/4>0$. Completing the square gives
$Au-a_0u^2+400\theta\le 0.076^2/(4a_0)+400\theta<\log 2$.
Apart from the displayed decay the exponential factors are thus
bounded by $2e^{-u^2/4}$. The remaining factors are at most
$6400u^{-1/2}$ on $(0,1)$ and $6400u^3$ on $[1,\infty)$.
The integrals $\int_0^1u^{-1/2}\,du=2$ and
$\int_0^\infty u^3e^{-u^2/4}\,du=8$ suffice. For $1<\sigma\le2$
one extra power of $u$ on $[1,\infty)$ still gives uniform decay.

Mellin inversion on $\Re s=2$ follows from Fourier inversion of
$e^{2u}w(e^u)$, continuous and integrable with integrable transform.
Since $\sum_n\Lambda(n)n^{-2}<\infty$, termwise inversion gives
\[
 \frac1x\sum_{n\ge1}\Lambda(n)\xi(n)w(n/x)
  =\frac1{2\pi i}\int_{(2)}
        -\frac{L'}L(s,\xi)M(s)x^{s-1}\,ds .
\]
On shifting to $\Re s=-1/2$ we obtain
\begin{equation}\label{eq:direct-formula}
 \begin{aligned}
  \frac1x\sum_{n\ge1}\Lambda(n)\xi(n)w(n/x)
    &=aM(1)-\sum_{\varrho} M(\varrho)x^{\varrho-1}+\mathcal R,\\
  |\mathcal R|&\le 2\cdot10^5/x+10^{22}x^{-3/2}.
 \end{aligned}
\end{equation}
The pole of $\zeta$ contributes $M(1)$ and each zero contributes
with minus its multiplicity. Since $\Xi(0)\ne0$, the gamma pole
at zero forces a simple zero of $L$ for even nonprincipal $\xi$.
For $\zeta$ the prefactor $s(s-1)$ cancels the gamma pole, and
for odd $\xi$ the gamma factor is regular there. No other trivial
zeros occur in the strip. Thus $\mathcal R$ comprises the new
vertical integral and, only for even nonprincipal $\xi$, the term
$-M(0)/x$ bounded by \eqref{eq:direct-vertical}. Holomorphy of $M$
at zero makes the singularity removable when $M(0)=0$.

For $s=-1/2+iv$, differentiating the functional equation gives
\[
 \frac{L'}L(s,\xi)=
 -\frac{L'}L(1-s,\bar\xi)-\log(m/\pi)
 -\frac12\left(\Psi((s+b)/2)+\Psi((1-s+b)/2)\right).
\]
The two derivatives of the polynomial prefactors cancel.
When $b=0$ apply $\Psi(z)=\Psi(z+1)-1/z$ at $\Re z=-1/4$,
with $|1/z|\le4$. The preceding bounds for $\Psi$ and for
$L'/L$ on $\Re s=3/2$ now give
\[
 \left|\frac{L'}L(-1/2+iv,\xi)\right|
 \le 25+\log m+2\log(|v|+4)\le 50+2|v|.
\]
For $\theta=10^{-8}$ the absolute integral on this line, including
the factor $1/(2\pi)$, is therefore at most
\[
 x^{-3/2}\frac{2\cdot10^5}{\pi}
 \left(\frac{50}{\theta}+\frac2{\theta^2}\right)
 <10^{22}x^{-3/2}.
\]

For the horizontal sides put $K=\log(m(n+4))$, $n\ge2$.
We use the positive kernel identity \eqref{eq:direct-kernel} and the
ensuing bound for the real logarithmic derivative at arbitrary heights.
From each of $[n,n+1]$, $[-n-1,-n]$ remove intervals of
radius $1/(100K)$ about ordinates in that interval and its two
neighbors. Each of the three unit intervals has midpoint
$|v|\le n+3/2$, so the positive kernel bounds its count by
\[
 \frac{17}8\left(4.5+\tfrac12(K+\log 2)\right)<8K,
\]
since $K\ge\log6$. The excluded length on each side is thus at most
$3\cdot8K\cdot 2/(100K)<1$. Choose a surviving height $v$
on each side. For $s=\sigma+iv$ on one of the resulting horizontal
segments and $s_0=2+iv$, the Hadamard expansion gives
\[
 \frac{\Xi'}{\Xi}(s)-\frac{\Xi'}{\Xi}(s_0)
 =\sum_{\varrho}\frac{s_0-s}{(s-\varrho)(s_0-\varrho)} .
\]
The $O(K)$ terms with $|\gamma-v|\le1$ are each $O(K)$ by the
choice of $v$. Each remaining term has modulus at most
$(5/2)|v-\gamma|^{-2}$, and
$|v-\gamma|^{-2}\le 5(2-\beta)/((2-\beta)^2+(v-\gamma)^2)$,
giving $O(K)$ in total by \eqref{eq:direct-kernel}.
At $s_0$ the Euler product and gamma bounds give $|\Xi'/\Xi|=O(K)$.
On the segment the digamma terms are $O(K)$ by the same series,
shifting by one for real parts below $1/4$. Hence $L'/L=O(K^2)$.
For fixed $x$ uniform exponential decay of $M$ makes both horizontal
integrals tend to zero. The unit-interval count from
\eqref{eq:direct-kernel} and \eqref{eq:direct-vertical} give absolute
convergence of the zero sum independently of the heights chosen.

\subsubsection{Low and high zeros}
\begin{proof}[Proof of Lemma~\ref{lem:direct-explicit}]
For the first two weights let $D=3.75\cdot10^7d_m/m$ and
$T=200+D$. Then $m(T+4)\le204\cdot300000+7.5\cdot10^7<1.4\cdot10^8$.
For the last take $T=1000$, $m=1$. Thus \eqref{eq:direct-count}
applies throughout.
For $3\le m\le150000d_m$ we use Theorem~7.1 of
\href{https://arxiv.org/pdf/1305.3087v1}{Platt's preprint}
and Theorem~9.1 of the
\href{https://research-information.bris.ac.uk/ws/portalfiles/portal/67056136/platt_grh3.0.pdf}{accepted manuscript}
of \cite{P}. Both give verification for $m\le400000$ to height
$\max(10^8/m,200+3.75\cdot10^7d_m/m)\ge T$.
The abstract of the accepted manuscript refers to character parity,
whereas both theorem statements distinguish even and odd moduli.
Thus $d_m$ depends on the conductor, while $b$ depends on $\xi(-1)$.
The count $N_\xi(Y)$ in Theorem~5.2 of that manuscript includes
all zeros with $0<\Re s<1$, $|\Im s|\le Y$, including the real
axis, with multiplicity. We use Theorem~9.1 directly, avoiding
the counting formula at any exceptional endpoint. Conjugation
$L(\bar s,\bar\xi)=\overline{L(s,\xi)}$ preserves primitivity
and conductor, giving both signs of the ordinate.
For $m=1$ the heights $37500200$ and $1000$ are below $10^8$,
itself covered for $0<|\gamma|\le10^8$ by \cite[Theorem~1]{PT}.
For $0<s<1$,
\[
 (1-2^{1-s})\zeta(s)
 =\sum_{j\ge1}\big((2j-1)^{-s}-(2j)^{-s}\big)>0
\]
follows by continuation from $\Re s>1$. Integrating $s t^{-s-1}$
on $[2j-1,2j]$ bounds the $j$th difference by $O(j^{-1-\sigma_0})$
on compact sets with $\Re s\ge\sigma_0>0$. This excludes real zeta
zeros in the strip. Modulo $2$ the sole character is induced from
modulus $1$. Thus $\beta=1/2$ for $|\gamma|<T$. We include
$|\gamma|=T$ in the high-zero estimate.

With $t=e^u$ we have $P(v):=M(1/2+iv)
=\int_{\mathbb R}e^{u/2}w(e^u)\exp(ivu)\,du$.
Differentiation inserts $iu$, preserving absolute convergence by
the bounds at zero and infinity. For the first two weights
$|w|=|\eta|$, so Parseval gives
\[
 \|P\|_2+\|P'\|_2
 =\sqrt{2\pi}\bigl(\|\eta\|_2+\|\eta(t)\log t\|_2\bigr)
 <16\sqrt{2\pi}.
\]
Indeed $\|\eta\|_2<2$. Using $\log^2t\le t^2+t^{-2}$,
$|\eta_+(t)|\le5te^{-t^2/2}$, $|\eta_*(t)|\le9t^2e^{-t^2/2}$ and
$\int_0^\infty t^{2j}e^{-t^2}\,dt=\Gamma(j+1/2)/2$ bounds the
squared logarithmic norms by $25\sqrt\pi(7/8)$ and
$81\sqrt\pi(19/16)$ respectively, both below $14^2$.
On each closed unit interval $I$, integrating $P'$ from a point
where $|P|\le\|P\|_{L^2(I)}$ gives
$\sup_I|P|\le\|P\|_{L^2(I)}+\|P'\|_{L^2(I)}$.
Split $[-\lceil T\rceil,\lceil T\rceil]$ into unit intervals,
assigning shared endpoints once. Each contains at most $40$ ordinates
by \eqref{eq:direct-count} with $j=0$. For $|\gamma|<T$ use
$|x^{\varrho-1}|=x^{-1/2}\le e^{-35}$ and apply Cauchy--Schwarz
to the interval norms of the first two weights to obtain
\[
 \sqrt m\sum_{|\gamma|<T}|M(\varrho)x^{\varrho-1}|
 \le40\sqrt{2m\lceil T\rceil}\,16\sqrt{2\pi}\,e^{-35}
 <2\cdot10^{-8},
\]
since $m(T+1)\le201\cdot300000+7.5\cdot10^7=1.353\cdot10^8$.
For the last weight the bound $|P(v)|\le150$ suffices.
Indeed use $25t^{3/2}(2+t+t^{-1})e^{-t^2}$ in the integral,
bounded by $100$ below one and $100t^3e^{-t^2}$ above it.
As $\int_0^\infty t^3e^{-t^2}\,dt=1/2$, this gives 150.
The contribution from these zeros is at most
$40\cdot2000\cdot150e^{-35}<10^{-8}$.

For $\theta T\ge80$ apply \eqref{eq:direct-count} to unit intervals
starting at $T+j$ and their negatives to get
\begin{align}
 \sum_{|\gamma|\ge T}e^{-\theta(|\gamma|-T)}
 &\le80\sum_{j\ge0}(1+j/T)e^{-\theta j}
 \le82(1+1/\theta).
 \label{eq:direct-geometric}
\end{align}
Here the series without the factor 80 equals
$(1-e^{-\theta})^{-1}(1+1/(T(e^\theta-1)))\le
(1+1/\theta)(1+1/(\theta T))$.
For the square weight take $\theta=1/5$. After removing
$e^{-\theta(|\tau|-400)}$ use
$e^{-u^2\cos(2/5)}\le e^{-u^2/4}$ and the power integrals in
\eqref{eq:direct-vertical}. Since $|x^{\varrho-1}|\le1$
and $\theta(T-400)=120$, the high zeros contribute at most
$2\cdot10^5\cdot82\cdot6e^{-120}<10^{-12}$.

For the first two weights take $\theta=80/D$.
Since $D\ge250$ and $D\ge62.5|\delta|$, in
\eqref{eq:direct-ray} we have
\[
 0<\theta\le0.32,\quad C\ge1-2\theta^2\ge0.7952,\quad
 A\le 2\pi\cdot80/62.5<8.05 .
\]
For $0\le\sigma\le1$ both $40u^\sigma$ and $4u^{\sigma+1}$
are at most $80+10u^2$, by $u^\sigma\le1+u\le2+u^2/4$
and $u^{\sigma+1}\le1+u^2$. Completing the square and extending
the positive integral to $\mathbb R$ gives
\[
 |M(\sigma+i\tau)|
 \le 5000\exp\bigl(-\theta(|\tau|-200)+A^2/(2C)\bigr).
\]
Indeed $A/C<11$, $1/C<2$, and
$\sqrt{2\pi/C}\,(80+10((A/C)^2+1/C))<5000$.
When $D<500$ we have $A^2/(2C)<41$.
When $D\ge500$ we have $C\ge0.9488$ and $A^2/(2C)<35$.
For both weights write $|\gamma|-200=D+(|\gamma|-T)$.
Then $\theta D=80$ and $\theta T\ge80$. With
$|x^{\varrho-1}|\le1$, $\sqrt m<548$ and
$D\sqrt m=3.75\cdot10^7d_m/\sqrt m\le7.5\cdot10^7$,
\eqref{eq:direct-geometric} gives
\[
 \begin{aligned}
  \sqrt m\sum_{|\gamma|\ge T}|M(\varrho)x^{\varrho-1}|
 &\le 5000\cdot82
 \begin{cases}
 548(1+500/80)e^{-39},&D<500,\\
 (548+7.5\cdot10^7/80)e^{-45},&D\ge500
 \end{cases}\\
 &<2\cdot10^{-8}.
 \end{aligned}
\]
Finally $\sqrt m|\mathcal R|\le
548(2\cdot10^5e^{-70}+10^{22}e^{-105})<10^{-12}$.
For the oscillating weights $M(1)=\widehat\eta(-\delta)$, so
\eqref{eq:direct-primitive} follows from
$2\cdot10^{-8}+2\cdot10^{-8}+10^{-12}<10^{-7}$.
For the square weight $M(1)$ is the integral in
\eqref{eq:direct-square} and the bound is $10^{-8}+2\cdot10^{-12}$.
Before rounding, \texttt{explicit.py} gives respective bounds
$3.546\cdot10^{-8}$ and $7.567\cdot10^{-9}$.
\end{proof}

For a character modulo $q$ in \eqref{eq:complete-major-arcs},
$m\mid q$ implies $m/d_m\mid q/d_q$, since division by $d_n$
only changes the exponent of $2$ from $j$ to $\max(j-1,0)$.
Hence $m/d_m\le r$ and $|\delta|<4rd_q/q\le4rd_m/m$.
By Lemma~\ref{lem:direct-explicit} we can take
\begin{equation}\label{eq:complete-errors}
 T(L)=E_+(L)=E_*(L)=10^{-7}
\end{equation}
as bounds for $|\epsilon_{\eta_+,1}|$,
$\sqrt m|\epsilon_{\eta_+,\xi}|$ and
$\sqrt m|\epsilon_{\eta_*,\xi}|$, respectively.

\subsection{Characters and primes dividing the denominator}\label{sec:gauss}

For $\alpha=a/q+\delta/x$ define
\begin{align*}
 F_\eta(\alpha)&=\frac1{\varphi(q)}
  \sum_{\chi\bmod q}\chi(a)\tau(\overline\chi)
     S_{\eta,\chi^*}(\delta/x,x),\\
 M_\eta(\alpha)&=\frac{\mu(q)}{\varphi(q)}x\widehat\eta(-\delta),\\
 \tau(\chi)&=\sum_{b\bmod q}\chi(b)e(b/q).
\end{align*}
Here $\chi^*$ denotes the primitive character inducing $\chi$.
For a given $n$ let $v=\prod_{p\mid(q,n)}p^{\operatorname{ord}_p(q)}$
and $q'=q/v$. Then $(n,q')=(v,q')=1$. The factor $\chi^*(n)$
vanishes unless the conductor divides $q'$. The surviving
characters are precisely the lifts of characters $\chi'$ modulo
$q'$, each once, by surjectivity of reduction on units. For these
$\chi^*(n)=\chi'(n)$. Expanding the Gauss sum gives
\[
 \begin{aligned}
  \frac1{\varphi(q)}\sum_{\chi\bmod q}
      \chi(a)\tau(\overline\chi)\chi^*(n)
   &=\frac1{\varphi(q)}
     \sum_{\substack{b\bmod q\\(b,q)=1}} e(b/q)
     \sum_{\chi'\bmod q'}\chi'(an)\overline{\chi'(b)}\\
   &=\frac1{\varphi(v)}
     \sum_{\substack{b\bmod q\\(b,q)=1\\b\equiv an\bmod q'}} e(b/q)
     =\frac{\mu(v)}{\varphi(v)}e(an/q).
 \end{aligned}
\]
Indeed, writing $b=an+kq'$ reduces $(b,q)=1$ to $(k,v)=1$
since every $p\mid v$ divides $n$. The remaining sum is the
Ramanujan sum at $1$, including $v=1$ or $q'=1$.

For a character of conductor $m$, inclusion--exclusion on
$(b,q)=1$ introduces $j\mid(q,b)$. For $(j,m)>1$ we have
$\chi^*(b)=0$. Otherwise $m\mid q/j$, so $b=jc$ gives
\[
 \tau(\chi)=\sum_{\substack{j\mid q\\(j,m)=1}}\mu(j)\chi^*(j)
       \sum_{c\bmod q/j}\chi^*(c)e(c/(q/j)).
\]
On each class modulo $m$ the inner phases form a complete
geometric sum of length $q/(jm)$. Only $j=q/m$ can contribute,
with $\chi^*(q/m)=0$ if $(q/m,m)>1$. Hence
\[
 \tau(\chi)=\mu(q/m)\chi^*(q/m)\tau(\chi^*),\qquad
 |\tau(\chi)|\le\sqrt m .
\]
Here $|\tau(\chi^*)|^2=m$ by finite Parseval in
Section~\ref{sec:direct-explicit}.
Only the principal character ($m=1$, Gauss sum $\mu(q)$) supplies
$M_\eta$. The factor $\sqrt m$ cancels the conductor factor in
\eqref{eq:direct-primitive}, so the average error is at most
$xE_\eta(L)$. The coefficient correction $1-\mu(v)/\varphi(v)$
has modulus at most two and vanishes for $(n,q)=1$. Thus
\begin{equation}\label{eq:complete-character-residual}
 \begin{aligned}
 |S_\eta-F_\eta|&\le
 2\sum_{p\mid q}\log p\sum_{k\ge1}|\eta(p^k/x)|=:b_\eta(q,x),\\
 |F_\eta-M_\eta|&\le xE_\eta(L).
 \end{aligned}
\end{equation}

By Section~\ref{sec:direct-explicit}, $\|h_{200}\|_\infty<5$.
The functions $te^{-t^2/2}$ and $t^2e^{-t^2/2}$ have total
variations below two and integrals $1$ and $\Phi<1.254$.
Comparison on $[(n-1)/x,n/x]$ gives
$|\sum_{n\ge1}f(n/x)-x\int_0^\infty f|\le\operatorname{Var}(f)$
for either function. As $\Lambda(n)\le\log n\le L+n/x$,
\begin{equation}\label{eq:complete-B}
 B(x):=\sum_n\Lambda(n)|\eta_+(n/x)|
\le5\{L(x+2)+1.254x+2\}<1000xL\qquad(L\ge70).
\end{equation}

Put $k_0=\lfloor L/\log p\rfloor$. There are $k_0$ powers
$p^k\le x$ with $k\ge1$, and
$\sum_{k>k_0}x/p^k=(x/p^{k_0+1})/(1-1/p)<2$. Thus
\[
 \sum_{k\ge1}|\eta(p^k/x)|
 \le\frac{\|\eta\|_\infty}{\log2}L+2\|t\eta\|_\infty.
\]
Since $\sum_{p\mid q}\log p\le\log q\le\log Q$,
\eqref{eq:complete-norm-inputs}--\eqref{eq:complete-star-norms}
yield the uniform bounds
\begin{equation}\label{eq:complete-b}
 b_+(q,x)\le42L,\qquad b_*(q,x)\le54L\qquad(L\ge70).
\end{equation}
These bounds retain the contribution from every prime dividing the modulus.

\subsection{The major-arc square norm}

Let $J=\int_{\mathfrak M}|S_{\eta_+}|^2$ and
$\mathcal L=x^{-1}\int_{\mathfrak M}|M_{\eta_+}|^2$.
At fixed $q,\delta$, character orthogonality gives the exact identity
\[
 \sum_{(a,q)=1}|F_{\eta_+}(a/q+\delta/x)|^2
  =\frac1{\varphi(q)}\sum_{\chi\bmod q}
        |\tau(\overline\chi)|^2|S_{\eta_+,\chi^*}(\delta/x,x)|^2.
\]
The principal term differs from
$\mu^2(q)x^2|\widehat\eta_+(-\delta)|^2/\varphi(q)$ by at most
\[
 \frac{\mu^2(q)x^2}{\varphi(q)}
       \left(2T(L)|\widehat\eta_+(-\delta)|+T(L)^2\right).
\]
For nonprincipal $\chi$ we have
$|\tau(\overline\chi)|^2 |S_{\eta_+,\chi^*}|^2
 \le m\cdot x^2 E_+(L)^2/m$, so their combined contribution
after division by $\varphi(q)$ is at most $x^2E_+(L)^2$.

The integer sieve gives
\begin{align}
 Q_r&:=\sum_{\substack{q\le r\\q\text{ odd}}}
               \frac{\mu^2(q)}{\varphi(q)}
       \in(6.79877917312350,6.79877917312351),\nonumber\\
 2Q_r&<13.6,\qquad 2Q_r<\log r+1.7,\nonumber\\
 2\sum_{\substack{q\le r\\q\text{ odd}}}
              \frac{\mu^2(q)}{q\varphi(q)}&<2.59147,\nonumber\\
 \sum_{\substack{q\le r\\q\text{ odd}}}
              \frac{\mu^2(q)q}{\varphi(q)}
       &<0.64787r+\tfrac14\log r+0.425.
 \label{eq:complete-finite-sums}
\end{align}
In \texttt{major.py}, start with $\varphi(n)=n$, $\mu^2(n)=1$ for
$1\le n\le r$. For each prime $p\le r$ multiply $\varphi(n)$ by
$(p-1)/p$ on multiples of $p$ and set $\mu^2(n)=0$ on multiples of
$p^2$. The last two left sides, including the displayed factor $2$
in the former, lie in $(2.59145,2.59146)$ and $(75002.51,75002.52)$.
For all denominators, writing $H_n=\sum_{j=1}^n1/j$, we have
\begin{equation}\label{eq:complete-harmonic}
 \sum_{\substack{q\le r\\q\text{ odd}}}\frac1q
  +\sum_{\substack{q\le2r\\q\text{ even}}}\frac2q
 =2H_r-\tfrac12H_{\lfloor r/2\rfloor}
 \le2(\log r+1).
\end{equation}

For complex $z,w$ we have
$\big||z|^2-|w|^2\big|\le |z-w|(2|z|+|z-w|)$.
Thus \eqref{eq:complete-B} and \eqref{eq:complete-b} give
\[
 \left|\sum_{(a,q)=1}|S_{\eta_+}|^2
             -\sum_{(a,q)=1}|F_{\eta_+}|^2\right|
 \le q(2B(x)42L+(42L)^2)<86000qxL^2.
\]
Each arc has width $8rd_q/(qx)\le16r/(qx)$. For the principal
error Cauchy--Schwarz and Parseval give
$\int_{-D_q}^{D_q}|\widehat\eta_+(-\delta)|\,d\delta
\le U_+\sqrt{8rd_q/q}$.
Every even squarefree denominator pairs with its odd half $q$,
since $\varphi(2q)=\varphi(q)$ and $d_{2q}/(2q)=d_q/q$.
Hence by \eqref{eq:complete-finite-sums} and Cauchy--Schwarz,
\[
 \sum_{q\le rd_q}\frac{\mu^2(q)\sqrt{d_q/q}}{\varphi(q)}
 \le\left(2Q_r\sum_{q\le rd_q}\frac{\mu^2(q)d_q}{q\varphi(q)}\right)^{1/2}
 <\sqrt{13.6\cdot2.59147}<6 .
\]
After summation over $a$, integration in $J/x$ carries
$d\delta/x^2$. Thus the principal cross term costs at most
$2T(L)U_+\sqrt{8r}\cdot6$ and the principal square error
at most $8r\cdot2.59147\,T(L)^2$. For the other characters use
\eqref{eq:complete-harmonic} on $8r E_+(L)^2\sum_q d_q/q$.
For the primes dividing the modulus multiply $86000qxL^2$ by
$16r/(qx)$, sum over at most $Q$ denominators and divide by $x$.
Hence
\begin{equation}\label{eq:complete-DJ}
 \begin{aligned}
 \left|J/x-\mathcal L\right|&\le D_J(L),\\
 D_J(L)&:=12 U_+\sqrt{8r}\,T(L)+8r\cdot2.59147\,T(L)^2\\
 &\quad+16r(\log r+1)E_+(L)^2+86000(16r)QL^2e^{-L}.
 \end{aligned}
\end{equation}

The same pairing gives
\[
 \mathcal L=2\sum_{\substack{q\le r\\q\text{ odd}}}
 \frac{\mu^2(q)}{\varphi(q)}
 \int_{-4r/q}^{4r/q}|\widehat\eta_+(t)|^2\,dt.
\]
Thus
\begin{align}
 \mathcal L&\le\mathcal L_+:=2Q_rU_+^2,\nonumber\\
 \mathcal L&\ge\mathcal L_-:=2Q_r(0.8001287)^2
    -(\log r+1.7)(2(0.8001288)d+d^2)\nonumber\\
 &\hspace{24mm}
   -\frac{2(32.503)^2}{5\pi^6 8^5}
       \left(0.64787+\frac{\log r/4+0.425}{r}\right).
 \label{eq:complete-L-bounds}
\end{align}
Indeed for $f=\widehat\eta_+$, $g=\widehat\eta_\circ$ and any
interval $I$ we have
\[
 \int_I\big||f|^2-|g|^2\big|
 \le \|f-g\|_2(2\|g\|_2+\|f-g\|_2)
 \le d(2\|\eta_\circ\|_2+d)
\]
by Cauchy--Schwarz and Parseval. The sum of the weights of these
intervals is $2Q_r<\log r+1.7$. The function $\eta_\circ$ and its
first two derivatives vanish at the endpoints of its support.
Three integrations by parts thus give
$|\widehat\eta_\circ(t)|\le\|\eta_\circ'''\|_1/(2\pi|t|)^3$,
where the third derivative is taken almost everywhere. The
discarded integral on both half-lines is bounded by
\[
 \frac{2\|\eta_\circ'''\|_1^2}{(2\pi)^6}
 \int_{4r/q}^\infty t^{-6}\,dt
 =\frac{\|\eta_\circ'''\|_1^2q^5}{5\pi^6(8r)^5}.
\]
Pair $q$ with $2q$, use $q^5\le r^4q$ for odd $q\le r$ and apply
\eqref{eq:complete-finite-sums} and \eqref{eq:major-derivatives}.

Directed rounding in \texttt{major.py} applied to
\eqref{eq:complete-L-bounds} and \eqref{eq:complete-DJ} gives
\[
 \mathcal L_+<8.705309383,\qquad
 \mathcal L_->8.7051759409,\qquad
 D_J(70)<0.001053 .
\]
For $\mathcal L_-$ use the lower endpoint of $Q_r$ and round both
losses up. By \eqref{eq:complete-errors} only $L^2e^{-L}$ varies
in $D_J$, decreasing for $L\ge70$. Thus for every real $x\ge e^{70}$,
independently of the cubic integral,
\[
 J/x\le A(L):=\mathcal L_++D_J(L)\le A(70)
 <8.705309383+0.001053<8.706363 .
\]

\subsection{Comparison of the cubic products}

For either weight, the principal piece satisfies
\begin{equation}\label{eq:complete-principal-norm}
 \int_{\mathfrak M}|M_\eta|^2
 \le xP_r\|\eta\|_2^2,\qquad
 P_r=\sum_{q\le r\gcd(q,2)}\frac{\mu^2(q)}{\varphi(q)}
       =2Q_r<13.6.
\end{equation}
Sum over the $\varphi(q)$ arcs at each $q$, change variables to
$\delta$, extend to $\mathbb R$ and apply Parseval.
Abbreviate $S_{\eta_+},S_{\eta_*}$ by $S_+,S_*$ and likewise
for $M$. Take $B_+=13.6(0.800132)^2$, $B_*=13.6(1.77082)$.
Let $\Delta_{\rm cub}$ be the integral of
\[
 S_+^2S_*-M_+^2M_*=(S_*-M_*)S_+^2+M_*(S_+-M_+)(S_++M_+)
\]
against $e(-N\alpha)$ on $\mathfrak M$, divided by $x^2$.
Apply \eqref{eq:complete-character-residual} and \eqref{eq:complete-b}
to the differences, then Cauchy--Schwarz and the triangle inequality
to the second product to obtain
\[
 x^2|\Delta_{\rm cub}|\le (xE_*+54L)J+
 (xE_++42L)\|M_*\|_2\big(\sqrt J+\|M_+\|_2\big).
\]
Here both norms are restricted to the major arcs. Using
$J\le xA(L)$ and \eqref{eq:complete-principal-norm} gives
\begin{equation}\label{eq:complete-product-error}
\begin{aligned}
 |\Delta_{\rm cub}|&\le E_*A+E_+\sqrt{B_*}(\sqrt A+\sqrt{B_+})\\
 &\quad+\frac Lx\{54A+42\sqrt{B_*}(\sqrt A+\sqrt{B_+})\}\\
 &<E_*A+E_+\sqrt{B_*}(\sqrt A+\sqrt{B_+})+2000Le^{-L}.
\end{aligned}
\end{equation}
In the braces, the preceding square norm bound $A(L)<8.706363$
gives $54A+42\sqrt{B_*}(\sqrt A+\sqrt{B_+})<1692$.

\subsection{Completion of the principal integral}

For $u\ge1$ we prove the following bounds directly, with a slightly
weaker first constant than in \cite[(C.9), (C.16), (C.17)]{H}.
\begin{equation}\label{eq:complete-arithmetic-tails}
\begin{aligned}
 \sum_{q\ge1}\frac{\mu^2(q)}{\varphi(q)^2}&<2.82643,\\
 \sum_{\substack{q\ge u\\q\text{ odd}}}
    \frac{\mu^2(q)}{\varphi(q)^2}&\le\frac{2.15502}{u},&
 \sum_{\substack{q\ge u\\q\text{ even}}}
    \frac{\mu^2(q)}{\varphi(q)^2}&\le\frac{4.31004}{u}.
\end{aligned}
\end{equation}
Put $D=\sum_{a\ {\rm odd}}\mu^2(a)/a^2$. Its Euler product is
$\prod_{p>2}(1+p^{-2})=\zeta(2)/((1+2^{-2})\zeta(4))=12/\pi^2$.
For all $v>0$,
$\sum_{a\ge v,\,a\ {\rm odd}}\mu^2(a)/a^2\le D/v$.
This is immediate for $v\le1$. For $n=\lceil v\rceil\ge2$
the tail $T_n$ is at most $1/n^2+1/n$ by integral comparison.
Thus $(n-1)T_n<1\le D-T_n$ by the term at $a=1$, giving
$T_n\le D/n\le D/v$.
Let $b$ be squarefree and write
$w(b)=\prod_{p\mid b}(2p-1)/(p-1)^2$.
For squarefree $q$ we have $(q/\varphi(q))^2=\sum_{b\mid q}w(b)$.
Writing $q=ab$ with $b$ squarefree and dropping $(a,b)=1$ gives
\[
 \begin{aligned}
  \sum_{\substack{q\ge u\\q\text{ odd}}}
     \frac{\mu^2(q)}{\varphi(q)^2}
  &\le\sum_{\substack{b\text{ odd}\\ b\text{ squarefree}}}
      \frac{w(b)}{b^2}
      \sum_{\substack{a\ge u/b\\a\text{ odd}}}\frac{\mu^2(a)}{a^2}\\
  &\le \frac{D}{u}\prod_{p>2}
     \left(1+\frac{2p-1}{p(p-1)^2}\right)\qquad(u>0).
 \end{aligned}
\]
Pairing even squarefree denominators with their odd halves gives
the third bound by using $u/2$. The full sum in
\eqref{eq:complete-arithmetic-tails} equals $\prod_p(1+1/(p-1)^2)$.
For $P=2000000$ the partial products for the full sum and the
odd coefficient before multiplication by $D$ are at most
$2.826419906$ and $1.772431018$, respectively. To check, sieve
up to $P$ and start each accumulator at $A=10^{30}$. For a
factor $1+a/b$ replace $A$ by $A+\lceil Aa/b\rceil$, omitting
$p=2$ in the second product. Divide by $10^{30}$ at the end.
Since $\log(1+w)\le w$ for $w\ge0$, the logarithmic tails are at
most $1/(P-1)$ and $2/(P-1)$ by comparison with $\sum_{n>P}(n-1)^{-2}$.
Using $\exp(v)\le(1-v)^{-1}$ for $0\le v<1$ gives the bounds
\[
 2.826419906\,\frac{1999999}{1999998}<2.82643,\qquad
 \frac{12\cdot1.772431018}{(3.1415926)^2}\,
 \frac{1999999}{1999997}<2.15502.
\]
Here $3.1415926$ bounds $\pi$ from below.

Write $I_M=\int_{\mathfrak M}M_+^2 M_* e(-N\alpha)\,d\alpha$.
Since $N/x=\rho$, inserting $M_+^2M_*$, changing variables to
$\delta$ and summing over reduced numerators gives
\[
 \frac{I_M}{x^2}=
 \sum_{q\le rd_q}\frac{\mu(q)^3 c_q(-N)}{\varphi(q)^3}
 \int_{|t|<D_q}\widehat\eta_+(-t)^2\widehat\eta_*(-t)e(-\rho t)\,dt .
\]
Replacing $\widehat\eta_+^2$ by $\widehat\eta_\circ^2$ costs at most
$2.82643\Phi\,\|\eta_\circ\|_2^2(2+\epsilon)\epsilon$,
where $\epsilon=d/0.8001287$. Indeed, factorization,
Cauchy--Schwarz and Parseval bound the $L^1$ norm of the
difference by $d(2\|\eta_\circ\|_2+d)$. Now use
$d\le\epsilon\|\eta_\circ\|_2$, $|\widehat\eta_*|\le\Phi$,
$|c_q(-N)|\le\varphi(q)$ and \eqref{eq:complete-arithmetic-tails}.

For each frequency $t$ put $u(t)=r$ if $|t|\le4$, and
$u(t)=4r/|t|$ otherwise.
An omitted denominator has either $q/d_q>r$ or
$|t|\ge4rd_q/q$. Hence $q/d_q\ge u(t)$, including equality
at an open endpoint. The absolute sum
of omitted coefficients is at most $4.31004/u(t)$, by applying
\eqref{eq:complete-arithmetic-tails} at $u(t)$ and $2u(t)$
for odd and even $q$ respectively when $u(t)\ge1$. Otherwise
the full sum is $<2.82643<4.31004/u(t)$.
For $|t|\le4$ use Parseval. For $|t|>4$ use
$|\widehat\eta_\circ(t)|\le\|\eta_\circ'''\|_1/(2\pi |t|)^3$.
Thus the completion error in $I_M/x^2$ is at most
\[
 \frac{\Phi}{r}\left(
    4.31004\|\eta_\circ\|_2^2+
    \frac{1.07751}{\pi^6}\frac{\|\eta_\circ'''\|_1^2}{8^5}
 \right).
\]
Indeed on $|t|>4$ the coefficient bound is $1.07751|t|/r$,
and $2(2\pi)^{-6}\int_4^\infty t^{-5}\,dt=1/(\pi^6 8^5)$.
Round $1.07751/\pi^6$ up to $0.0012$ and use
$\|\eta_\circ'''\|_1<32.503$.
The completed sum and integral may be interchanged by
\eqref{eq:complete-arithmetic-tails} and the bound
$\Phi\|\eta_\circ\|_2^2$ for the absolute Fourier integral.
The coefficient sum is $C_0(N)$. The ordinary convolution
$\eta_\circ*\eta_\circ*\eta_*$ is continuous since the first two
factors are continuous with compact support and the third is
integrable. After $t\mapsto-t$, Fourier inversion gives its
value $C(14/5)$ at $\rho$. Consequently
\begin{equation}\label{eq:complete-completion-K}
\begin{aligned}
 \left|I_M/x^2-C_0(N)C(14/5)\right|&\le \Phi K,\\
 K&=2.82643(0.80013)^2(2+\epsilon)\epsilon\\
  &\quad+\frac{4.31004(0.80013)^2+0.0012(32.503)^2/8^5}{r}\\
  &<2.939\cdot10^{-5}.
\end{aligned}
\end{equation}

\subsection{The cubic integral and the captured square mass}

Combining \eqref{eq:complete-product-error} and
\eqref{eq:complete-completion-K}, define
\[
 \mathcal E(L)=2.939\cdot10^{-5}\Phi
       +E_*(L)A(L)
       +E_+(L)\sqrt{B_*}(\sqrt{A(L)}+\sqrt{B_+})
       +2000Le^{-L}.
\]
By \eqref{eq:complete-errors} and the square norm estimate,
$A(L)$ and $Le^{-L}$ decrease for $L\ge70$, so
$\mathcal E(L)\le\mathcal E(70)$. Substitution gives
\[
 \mathcal E(70)<0.00004063,
  \qquad 1.32031(0.59444)-0.00004063=0.7848044464.
\]
The normalized cubic integral differs from $C_0(N)C(14/5)$ by
at most $\mathcal E(L)$. Taking real parts and applying
\eqref{eq:major-singular} and Lemma~\ref{lem:new-main-convolution}
proves the following.

\begin{proposition}\label{prop:complete-major}
For odd $N$, $x=N/(14/5)$ and $\log x\ge70$,
\[
 \operatorname{Re}\int_{\mathfrak M}
 S_{\eta_+}(\alpha,x)^2S_{\eta_*}(\alpha,x)e(-N\alpha)\,d\alpha
 >0.7848x^2.
\]
\end{proposition}

The square norm argument used only the scale and the arc geometry.
Thus for every real $x\ge e^{70}$, \eqref{eq:complete-DJ} and
\eqref{eq:complete-L-bounds} give
\[
 \frac{J}{x}\ge\mathcal L_- - D_J(70)
 >8.7051759409-0.001053=8.7041229409>8.70381149 .
\]
For any decomposition
$S_{\eta_+}=S_1+S_2$ in $L^2(\mathbb R/\mathbb Z)$, put
$E_2=\int_{\mathbb R/\mathbb Z}|S_2|^2$. The triangle inequality
on $\mathfrak M$ and
$\|S_2\|_{L^2(\mathfrak M)}\le\sqrt{E_2}$ imply
\begin{equation}\label{eq:complete-captured}
 \int_{\mathfrak M}|S_1|^2\ge(\sqrt J-\sqrt{E_2})_+^2 .
\end{equation}
We apply this inequality only after deriving \eqref{eq:k1minor-E}
for the prime decomposition from elementary prime estimates.
\section{The minor arcs}\label{sec:k1minor}

For real $x\ge e^{70}$ put $L=\log x$, $r_0=150000$, $\sigma=670$,
$\vartheta=3/10$, $a_r=1/5$ and $r_1=b_L=a_rx^\vartheta$. Write $h=\eta_*$ and
$\mathfrak m_{r_0,x}=(\R/\Z)\setminus\mathfrak M_{r_0,x}$.
We bound $|S_h|$ off $\mathfrak M_{r,x}$ for $r_0\le r\le r_1$,
then integrate against the square of a prime sum.

\subsection{Two pointwise bounds}

For $r\ge1$ refine the bound $\nu(r)=4.1+0.112\log r$ of
Lemma~\ref{lem:elementary-primes} to
\[
 \frac{q}{\varphi(q)}\le\nu^\sharp(r):=
 \min\{\nu(r),5.214+0.30\max(0,\log(r/r_0))\}
 \qquad(1\le q\le r,\ q\in\Z).
\]
Indeed, below $2\cdot3\cdot5\cdot7\cdot11\cdot13\cdot17=510510$
at most six primes divide $q$, so $q/\varphi(q)\le30030/5760<5.214$.
At $r=510510$ the second entry exceeds the first by more than $0.00939$,
and the difference increases with slope $0.188$ in $\log r$ thereafter.
Thus $\nu^\sharp=\nu$ for $r\ge510510$.

For $z>1$ put $T=z^{1/3}$ and $\ell_z=\log T$. Define
$R_{z,t}$ for $2\le t\le T/3$, $A_z(r)$ and $g_z(r)$ for
$e<r\le T/6$, and $B(r)$ for $r\ge1$, by
\begin{align*}
 R_{z,t}&=0.41415+0.27125\log\left(
  1+\frac{\log(4t)}{2\log(9T/(2.004t))}\right),\\
 A_z(r)&=\frac{(R_{z,2r}\log(2r)+0.78)\sqrt{\nu^\sharp(r)}+2.44}{\sqrt{2r}},
 \qquad C_z=4z^{-1/6},\\
 B(r)&=\frac{\nu(r)+1.75\log(2r)+3}{r},\qquad
 g_z(r)=A_z(r)+B(r)+C_z,\\
 h_{\mathrm{pt}}(z)&=1.8\ell_z^{3/2}z^{-1/6}
              +(50000\ell_z+50\ell_z^2)z^{-1/3}.
\end{align*}
Only $A_z$ uses the refinement.
For $z\ge e^{56.64}$ and $2\alpha=a/q+\delta/z$ with
$(a,q)=1$, $1\le q\le Q_z=3T^2/4$, $|\delta|/z\le1/(qQ_z)$,
put $s=q\max(1,|\delta|/8)$. In the two cases below
Lemma~\ref{lem:corrected-pointwise} gives
\begin{equation}\label{eq:k1minor-compressed}
 \frac{|S_{\eta_2}(\alpha,z)|}{z}\le
 \begin{cases}
 g_z(s),&q\le T/6,\quad s\ge\sigma,\\
 h_{\mathrm{pt}}(z),&q>T/6.
 \end{cases}
\end{equation}
In the first case $s\le T/6$ since $q|\delta|\le4T/3$.

\begin{lemma}\label{lem:k1minor-monotone}
For fixed $z$, $A_z$, $B$ and $g_z$ decrease on $[\sigma,T/6]$
when nonempty. The function $h_{\mathrm{pt}}$ decreases for $z>e^9$.
\end{lemma}
\begin{proof}
Differentiate in $\log r>6$. With $a=\log(8r)$ and
$\ell=\log(9T/(4.008r))\ge\log(54/4.008)>5/2$,
\[
 (\log(1+a/(2\ell)))'=\frac{\ell+a}{\ell(2\ell+a)}<1/\ell,\qquad
 (\log R_{z,2r})'<\frac{0.27125}{0.41415(5/2)}<0.262 .
\]
Both $\nu$ and $\nu^\sharp$ are continuous and nondecreasing. On each
smooth piece their logarithmic derivatives lie in $[0,1/10)$, since
$0.112/\nu<1/10$ and $0.30/5.214<1/10$. Thus the logarithmic
derivative of $R_{z,2r}\log(2r)\sqrt{\nu^\sharp(r)/r}$ is at most
$0.262+1/6+1/20-1/2<0$. The other terms of $A_z$ and $B$ decrease
as well, and continuity joins the pieces. In $\log z$ the two terms of
$h_{\mathrm{pt}}$ have logarithmic derivatives bounded by
$3/(2\log z)-1/6$ and $2/\log z-1/3$.
\end{proof}

\begin{lemma}\label{lem:comparison}
For $L\ge70$ we have $r_0<b_L\le x^{1/3}/6$ and
$h_{\mathrm{pt}}(x)\le A_x(r)+C_x$ for $r_0\le r\le b_L$.
\end{lemma}
\begin{proof}
We have $b_L\ge a_re^{21}>510510$ and $6a_re^{-70(1/3-\vartheta)}<1$.
By Lemma~\ref{lem:k1minor-monotone} it suffices to compare at $b_L$,
where $\nu^\sharp=\nu$. Write $k=\log(9/(4.008a_r))$.
Since $\vartheta=9(1/3-\vartheta)$ and $\log(8a_r)<9k$, the ratio
\[
 \frac{\log(8b_L)}{2\log(9x^{1/3}/(4.008b_L))}
 =\frac{\vartheta L+\log(8a_r)}{2((1/3-\vartheta)L+k)}
\]
increases to $9/2$. Thus $R=R_{x,2b_L}$ increases. In
$Y=e^{0.15L}A_x(b_L)$ the denominator is constant and the leading
summand $R\log(2b_L)\sqrt{\nu(b_L)}$ accounts for a fraction exceeding
$0.41415\cdot19/(0.41415\cdot19+0.78+2.44/2)>0.79$ of the numerator.
Indeed $\nu(b_L)>4$ and $19<\log(2b_L)<\vartheta L$. The leading summand has
logarithmic derivative greater than $\vartheta/\log(2b_L)>1/L$, and the
remaining terms are nondecreasing.
Hence $Y'/Y>0.79/L$.

With $Q=1.8(L/3)^{3/2}>200$ we have
\[
 H=e^{0.15L}(h_{\mathrm{pt}}(x)-C_x)
  =(Q-4)e^{-L/60}+(50000L/3+50L^2/9)e^{-11L/60}.
\]
The first term has logarithmic derivative
$3Q/(2L(Q-4))-1/60<1.54/L-1/60<0.374/L$.
For the second it is at most $2/L-11/60<0$.
Thus $H/Y$ decreases. At $L=70$, \texttt{minor.py} gives
\begin{equation}\label{eq:terminal-start}
 A_{e^{70}}(b_{70})>0.00180001,\qquad C_{e^{70}}>0.00003429,
 \qquad h_{\rm pt}(e^{70})<0.00182747.
\end{equation}
Since $0.00180001+0.00003429>0.00182747$, the claim follows.
\end{proof}

\subsection{Rational approximation at a variable scale}

At scale $wx$ we need $q\le Q_{wx}=w^{2/3}Q_x$ and
$|2\alpha-a/q|\le1/(qQ_{wx})$. The first restriction tightens for
$w<1$, the second for $w>1$. Following
\cite[README, discussion of Proposition~11.2.3$'$]{Reams}, we choose
a new approximation at each retained scale $wx$. For $u>0$,
Lemma~\ref{lem:elementary-primes} and the support of $\eta_2$ give
\begin{equation}\label{eq:k1minor-trivial}
 |S_{\eta_2}(\alpha,u)|\le S_{\eta_2}(0,u)
 \le4\log2\,\psi(u)\le8(\log2)u<6u.
\end{equation}
The absolute sum at $wx$ has integral at most $6x\Phi$ against
$\phi(w)\,dw/w$, so
\begin{equation}\label{eq:k1minor-convolution}
 S_h(\alpha,x)=\int_0^\infty
 S_{\eta_2}(\alpha,wx)\phi(w)\,\frac{dw}{w}.
\end{equation}
Fix $r_0\le r\le r_1$, $\alpha\notin\mathfrak M_{r,x}$,
$\varepsilon=\sigma/r$. For $0<w<\varepsilon$ the contribution
to \eqref{eq:k1minor-convolution}, in modulus and divided by $x$, is at most
\begin{equation}\label{eq:k1minor-small-w}
 6\int_0^\varepsilon\phi(w)\,dw\le2\varepsilon^3.
\end{equation}
For $w\ge\varepsilon$ put $z=wx$ and $R=\min(w,1)r$. Then
$\log z\ge\log(\sigma/a_r)+(1-\vartheta)L\ge\log3350+49>57.11671>56.64$.
We have $R\ge\sigma$ and
$R/z^{1/3}=\min(w^{2/3},w^{-1/3})r/x^{1/3}\le1/6$
by Lemma~\ref{lem:comparison}. Since $R\le r$ and $R/z\le r/x$,
both the denominator limits and the half-widths give
$\mathfrak M_{R,z}\subseteq\mathfrak M_{r,x}$.

For a real lift of $\alpha$ choose $2\alpha=a/q+\delta/z$ as in
\eqref{eq:k1minor-compressed} by the circular gap argument in
Appendix~\ref{app:pointwise}.
If $q\le T/6$ then $s\ge R$. Indeed this holds for $q>R$.
Otherwise $a/(2q)$ reduces to denominator $q'=2q$ for odd $a$
and $q'=q$ for even $a$ (then $q$ is odd).
Thus $q'/\gcd(q',2)=q$ and exclusion from $\mathfrak M_{R,z}$ gives
\[
 \frac{|\delta|}{2z}\ge
 \left\|\alpha-\frac{a}{2q}\right\|_{\R/\Z}\ge\frac{4R}{qz},
\]
including an open arc endpoint. Hence $g_z(s)\le g_z(R)$.

\subsection{Combining the alternatives before integration}

Put $d_w=\max(1,w^{-1})$. For $\varepsilon\le w\le1$ replacing
$(x,r)$ by $(wx,wr)$ increases the denominator logarithm in
$R_{x,2r}$ by $-(2/3)\log w$, while $\log(8r)$, $\nu(r)$ and
$\nu^\sharp(r)$ do not increase. For $w\ge1$ we have $R=r$ and
$R_{wx,2r}\le R_{x,2r}$. Thus
\[
 A_{wx}(R)\le\sqrt{d_w}A_x(r),\quad B(R)\le d_wB(r),\quad
 C_{wx}\le\sqrt{d_w}C_x .
\]
Using $0<\log(wx)\le L$ for $w\le1$ and monotonicity for $w\ge1$ gives
$h_{\mathrm{pt}}(wx)\le d_w^{1/3}h_{\mathrm{pt}}(x)$.
Apply Lemma~\ref{lem:comparison} at $x$ to obtain
\[
 \frac{|S_{\eta_2}(\alpha,wx)|}{wx}
 \le\max\{g_{wx}(R),h_{\mathrm{pt}}(wx)\}
 \le\sqrt{d_w}\bigl(A_x(r)+C_x\bigr)+d_wB(r).
\]
This counts $C_x$ once. The sum is measurable and the bound independent
of the chosen fraction. Dividing \eqref{eq:k1minor-convolution} by $x$
leaves the measure $\phi(w)\,dw$. Its two relevant moments satisfy
\begin{equation}\label{eq:k1minor-b}
 b:=\int_0^\infty\phi(w)d_w\,dw
 =\Phi+1-e^{-1/2}-\sum_{j=0}^\infty\frac{(-1)^j}{2^j j!(2j+3)}
 <1.397690 .
\end{equation}
Indeed on $[0,1]$ integrate $we^{-w^2/2}$ and expand $w^2e^{-w^2/2}$.
Truncating the sum at $j=47$ bounds $b$ from above with error
$\le1/(2^{48}48!\,99)$. Since $w^{3/2}-w^2\ge0$ there,
$e^{-v}\le1-v+v^2/2$ for $v\ge0$ and $\pi<3.141593$ give
\begin{align*}
 \beta_*&:=\int_0^\infty\phi(w)\sqrt{d_w}\,dw
 =\Phi+\int_0^1(w^{3/2}-w^2)e^{-w^2/2}\,dw\\
 &<1.253315+\tfrac1{15}-\tfrac1{90}+\tfrac1{728}<1.31025 .
\end{align*}
Extending both positive integrals down to zero and adding
\eqref{eq:k1minor-small-w} gives, outside $\mathfrak M_{r,x}$,
\begin{equation}\label{eq:k1minor-envelope}
 |S_h(\alpha,x)|\le xG_x(r),\quad
 G_x(r)=\beta_*(A_x(r)+C_x)+bB(r)+2(\sigma/r)^3 .
\end{equation}
All four terms are continuous, nonnegative and nonincreasing on
$[r_0,r_1]$.

\subsection{The square mass on the primes}\label{sec:prime-mass}

Split $S_{\eta_+}=S_1+S_2$ with
$S_1(\alpha)=\sum_{p>\sqrt x}(\log p)\eta_+(p/x)e(\alpha p)$
summed over primes. By absolute convergence and Parseval,
\[
 S:=\int_{\R/\Z}|S_1|^2
   =\sum_{p>\sqrt x}(\log p)^2|\eta_+(p/x)|^2 .
\]
\begin{lemma}\label{lem:major-prime-square}
For $x\ge e^{70}$ we have
\begin{equation}\label{eq:k1minor-S}
 S\le\sum_{n\ge1}\Lambda(n)(\log n)|\eta_+(n/x)|^2
       \le cxL,\qquad c=0.640211 .
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows by positivity. By \eqref{eq:direct-square}
the middle expression divided by $x$ is at most
$L\|\eta_+\|_2^2+\int_0^\infty\eta_+(t)^2\log t\,dt+10^{-7}L$.
For $D=\eta_+-\eta_\circ$, \eqref{eq:complete-norm-inputs} gives
$\|D\|_2\le d=2.42942\cdot10^{-6}$, so
$\|\eta_+\|_2^2\le(0.8001288+d)^2=0.6402099842931606735364<0.640210$.
The coarser bound $0.800132^2=0.640211217424$ would exceed $c$.
Pairing $t=1\pm u$ and using $\log(1-u^2)\le-u^2$ gives
\begin{align*}
 \int_0^\infty\eta_\circ(t)^2\log t\,dt
 &=\int_0^1(1-u^2)^6 e^{-u^2}\log(1-u^2)\,du\\
 &\le-(3/4)^6 e^{-1/4}\int_0^{1/2}u^2\,du<-0.005 .
\end{align*}
Here $\|\eta_\circ\log t\|_2<2$ since $\|\eta_\circ\|_\infty=1$
and $\int_0^2\log^2t\,dt<3$. By the Mellin tail bound of
Section~\ref{sec:major}, $|D(t)|\le0.000027\,te^{-t^2/2}$,
so the logarithmic moments converge absolutely and
$\|tD\|_2\le0.000027\|\phi\|_2<1$ as $\|\phi\|_2^2=3\sqrt\pi/8$.
By Cauchy--Schwarz and $\log t\le t$,
\[
 \int_0^\infty(2\eta_\circ D+D^2)\log t\,dt
 \le 2\|\eta_\circ\log t\|_2\|D\|_2+\|D\|_2\|tD\|_2
 \le5d<0.000013 .
\]
Thus the logarithmic moment is negative and $0.640210+10^{-7}<c$.
\end{proof}

For proper prime powers Lemma~\ref{lem:elementary-primes} gives, for $t\ge1$,
\[
 A_2(t):=\sum_{\substack{n\le t\\n\ \mathrm{nonprime}}}\Lambda(n)^2
 \le(\log t)(\psi(t)-\theta(t))\le9\sqrt t\log t=:B_2(t).
\]
By \eqref{eq:complete-norm-inputs},
$|\eta_+(u)|\le m(u):=\min(1.07996,1.19073/u)$ for $u>0$.
With $g(t)=m(t/x)^2$, continuous and nonincreasing, integration by parts gives
\[
 \int_1^\infty g\,dA_2=\int_1^\infty A_2\,(-dg)
 \le\int_1^\infty B_2\,(-dg)
 =4.5\sqrt{x}\int_{1/x}^\infty(2+L+\log u)m(u)^2\,\frac{du}{\sqrt u}.
\]
Indeed $A_2(1)=B_2(1)=0$ and $B_2(t)g(t)=O_x(t^{-3/2}\log t)$.
Below one drop $\log u$, use the first bound in $m$ and extend to zero.
Above one use the second bound and $\int_1^\infty u^{-5/2}\log u\,du=4/9$.
This gives at most
\[
 4.5\sqrt{x}\left[(L+2)
 \left(2(1.07996)^2+\tfrac23(1.19073)^2\right)+\tfrac49(1.19073)^2\right]
 <\sqrt{x}\{14.76(L+2)+2.84\}.
\]
The primes $p\le\sqrt x$ contribute at most
$(1.07996)^2(L/2)\psi(\sqrt x)<1.167\sqrt x L$.
Thus by Parseval
\begin{equation}\label{eq:k1minor-E}
 E_2:=\int_{\R/\Z}|S_2|^2\le x\varepsilon_2(L),\qquad
 \varepsilon_2(L)=(16L+33)e^{-L/2}\le1153e^{-35}<7.3\cdot10^{-13},
\end{equation}
since $\varepsilon_2'(L)=-(8L+1/2)e^{-L/2}$.
By Section~\ref{sec:major}, $J/x>8.70381149$.
Using $(\sqrt{8.70381149}-10^{-6})^2>8.7038$
in \eqref{eq:complete-captured} gives
\begin{equation}\label{eq:k1minor-captured}
 \int_{\mathfrak M_{r_0,x}}|S_1|^2\ge(\sqrt J-\sqrt{E_2})_+^2
 \ge c_0x,\qquad c_0=8.7038.
\end{equation}

\subsection{The distribution on expanding arcs}

Put $s=cL$, $D_x=L/2+0.6394$, $H_x(r)=(\log(r+1)+2.0532)/D_x$
and $R_*=2000000$. Take $\gamma_L=0.16$ for $70\le L<850$ and
$\gamma_L=0.33$ for $L\ge850$. We have $S\ge c_0x>0$ and $r_0<R_*<r_1$.
The series for $S_1$ is absolutely convergent and supported on primes
$>\sqrt x$. Since $r_1<0.32x^{3/10}$,
Proposition~\ref{prop:direct-prime-sieve} gives
\begin{equation}\label{eq:k1minor-distribution}
 F(r):=S^{-1}\int_{\mathfrak M_{r,x}}|S_1|^2
 \le H_x(r)-\frac{\gamma_L}{D_x}\ind_{[r_0,R_*]}(r)
 \qquad(r_0\le r\le r_1).
\end{equation}
Also $H_x(r_1)<1$ since $r_1+1\le2r_1$ and
$(1/2-\vartheta)L+0.6394-\log(2a_r)-2.0532>0$.

For continuous, nonnegative, nonincreasing $f$ on $[r_0,r_1]$
and measurable $V\ge0$ satisfying $V\le xf(r)$ off
$\mathfrak M_{r,x}$ for every such $r$, we claim
\begin{equation}\label{eq:k1minor-functional-claim}
 x^{-2}\int_{\mathfrak m_{r_0,x}}V|S_1|^2\,d\alpha
 \le\mathcal T[f]-\frac{\gamma_L s}{D_x}\{f(r_0)-f(R_*)\},
\end{equation}
where
\begin{equation}\label{eq:k1minor-T}
 \mathcal T[f]=f(r_0)\{sH_x(r_0)-c_0\}
       +\frac{s}{D_x}\int_{r_0}^{r_1}\frac{f(r)}{r+1}\,dr
       +sf(r_1)\{1-H_x(r_1)\}.
\end{equation}
Let $d\mu=|S_1|^2\,d\alpha/S$ and
$\tau=\inf(\{r\in[r_0,r_1]:\alpha\in\mathfrak M_{r,x}\}\cup\{r_1\})$.
Off the initial arcs $V/x\le f(\tau)$ by taking $r\uparrow\tau$
(or directly at $r_0$ if $\tau=r_0$). Nesting identifies the arc
indicator with $\ind_{\{r>\tau\}}$ except possibly at $\tau$.
It is jointly measurable by the finite system of arc inequalities.
Since $-df$ has no atoms,
$f(\tau)=f(r_1)+\int_{r_0}^{r_1}\ind_{\mathfrak M_{r,x}}(\alpha)(-df(r))$.
By Tonelli and subtraction of the initial arcs,
\[
 \int_{\mathfrak m_{r_0,x}} f(\tau)\,d\mu
 = f(r_1)+\int_{r_0}^{r_1} F(r)(-df(r))-f(r_0)F(r_0).
\]
Multiply by $S/x$. Use $S/x\le s$ on the first two terms and
$SF(r_0)/x\ge c_0$ on the last. Insert \eqref{eq:k1minor-distribution}
under $-df$ and integrate the $H_x$ term by parts.
The correction integrates to $\gamma_L s(f(r_0)-f(R_*))/D_x$,
proving \eqref{eq:k1minor-functional-claim} even when $F$ has jumps.
Since $sH_x(r_0)\ge SF(r_0)/x\ge c_0$, $\mathcal T$ is positive,
and $\mathcal T[1]=s-c_0$.

\subsection{Reduction to a single integral}
Take $V=|S_h|$ and $f=G_x$ in \eqref{eq:k1minor-functional-claim}.
By \eqref{eq:k1minor-envelope} and monotonicity of its summands,
\begin{equation}\label{eq:k1minor-mass}
 \begin{aligned}
 x^{-2}\int_{\mathfrak m_{r_0,x}}|S_h|\,|S_1|^2\,d\alpha
 &\le\mathcal M(x)-\mathcal S(x),\\
 \mathcal M(x)&=\beta_*\{\mathcal T[A_x]+\mathcal T[C_x]\}
        +b\,\mathcal T[B]+2\mathcal T[r\mapsto(\sigma/r)^3],\\
 \mathcal S(x)&=\gamma_L(s/D_x)\beta_*\{A_x(r_0)-A_x(R_*)\}.
 \end{aligned}
\end{equation}
Here $C_x$ is constant in $r$.
By \eqref{eq:k1minor-trivial} and \eqref{eq:k1minor-convolution},
$|S_h|\le6\Phi x<8x$. In $L^2(\mathfrak m_{r_0,x},|S_h|\,d\alpha)$
the norms of $S_1,S_2$ are at most $x\sqrt{\mathcal M(x)-\mathcal S(x)}$
and $\sqrt{8xE_2}$, respectively. Apply the triangle inequality,
\eqref{eq:k1minor-E} and $0\le\mathcal M-\mathcal S\le\mathcal M$
in the cross term. With $E=8\cdot7.3\cdot10^{-13}$,
\begin{equation}\label{eq:k1minor-final-functional}
 x^{-2}\int_{\mathfrak m_{r_0,x}} |S_h|\,|S_{\eta_+}|^2\,d\alpha
 \le \mathcal M(x)-\mathcal S(x)+2\sqrt{\mathcal M(x)E}+E.
\end{equation}

\section{A uniform estimate for the minor-arc integral}
\label{sec:uniform-common-scale}

\begin{proposition}\label{prop:uniform-minor-numerical}
For $x\ge e^{70}$ let $L=\log x$, $y_L=\min(L-70,10)$ and
\begin{equation}\label{eq:weights-by-scale}
 w_L=\begin{cases}
 0.184739+0.00121y_L & (70\le L<93),\\
 0.252 & (93\le L<103),\\
 0.261 & (103\le L<850),\\
 0.31826 & (L\ge850).
 \end{cases}
\end{equation}
Then
\[
 \int_{\mathfrak m_{r_0,x}}|S_{\eta_*}(\alpha,x)|\,|S_{\eta_+}(\alpha,x)|^2
 \,d\alpha <(0.784799-w_L)x^2 .
\]
\end{proposition}

\begin{proof}
Recall $b_L=a_re^{\vartheta L}$, $a_r=1/5$, $\vartheta=0.3$, $c=0.640211$ and $c_0=8.7038$.
Put $c_+=2.0532$, $c_-=0.6394$ and
\[
 K=\log(r_0+1)+c_+,\qquad
 \omega(L)=\frac{cL}{L/2+c_-},\qquad D(L)=K\omega(L)-c_0 .
\]
Then $8<D(70)\le D(L)<D_\infty:=2cK-c_0<9.185741$.
Since $\log(b_L+1)>\vartheta L+\log a_r$,
\[
 0<1-H_x(b_L)<0.4+\frac{2\vartheta c_- -\log a_r-c_+}{L/2+c_-}<0.4
\]
by $2\vartheta c_- -\log a_r-c_+<0$. Thus \eqref{eq:k1minor-T} gives,
for continuous $f\ge0$ on $[r_0,b_L]$,
\begin{equation}\label{eq:moving-majorant}
 \mathcal T[f]\le D(L)f(r_0)
 +\omega(L)\int_{r_0}^{b_L} f(r)\,\frac{dr}{r}
 +0.4cL f(b_L).
\end{equation}

Write $a_L(r)=A_{e^L}(r)$, $a_e(L)=a_L(b_L)$ and let $P(L)$
be the right side of \eqref{eq:moving-majorant} for $f=a_L$.
Since $2cK<18$,
\[
 0<\frac{\omega'}{\omega}=\frac{1.2788}{L(L+1.2788)},\qquad
 0<\frac{D'}D=\frac{K\omega}D\frac{\omega'}\omega<\frac{2.88}{L^2}.
\]
For $r_0\le r\le b_L$ put
\[
 U=L/3+\log(9/(4.008r)),\quad h_r=\log(8r),\quad
 R=R_{e^L,2r}=0.41415+0.27125\log(1+h_r/(2U)).
\]
We have $L/3>U\ge(1/3-\vartheta)L+\log(9/(4.008a_r))>4.75$ and
$12<\log(2r)<h_r$. The ratio $h_r/(2U)$ is largest at $b_L$
and hence below $9/2$ by the proof of Lemma~\ref{lem:comparison}.
Thus $R<0.41415+0.27125\log(11/2)<0.88$.
At fixed $r$, using $\nu^\sharp(r)>4$, we obtain
\begin{align*}
 -\partial_L\log a_L(r)
 &=\frac{0.27125h_r}{3U(2U+h_r)}
    \left(R+\frac{0.78+2.44/\sqrt{\nu^\sharp(r)}}{\log(2r)}\right)^{-1}\\
 &>\frac{0.27125\cdot12}{1.05L(2L/3+12)}>\frac{3.4}{L^2}.
\end{align*}
Indeed $h_r/(2U+h_r)$ increases with $h_r$ and decreases with $U$.
Thus $D(L)a_L(r_0)$ and $\omega(L)a_L(r)$ decrease with $L$
at fixed $r$ in the stated domain.

Along $r=b_L$ we have $U'=1/3-\vartheta>0$, $h_r'=\vartheta$, so
$R'/R\le0.27125\vartheta/(2U\cdot0.41415)$. Also $\log(2b_L)>19$ and
$\nu^\sharp(b_L)=\nu(b_L)$ with derivative $0.112\vartheta$.
The logarithmic derivative of the numerator of $a_e$ is a weighted
mean of those of its positive summands. Hence
\[
 \frac{a_e'}{a_e}\le \vartheta\left(
  \frac{0.27125}{9.5\cdot0.41415}+\frac1{19}
  +\frac{0.112}{8}-\frac12\right)<-0.10 .
\]
The integrand and its $L$-derivative are jointly continuous even at
the fixed breakpoints of $\nu^\sharp$, since $U>0$ locally throughout
the region. Applying the Leibniz rule on compact $L$-intervals and
using $b_L'/b_L=\vartheta$ gives
\begin{align*}
 P'(L)&=[D(L)a_L(r_0)]'
 +\int_{r_0}^{b_L}\partial_L(\omega(L)a_L(r))\,\frac{dr}{r}\\
 &\quad+\vartheta\omega(L)a_e(L)+0.4c\{a_e(L)+La_e'(L)\}\\
 &\le c\,a_e(L)\{2\vartheta+0.4(1-0.10L)\}
   = c\,a_e(L)(1-0.04L)<0 ,
\end{align*}
since the first line is negative and $\omega(L)<2c$.
At $L=70$ we use right derivatives.

Put $u=\log r_0$, $v=\log b_{70}$ and $\delta=(v-u)/8192$.
By Lemma~\ref{lem:k1minor-monotone},
\[
 \int_u^v a_{70}(e^t)\,dt
 \le\delta\sum_{j=0}^{8191}a_{70}(\exp(u+j\delta))<0.08541 .
\]
The program \texttt{minor.py} evaluates this sum by outward rounding
as in Section~\ref{sec:certificate}. It also gives
$D(70)<8.86479$, $\omega(70)<1.257451$,
$a_{70}(r_0)<0.035937422$ and $a_e(70)<0.00180002$. Therefore
\begin{align*}
 P(70)
 &<8.86479(0.035937422)+1.257451(0.08541)\\
 &\quad+28c(0.00180002)<0.45825 .
\end{align*}

We retain a quantitative part of this decrease. By
\eqref{eq:terminal-start} and the increase of $e^{0.15L}a_e(L)$
in the proof of Lemma~\ref{lem:comparison},
$a_e(70+t)>0.0018e^{-0.15t}$ for $t\ge0$.
On $0\le y\le10$, concavity gives
$1-e^{-0.15y}\ge y(1-e^{-1.5})/10\ge0.075y$, since the cubic
Taylor sum for $e^{1.5}$ exceeds $4$. Hence
\begin{align*}
 P(70)-P(L)&\ge\int_0^{y_L}1.8c\,a_e(70+t)\,dt\\
 &\ge1.8\cdot0.64\cdot0.0018\cdot(0.075/0.15)y_L
   =0.0010368y_L.
\end{align*}
In particular $\mathcal T[A_x]\le P(L)<0.45825-0.001y_L$.
Since $rB(r)=7.1+1.75\log2+1.862\log r$ and
$7.1+1.75\log2+1.862\log a_r>0$,
$LB(b_L)$ is a positive linear combination of $Le^{-\vartheta L}$ and
$L^2e^{-\vartheta L}$, both decreasing. Direct integration gives
\[
 B(r_0)<0.000203368,\qquad
 \int_{r_0}^\infty B(r)\,\frac{dr}{r}
  =B(r_0)+1.862/r_0<0.000215781 .
\]
With $B(b_{70})<0.00000017$, \eqref{eq:moving-majorant} yields
\[
 \mathcal T[B]<9.185741(0.000203368)+2c(0.000215781)
                   +28c(0.00000017)<0.002151 .
\]
Since $\mathcal T[1]=cL-c_0>6c$, the function
$\mathcal T[C_x]=4e^{-L/6}(cL-c_0)$ decreases and is at most
$4e^{-70/6}(70c-c_0)<0.0000343(70c-c_0)<0.001239$.
Finally $Le^{-3\vartheta L}$ decreases, so integration of $r^{-4}$ yields
\[
 \mathcal T[(\sigma/r)^3]\le
 (\sigma/r_0)^3(D_\infty+2c/3)+0.4cL(\sigma/a_r)^3e^{-3\vartheta L}
 <8.567\cdot10^{-7}.
\]
In \eqref{eq:k1minor-mass} the bracket multiplying $\beta_*$
has positive upper bound $0.45825-0.001y_L+0.001239$.
Using $\beta_*<1.31025$ on the entire bracket gives
$\mathcal M(x)<M-0.00131y_L$ since $1.31025\cdot0.001>0.00131$, where
\[
 M=1.31025(0.45825+0.001239)+1.397690(0.002151)
                  +2(8.567\cdot10^{-7})=0.60505360684 .
\]
By $0.60506-M-E>0$ and $(0.60506-M-E)^2>4ME$,
\eqref{eq:k1minor-final-functional} is bounded above by
$0.60506-0.00131y_L-\mathcal S(x)$.

Here $\omega=s/D_x\ge\omega(70)>1.25$ and $\beta_*\ge\Phi>1.25$.
The fixed-radius estimates and \texttt{tiers.py} give
\[
 a_L(R_*)\le a_{70}(R_*)<0.013\quad(L\ge70),\qquad
 a_L(r_0)\ge a_{80}(r_0)>0.034\quad(70\le L\le80).
\]
For all $L\ge70$, $\nu^\sharp(r_0)=5.214$ and $R_{x,2r_0}>0.41415$
give
\[
 a_L(r_0)>\frac{(0.41415\cdot12.61+0.78)2.283+2.44}{548}>0.0294 .
\]
Since $\gamma_L\ge0.16$ and $0.16(1.25)^2=1/4$,
$\mathcal S(x)>0.005$ up to $L=80$ and $\mathcal S(x)>0.004$
throughout. Thus $\mathcal S(x)>0.005-0.0001y_L$. This proves
the proposition for $70\le L<93$ as
$0.60006-0.00121y_L=0.784799-w_L$ there.

When $L\ge850$, $\gamma_L=0.33$ and $\omega(L)>1.27$.
In the moment integral of Section~\ref{sec:k1minor}, using
$e^{-w^2/2}\ge1-w^2/2$ on $[0,1]$ gives
$\beta_*\ge\Phi+1/15-1/90>1.30$.
At $R_*$ we have $U>269$, $h_{R_*}<16.60$,
$\nu^\sharp(R_*)<2.4^2$, and hence
\[
 R_{x,2R_*}<0.41415+0.27125(16.60)/538<0.423,\qquad
 a_L(R_*)<\frac{(0.423\cdot15.21+0.78)2.4+2.44}{2000}<0.010 .
\]
We have used $\log(1+t)\le t$ for $t\ge0$. Consequently
$\mathcal S(x)>0.33(1.27)(1.30)(0.0294-0.010)=0.010569702>0.01056$.

For $L\ge93$, $\mathcal T[C_x]\le4e^{-93/6}(93c-c_0)<0.00004$.
As $P$ decreases, each bound $P(l)<p$ in the table holds also
for $P(L)$ whenever $L\ge l$. Put
\[
 M_l=1.31025(p+0.00004)+1.397690(0.002151)+2(8.567\cdot10^{-7}).
\]
Then $\mathcal M(x)<M_l$. In each row $\mathcal S(x)>\sigma_l$,
$Z=0.784799+\sigma_l-w-M_l-E>0$ and $Z^2>4M_lE$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$l$ & $n$ & $p$ & $\sigma_l$ & $w$ & Lower bound for $Z^2-4M_l E$\\
\midrule
93  & 8192  & 0.407   & 0.004   & 0.252   & $2\cdot10^{-7}$\\
103 & 8192  & 0.400   & 0.004   & 0.261   & $3\cdot10^{-7}$\\
850 & 16384 & 0.36178 & 0.01056 & 0.31826 & $10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}
For the finite comparisons in \texttt{tiers.py} and \texttt{restricted.py}
let $v=\log b_l$,
$z=\min(v,50)$ and $d=(z-u)/n$ with $u=\log r_0$ as above. Use
\[
 \int_u^v a_l(e^t)\,dt\le
 d\sum_{j=0}^{n-1}a_l(e^{u+jd})+(v-z)a_l(e^z)
\]
by monotonicity, retaining $a_l(b_l)$ in the endpoint term of $P(l)$.
The second term is needed only for $l=850$. For $L\ge l$,
\eqref{eq:k1minor-final-functional} is therefore bounded above by
$M_l+2\sqrt{M_lE}+E-\sigma_l<0.784799-w$. In particular the last row
uses $0.01056$ in place of $0.004$. Taking the last applicable row
proves the proposition.
\end{proof}

\section{Cyclic averaging and the lower cutoff}\label{sec:finish}

\begin{lemma}\label{lem:cyclic}
For $t_1,t_2,t_3\ge0$,
\begin{equation}\label{eq:cyclic}
 \frac13\sum_{\rm cyc}
  |\eta_+(t_i)\eta_+(t_j)|\,\eta_*(t_k)<0.98487 ,
\end{equation}
where $(i,j,k)$ runs through the three cyclic permutations of $(1,2,3)$.
\end{lemma}
\begin{proof}
Put $u=53/50$, $A(t)=\eta_\circ(t)+0.000027$, $B(t)=\eta_*(t)$ and
\[
 G(t)=\tfrac13\big(2uA(t)^3+u^{-2}B(t)^3\big).
\]
By the Mellin tail bound in Lemma~\ref{lem:local-positive-norms},
$|\eta_+|\le A\le a:=1.000027$ and $0\le B\le b_\infty:=1.31$.
Writing $A_i=A(t_i)$ and $B_i=B(t_i)$, we have
$3A_iA_jB_k\le uA_i^3+uA_j^3+u^{-2}B_k^3$ by the
arithmetic--geometric mean inequality. Thus the left side of
\eqref{eq:cyclic} is at most $\frac13\sum_i G(t_i)$.

For $t\ge3/2$, $A(t)\le(3/4)^3+0.000027$, giving $G(t)<0.721$.
On $[0,3/2]$, \eqref{eq:major-derivatives} gives $G\in W^{2,\infty}$ and
\[
 \|G''\|_\infty\le
 2u(2a\cdot2.01^2+7a^2)+u^{-2}(2b_\infty\cdot4^2+18b_\infty^2)<100.
\]
For $t=i/100$, $0\le i\le150$, put $v=(1-t)^2$, $z=t^2/2$. Then
\begin{equation}\label{eq:nodebounds}
 A(t)\le (1-v)^3(1-v/2+v^2/8)+0.000027,\qquad
 B(t)\le 2\sum_{j=1}^{79}
  \frac{(-1)^{j+1}(4^j-1)^2z^j}{j\,j!}.
\end{equation}
The first bound follows from Taylor's inequality for $e^{-v/2}$.
For the second use the odd truncation $m=79$ in
\eqref{eq:major-h-series}, an upper bound by the proof of
Lemma~\ref{lem:local-positive-norms}.

The largest of the 151 rational upper bounds for the node values
of $G$ occurs at $i=91$ and is below $0.983617$
(\texttt{count.py}). On a cell $[l,r]$ let $E$ be $G$ minus the
linear interpolant of its actual endpoint values and put
$Q(t)=50(t-l)(r-t)$. Since $G'$ is absolutely continuous and
$|E''|\le100$ almost everywhere, $Q\pm E$ are concave with zero
endpoint values.
Thus $|E(t)|\le Q(t)\le100(r-l)^2/8$ and hence
$G(t)\le\max\{G(l),G(r)\}+Q(t)<0.983617+0.00125=0.984867<0.98487$.
\end{proof}

\begin{lemma}\label{lem:lower-cut}
For odd $N\ge N_A$, let $W_{\rm cut}(N)$ be the sum in
\eqref{eq:weight-main} restricted by $\min_i p_i\ge N/1000$,
still allowing repetitions. Then
\[
 x^{-2}|W_{\rm odd}(N)-W_{\rm cut}(N)|<
 \varepsilon_L:=\begin{cases}
  7\cdot10^{-7}\log N & (70\le L<93),\\
  0.0015 & (L\ge93).
 \end{cases}
\]
\end{lemma}
\begin{proof}
Write $s=\log N$, $\alpha=14/5$, $r=\alpha/1000$, $a=1.000027$
and $m=1.226723$. For $0<t\le r$ the Mellin tail bound in
Lemma~\ref{lem:local-positive-norms} and the inequality
$\eta_*(t)\le 9t^2e^{-t^2/2}$ there give
\[
 |\eta_+(t)|\le u_0:=8r^3+0.000027r,\qquad
 \eta_*(t)\le v_0:=9r^2,\qquad
 B:=a^2v_0+2amu_0<0.000071181.
\]
Let $U$ be the sum of $\prod_i\log p_i$ over ordered odd-prime
triples of sum $N$ with $p_1\le N/1000$, allowing repetitions.
The analogous sums with the cutoff in either other position equal
$U$ by permutation. Thus $|W_{\rm odd}(N)-W_{\rm cut}(N)|\le BU$ by \eqref{eq:sharp-sup}.
Indeed, assign each discarded triple to its first small position,
take absolute values and then enlarge each class to all triples
small in that position.

For $70\le L<93$ we have $s<95$. Summing first over $p_1,p_2$
and using $\log p_3\le s$ gives
\[
 BU/x^2\le B\,s\,\theta(rx)\theta(N)/x^2
 \le 1.106^2 r\alpha B\,s<7\cdot10^{-7}s
\]
by Lemma~\ref{lem:elementary-primes}, since $rx\ge re^{70}>27\,000\,000$.

For $L\ge93$ we have $s>94$. We prove $U<2.65N^2$ by a
Selberg upper-bound sieve \cite{Selberg}. Put $z=N^{1/5}$ and consider the
integer pairs $1\le i\le N/1000$, $1\le j\le N$ with
$F=ij(N-i-j)$. For squarefree $d$ let $g(d)$ be the proportion of
pairs modulo $d$ for which $d\mid F$. The Chinese remainder theorem
makes $g$ multiplicative, and the three lines modulo $p$ give
\[
 g(p)=\frac{3p-3+\mathbf 1_{p\mid N}}{p^2}\in(0,1),
\]
since their pairwise intersections coincide precisely when $p\mid N$.
Here oddness of $N$ ensures $g(2)<1$.
For squarefree $d\le z^2$ let $A_d$ count pairs in the
rectangle with $d\mid F$. Then
$|A_d-N^2g(d)/1000|\le 3Nd$. Indeed each of at most $d^2$ residue classes contributes a
product of two counts differing from $N/(1000d)$ and $N/d$,
respectively, by at most one. This costs at most $2N/d+1$ per class,
and $d\le N$.

In the following sieve sums all divisor indices are squarefree.
Extend $h(p)=g(p)/(1-g(p))$ multiplicatively with $h(1)=1$ and set
$G=\sum_{d\le z}h(d)$. Choose real weights supported on $d\le z$
by the triangular equations
\[
 Y_b:=\sum_{\substack{d\le z\\b\mid d}}g(d)\lambda_d
     =\mu(b)h(b)/G\qquad (b\le z).
\]
M\"obius inversion gives
\[
 \lambda_d=\frac{\mu(d)}G\prod_{p\mid d}(1+h(p))
                \sum_{\substack{k\le z/d\\(k,d)=1}}h(k).
\]
Thus $\lambda_1=1$ and $|\lambda_d|\le1$, since the numerator in
absolute value sums $h(ek)$ over distinct $ek\le z$ with $e\mid d$.
For the least common multiple $[d,e]$ we have
$g([d,e])=g(d)g(e)\sum_{b\mid(d,e)}1/h(b)$, whence
$\sum_{d,e\le z}\lambda_d\lambda_e g([d,e])
=\sum_{b\le z}Y_b^2/h(b)=1/G$.
For a prime triple with every entry exceeding $z$,
$(\sum_{d\le z,\,d\mid F}\lambda_d)^2=1$.
Summing this nonnegative square over the rectangle, the error is at
most $3Nz^4$, since $[d,e]\le z^2$ and there are at most $z^2$
pairs of indices. At most $3zN$ triples have an entry at most $z$,
by fixing its position, its value and one other entry. Hence
\[
 U\le s^3\left(\frac{N^2}{1000G}+3Nz^4+3zN\right).
\]

For multiplicative $H$ with $H(p)=(1-1/p)^{-3}-1$, substitution of
$g(p)\ge3(p-1)/p^2$ gives
\[
 \frac{h(p)}{H(p)}
 \ge 1-\frac{p^2}{(p^2-3p+3)(3p^2-3p+1)}.
\]
The right side equals $3/7,16/19$ at $2,3$ respectively, and is
at least $1-1/p^2$ for $p\ge5$ since the two denominator factors
are at least $p^2/2,2p^2$. Thus $h(d)\ge(192/665)H(d)$, using
$\prod_{n\ge5}(1-1/n^2)=4/5$.
For squarefree $d$, $H(d)$ sums $1/(uvw)$ over all positive
integers $u,v,w$ whose product has radical $d$, by expanding
$(1-1/p)^{-3}$ and deleting the constant term at each $p\mid d$. Consequently
\[
 G\ge\frac{192}{665}\sum_{uvw\le z}\frac1{uvw}
 \ge\frac{192}{665}\frac{(\log z)^3}{6}
 >\frac{(\log z)^3}{21}.
\]
The middle bound integrates $1/(uvw)$ over real $u,v,w\ge1$ with
$uvw\le z$, using unit cubes with integer lower corners and then
logarithmic coordinates. It follows that
\[
 U/N^2<2.625+3s^3(e^{-s/5}+e^{-4s/5})<2.65,\qquad
 BU/x^2<2.65\alpha^2B<0.0015,
\]
since both error terms decrease for $s\ge94$ and their sum at
$94$ is less than $0.025$ (use the degree-nine Taylor lower bounds
for $e$ and $e^{4/5}$ in $e^{94/5}=e^{18}e^{4/5}$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:analytic}]
Let $N$ be odd, $x=5N/14\ge e^{70}$ and $w_L$ as in
\eqref{eq:weights-by-scale}. Taking real parts in \eqref{eq:orthogonality}
and applying Propositions~\ref{prop:complete-major}
and~\ref{prop:uniform-minor-numerical} gives
$W(N)/x^2>0.7848-(0.784799-w_L)=w_L+10^{-6}$.

By Lemma~\ref{lem:discard-powers},
$|W_{\rm bad}|/x^2<4.56(7.84)(\log N)/\sqrt N<10^{-12}$
since the last ratio decreases and $N_A>7\cdot10^{30}$,
$\log N_A<72$. Hence
\[
 W_{\rm odd}(N)>w_Lx^2,\qquad
 W_{\rm cut}(N)>(w_L-\varepsilon_L)x^2>0
\]
by Lemma~\ref{lem:lower-cut}.

Let $\mathcal P$ be the ordered odd-prime triples in either sum,
and $\ell(\mathbf p)=\prod_i\log p_i$. By the arithmetic--geometric
mean inequality and concavity of $\log$,
$\ell(\mathbf p)\le(\tfrac13\sum_i\log p_i)^3\le\log^3(N/3)$.
Each cyclic permutation is a bijection of $\mathcal P$, including
triples with repeated entries, and preserves $\ell$. Thus, with
$t_i=p_i/x$, the corresponding sum $W_{\mathcal P}$ satisfies
\[
 W_{\mathcal P}\le\sum_{\mathbf p\in\mathcal P}\ell(\mathbf p)
 \frac13\sum_{\rm cyc}|\eta_+(t_i)\eta_+(t_j)|\,\eta_*(t_k)
 \le P\log^3(N/3)\,\#\mathcal P
\]
whenever $P$ bounds the cyclic mean, as does $P=0.98487$
by Lemma~\ref{lem:cyclic}. Fixing two equal positions and their
common value leaves at most one choice for the last summand.
Deleting repeated entries thus costs at most $3N$ triples.
The same argument with the corresponding $P$ proves the conversions
in Section~\ref{sec:comparison} for either third weight.

Since $N/3=14x/15<x$ and $\log3>1.098$ by the first four terms of
$2\sum_{j\ge0}2^{-2j-1}/(2j+1)$, we have
$\mathcal G(N)>(1+1.098/L)^3$. Also $\Delta(N)<d_\Delta:=3\cdot70^3/2^{70}$
by decrease of $s^3e^{-s}$ for $s>3$. For any fixed admissible $P$
we conclude that
\begin{equation}\label{eq:count-floor}
 \mathcal D(N)>J_L(w_L),\qquad
 \mathcal D_{\rm cut}(N)>J_L(w_L-\varepsilon_L),\qquad
 J_L(t)=\frac{t(1+1.098/L)^3}{7.84P}-d_\Delta .
\end{equation}
For $70<L<80$ the logarithmic derivative of $J_L(w_L)+d_\Delta$ is
\[
 \frac{0.00121}{w_L}-\frac{3\cdot1.098}{L(L+1.098)}
 \ge\frac{0.00121}{0.196839}-\frac{3\cdot1.098}{70^2}>0.
\]
For $L\ge80$ we have $w_L\ge0.196839>0.184739(1+1.098/70)^3$.
Thus $J_L(w_L)\ge J_{70}(0.184739)$ throughout, giving
$>0.02012568$ for the separate bound $P_0$ of
Section~\ref{sec:comparison}. Fix $P=0.98487$ henceforth and write
$J_\infty(t)=t/(7.84P)-d_\Delta$. Using the logarithmic factor
at $103$ on $[93,103)$ and the lower bound $1$ thereafter gives
\[
 \begin{array}{lll}
 70\le L<93    & J_L(w_L)\ge J_{70}(0.184739) &>0.02506,\\
 93\le L<103   & J_L(w_L)\ge J_{103}(0.252) &>0.03369,\\
 103\le L<850  & J_L(w_L)\ge J_\infty(0.261) &>0.03380,\\
 L\ge850       & J_L(w_L)\ge J_\infty(0.31826) &>0.04121 .
 \end{array}
\]
For the restricted count the loss in $J_L$ is at most
$1.05\varepsilon_L/(7.84P)$ since $(1+1.098/70)^3<1.05$.
For $L<93$ we have $\log N<95$, giving a loss below $0.000010$.
For $93\le L<850$ the loss is below $0.000205$.
Hence the first two bounds of \eqref{eq:ordinary-count} follow from
$0.02506-0.000010=0.02505$ and $0.03369-0.000205>0.03348$.
For $L\ge850$ we apply the cutoff before dropping the logarithmic
factor, giving
\[
 \mathcal D_{\rm cut}(N)>J_\infty(0.31826-0.0015)
 =\frac{0.31676}{7.84\cdot0.98487}-d_\Delta>0.04102>1/25 .
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:complete}]
Helfgott and Platt \cite[Theorem~4.1]{HP} cover the odd integers
from $7$ through $T-1$, where
$T=8\,875\,694\,145\,621\,773\,516\,800\,000\,000\,000$.
Since $N_A<7.044\cdot10^{30}<T-1$, Theorem~\ref{thm:analytic}
covers the remainder. The case $7=2+2+3$ requires the prime $2$.
\end{proof}

\section{Verification of the numerical estimates}\label{sec:certificate}

\subsection{Reproducing the calculations}\label{sec:extraction}
The programs and reference data follow \verb|\end{document}| in the
source. In an empty directory save the lines strictly between the
standalone markers \verb|# BEGIN extract.py| and \verb|# END extract.py|
as \texttt{extract.py}. With Python 3.10 or later, the standard library
and assertions enabled, run
\begin{quote}\ttfamily
python extract.py Goldbach-Wang-Zhao.tex\\
python extracted/verify.py
\end{quote}
The extractor checks all delimiters and names and creates a fresh
directory. The verifier rejects duplicate keys, validates types and
endpoints, recomputes the 226 records in \texttt{certificate.json}
and compares them exactly. There are 194 intervals, one array of
rational coefficients, nine integer strings and 22 diagnostics.

The programs \texttt{major.py} and \texttt{explicit.py} cover the
densities, norms and explicit formulae. Appendix~\ref{app:pointwise}
uses \texttt{local.py}, \texttt{typeI.py} and \texttt{typeII.py}.
The last checks the two derivative bounds and four endpoint margins
for the prime blocks by exact fractions. The programs
\texttt{sieve.py} and \texttt{minor.py} cover the expanding arcs,
the integral estimates and the saving proportional to $y_L$.
An interval encloses the expression computed. Thus the upper end of
\texttt{A left sum} bounds the integral from above, while the lower end
of \texttt{C lower estimate} bounds the real density from below.
The key \texttt{endpoint mass bound} applies only at $L=70$.
Diagnostic strings record tests of inequalities.
Uniformity on unbounded ranges is proved in the text.

The program \texttt{count.py} checks the peak of $h$, the cyclic
bounds and the count using the global sieve alone. It evaluates
\eqref{eq:nodebounds} by rational Horner evaluation and checks the gap
between the two largest bounds. It repeats the 151 tests with the
upper endpoint in \eqref{eq:major-h-series} at $m=320$,
using $j=839-3i$ and $w=(839-j)/300$. At each node degrees $160$
and $161$ in $z$ enclose $h$ and the latter exceeds neither upper
bound. Auxiliary checks use $1.31a^2$ and the coarser cyclic cap
$0.439$ for $h(49t)$, splitting at $\min t_i=0.06$ and using
$h(w)\le1.16/w$ above the split.

The program \texttt{tiers.py} checks the local sieve with $\gamma_L=0.16$,
$P(l)$ at $93,103,850$, the sign of $Z$ before squaring and the
printed lower bounds for $Z^2-4M_l E$. The program \texttt{restricted.py}
checks \eqref{eq:bad}, the cutoff losses, the Selberg sieve constants,
the stronger choice $\gamma_L=0.33$ and \eqref{eq:ordinary-count}.
For $l=850$ the two calculations give the same $Z$ since
$0.004-0.31170=0.01056-0.31826$. With the smaller saving alone
the restricted coefficient still exceeds $0.04036-0.000205>1/25$.
The two block diagnostics in \texttt{typeII.py} give the floors of
$10^6$ times the derivative and exponential margins, respectively.
The programs take \cite{P,PT,RZ,HP} as external results and check
the numerical consequences of the inputs in Section~\ref{sec:comparison}.

\subsection{Rounding and elementary functions}
The class \texttt{A} in \texttt{interval.py} uses closed rational
intervals. Decimal literals are exact. Addition, multiplication
and positive reciprocal round outwards at 60 significant digits.
Negation is exact. Products use all four endpoint pairs unless
both intervals are nonnegative. Minima and maxima act separately on
the lower and upper endpoints. For endpoint evaluations put
$M=10^{76}$. The lower integer for $\sqrt{n/d}$, $n\ge0$, $d>0$,
is $\lfloor\sqrt{\lfloor nM^2/d\rfloor}\rfloor$ and its successor
is an upper integer, both in units of $1/M$.

For $x=2^k u>0$ with $1\le u\le2$, set $w=(u-1)/(u+1)$. Then
\[
 0\le\log u-2\sum_{j=0}^{79}\frac{w^{2j+1}}{2j+1}
 \le\frac{2\cdot3^{-161}}{161(1-1/9)}<1/M
\]
by the geometric series. This includes $\log2$. When $k<0$ the
endpoints reverse in $k\log2$. For $0\le x\le1024$ the degree-64
Taylor polynomial for $\exp(x/1024)$ has error below $3/65!<1/M$.
Ten squarings recover $\exp x$. Negative arguments use reciprocals
except for $x\le-1024$, when $0<\exp x<10^{-300}$. The integer
recurrences round down and up at each step. Nonintegral powers
of positive bases use $\exp(y\log x)$.

For $\pi=16\arctan(1/5)-4\arctan(1/239)$ and for the integral in
\eqref{eq:k1minor-b}, the programs use 48 terms of each alternating
series with next-term bounds. The rational checks use the indicated
one-sided truncations. For the critical point of
Lemma~\ref{lem:v4-mobius-square}, the coefficients $a_*,b_*$
are exact. The interval for $\kappa_2/k-a_*$ is positive and
that for $y_*$ lies in $(15,16)$, fixing the branches of $K(y_*/j)$.

\appendix
\def\sectionprefix{Appendix~}

\section{Pointwise bounds for the logarithmic weight}
\label{app:pointwise}
We prove the two bounds used in Section~\ref{sec:k1minor}, following
the Type~I and Type~II decomposition of \cite{Hmin}. For small
denominators we combine the zero modes of the Type~I sums. For
large denominators we change the cutoffs, keeping the approximation.

For $\alpha\in\R$ and $Q\ge1$, put $M=\lfloor Q\rfloor$.
Among $2j\alpha\bmod1$, $0\le j\le M$, some circular gap is at
most $1/(M+1)$, possibly zero. The positive index difference $h$
thus satisfies $|2h\alpha-b|\le1/(M+1)$ for some $b\in\mathbb Z$.
Reducing $b/h$ to $a/q$ gives $1\le q\le h\le Q$ and
$|2\alpha-a/q|\le1/(h(M+1))\le1/(qQ)$.

\begin{lemma}\label{lem:corrected-pointwise}
Let $z\ge e^{56.64}$, $T=z^{1/3}$, $Q_z=3T^2/4$ and suppose
\[
  2\alpha\equiv a/q+\delta/z\pmod1,\qquad
  (a,q)=1,\quad 1\le q\le Q_z,\quad
  |\delta|/z\le 1/(qQ_z).
\]
Put $s=q\max(1,|\delta|/8)$. If $q\le T/6$ then $s\le T/6$.
For $q\le T/6$ we assert the bound only when $s\ge670$.
With the notation of Section~\ref{sec:k1minor} we have
\[
 \frac{|S_{\eta_2}(\alpha,z)|}{z}\le
 \begin{cases}
 g_z(s),& q\le T/6,\ s\ge670,\\
 h_{\mathrm{pt}}(z),& q>T/6 .
 \end{cases}
\]
\end{lemma}

\subsection{Vaughan's identity on the odd integers}
We use Vaughan's decomposition \cite{Vau} on odd indices, with
$Q=Q_z$, $\ell=\log T$ and $W(n)=\eta_2(n/z)e(\alpha n)$.
In Lemma~\ref{lem:corrected-pointwise}, $\ell\ge18.88$ and
$T>1.5\cdot10^8$.
Write $\langle f\rangle=\sum_{n\ge1,\ n\ {\rm odd}} f(n)W(n)$,
$f_{\le U}(n)=f(n)\mathbf1_{n\le U}$ and $f_{>U}=f-f_{\le U}$
for real cutoffs $U,V>0$. With Dirichlet convolution $*$ and
$\mathbf1(n)=1$, set
\begin{align*}
 I_1(U)&=\langle\mu_{\le U}*\log\rangle
     =\sum_{m\le U}\mu(m)\sum_n(\log n)W(mn),\\
 I_2(U,V)&=\langle\mu_{\le U}*\Lambda_{\le V}*\mathbf1\rangle
     =\sum_{v\le V}\Lambda(v)\sum_{m\le U}\mu(m)\sum_n W(vmn),\\
 J(U,V)&=\langle\mu_{>U}*\Lambda_{>V}*\mathbf1\rangle ,
\end{align*}
where $m,n,v$ are positive and odd. We suppress the cutoffs
within each argument, always using the same $U,V$ in the three sums.
Since every divisor of an odd integer is odd, $\log=\Lambda*\mathbf1$
and $\mu*\mathbf1$ is the convolution identity, we have
$I_1-I_2+J=\langle\mu*\Lambda_{>V}*\mathbf1\rangle
=\langle\Lambda_{>V}\rangle$.
Both $V=\lfloor9T/2\rfloor$ and $V=T$ satisfy $V\le z/4$, so
$\eta_2|_{(0,1/4]}=0$ gives $\langle\Lambda_{>V}\rangle=\langle\Lambda\rangle$.
The even indices contribute only at powers of two, at most
$4(\log2)^2\lfloor\log z/\log2\rfloor<3\log z$ in absolute value
since $\|\eta_2\|_\infty=4\log2$. Thus
\begin{equation}\label{eq:local-decomp}
 |S_{\eta_2}(\alpha,z)|\le |I_1-I_2|+|J|+3\log z .
\end{equation}

\subsection{Two sampling inequalities}
\label{sec:sampling}
For the prime blocks we derive two large sieve inequalities using
the eigenvector argument of Montgomery and Vaughan \cite{MVlarge,MVhilbert}
and Preissmann's second application of Cauchy--Schwarz
\cite[pp.~111--112]{Pre} (see also \cite{Yangjit}).

\begin{lemma}\label{lem:weighted-spaced}\label{lem:sharp-spaced}
Let $\beta_j$ be finitely many points modulo one and let
$0<d_j\le1$, with $\|\beta_j-\beta_k\|_{\mathbb R/\mathbb Z}
\ge\max(d_j,d_k)$ for $j\ne k$. If the coefficients of
$S(t)=\sum_n a_n e(nt)$ are supported on $N$ consecutive integers, then
\[
  \sum_j\frac{|S(\beta_j)|^2}{N+2/d_j}\le\sum_n |a_n|^2.
\]
For the common choice $d_j=d$ one has the sharper bound
$\sum_j|S(\beta_j)|^2\le (N+1/d)\sum_n|a_n|^2$.
\end{lemma}
\begin{proof}
We start on the line, with finitely many distinct $x_j$ and
$|x_j-x_k|\ge\max(d_j,d_k)$. Write $D_{jk}=x_j-x_k$.
For $b>1$,
\[
  \sum_{k\ne j}\frac{d_k}{|D_{jk}|^b}
  \le 2\left(1+\frac1{b-1}\right)d_j^{1-b}.
\]
On each side of $x_j$, the nearest point contributes at most
$d_j^{1-b}$ since $u=|D_{jk}|\ge\max(d_j,d_k)$. At each subsequent
distance $u$ the preceding distance is at most $u-d_k$. The intervals
$[u-d_k,u]$ have disjoint interiors in $[d_j,\infty)$, so
integrating $t^{-b}$ over them bounds the remaining contributions
by $d_j^{1-b}/(b-1)$ on that side. For common spacing $d$, the
$n$th distance on each side is at least $nd$, giving the sharper
bound $2\sum_{n\ge1}1/(dn^2)=\pi^2/(3d)$ for $b=2$.

The real skew-symmetric matrix with off-diagonal entries
$\sqrt{d_jd_k}/D_{jk}$ and diagonal zero is normal.
Let $i\lambda$ be any eigenvalue, $u$ a unit eigenvector and
$v_j=\sqrt{d_j}u_j$. Then
$\sum_{k\ne j}v_k/D_{jk}=i\lambda v_j/d_j$. Squaring in modulus,
multiplying by $d_j$ and summing gives
\[
 \lambda^2=\sum_{j\ne k}\frac{d_jd_k |u_k|^2}{D_{jk}^2}
     +2\operatorname{Re}\sum_{k\ne l}
           \frac{d_k v_k\overline v_l}{D_{kl}^2}.
\]
To see the cross term, put $b_k=\sum_{j\ne k}d_j/D_{jk}$.
For $k\ne l$, partial fractions give
\[
 \sum_{j\ne k,l}\frac{d_j}{D_{jk}D_{jl}}
 =\frac1{D_{kl}}\sum_{j\ne k,l}d_j
       \left(\frac1{D_{jk}}-\frac1{D_{jl}}\right)
 =\frac{b_k-b_l}{D_{kl}}+\frac{d_k+d_l}{D_{kl}^2}.
\]
The eigenvector equation implies
\[
 \sum_{k\ne l}\frac{b_kv_k\overline{v_l}}{D_{kl}}
 =-i\lambda\sum_k b_k\frac{|v_k|^2}{d_k}
 =\sum_{k\ne l}\frac{b_lv_k\overline{v_l}}{D_{kl}}.
\]
Here we used conjugation and $D_{kl}=-D_{lk}$. The $b$ terms
cancel and the $d_k,d_l$ terms are conjugates.

The first sum for $\lambda^2$ is bounded by
$\sum_k d_k|u_k|^2(4/d_k)=4$ by the case $b=2$.
Writing $t_j=|u_j|$, the cross term is at most $2P$, where
$P=\sum_{k\ne l}d_k^{3/2}d_l^{1/2}t_kt_l/D_{kl}^2$.
For equal spacings the sharper estimate bounds both the first
sum and $P$ by $\pi^2/3$, using $2t_kt_l\le t_k^2+t_l^2$ and
$\sum_jt_j^2=1$. Thus $|\lambda|\le\pi$.

For general spacings, apply Cauchy--Schwarz to the sum over $l$
with one factor $t_l$ to get
\[
 P^2\le\sum_l d_l\left(\sum_{k\ne l}
                d_k^{3/2}t_k/D_{kl}^2\right)^2 .
\]
The diagonal part is at most
$\sum_k d_k^3t_k^2\cdot 8/(3d_k^3)=8/3$ by the estimate for $b=4$.
For $k\ne j$ use $D_{kj}^2\le2(D_{kl}^2+D_{jl}^2)$ and the estimate
for $b=2$ to obtain
\[
 \sum_{l\ne k,j}\frac{d_l}{D_{kl}^2D_{jl}^2}
 \le\frac8{D_{kj}^2}\left(\frac1{d_k}+\frac1{d_j}\right).
\]
Multiply by $d_k^{3/2}d_j^{3/2}t_kt_j$ and sum over ordered pairs.
The two terms on the right contribute $8P$ each. Hence
$P^2\le8/3+16P$, so $P\le8+\sqrt{64+8/3}<17$. It follows that
$|\lambda|<\sqrt{38}<2\pi$. The spectral theorem applied to the
normal matrix with test vector $(\overline{z_j}/\sqrt{d_j})_j$
now gives
\[
 \left|\sum_{j\ne k}\frac{z_j\overline z_k}{x_j-x_k}\right|
 \le c\pi\sum_j |z_j|^2/d_j,\qquad
 c=2\ \text{in general},\quad c=1\ \text{for equal spacings}.
\]

Fix real representatives of the $\beta_j$ and let $R$ tend to infinity
through the positive integers. Apply the line inequality to
$\beta_j+m$, $1\le m\le R$,
with coefficients $(-1)^m z_j$ and spacings $d_j$. Copies of the
same point have distance at least $1\ge d_j$. For distinct points
use the circular separation. Divide by $R$. Copies of a single
point cancel in pairs. For $j\ne k$ and $y=\beta_j-\beta_k$ the kernel is
\[
 \sum_{|h|<R}\left(1-\frac{|h|}{R}\right)\frac{(-1)^h}{y+h}
 \ \longrightarrow\ \frac{\pi}{\sin(\pi y)}.
\]
There are $R-|h|$ pairs with index difference $h$. The periodic
extension of $e(yt)$ from $[-1/2,1/2)$ has Fourier coefficient
$(-1)^h\sin(\pi y)/(\pi(y+h))$ at $-h$, with $y\notin\mathbb Z$.
Its Ces\`aro means at $0$ tend to $1$ by continuity there. Indeed
the kernel $R^{-1}|\sum_{m=0}^{R-1}e(mt)|^2$ is nonnegative, has
integral one and is $O_\epsilon(R^{-1})$ for
$\epsilon\le|t|\le1/2$ by the geometric sum. This gives the limit.
Dividing the resulting bound by $\pi$ gives
\[
 \left|\sum_{j\ne k}\frac{z_j\overline{z_k}}
            {\sin(\pi(\beta_j-\beta_k))}\right|
 \le c\sum_j |z_j|^2/d_j .
\]

For $\mathcal I=\{n_0,\ldots,n_0+N-1\}$ expand
$\sum_{n\in\mathcal I}|\sum_j z_j e(n\beta_j)|^2$.
The diagonal gives $N\sum_j|z_j|^2$. For $y=\beta_j-\beta_k$,
$j\ne k$, the geometric sum is
$e((n_0+(N-1)/2)y)\sin(\pi Ny)/\sin(\pi y)$.
Split the numerator into exponentials and apply the preceding bound
with $z_j$ multiplied by $e((n_0+(N-1)/2\pm N/2)\beta_j)$.
Each prefactor has modulus $1/2$, so the total is at most
$\sum_j(N+c/d_j)|z_j|^2$ including the diagonal.
Replace $z_j$ by $\overline{z_j}/\sqrt{N+c/d_j}$ and conjugate.
The resulting bound is $\|A^*z\|_2\le\|z\|_2$, where
$A_{jn}=e(n\beta_j)/\sqrt{N+c/d_j}$ for $n\in\mathcal I$.
Thus $\|A\|\le1$, proving both assertions.
\end{proof}

\subsection{The Fourier modes in the first Type I estimate}
\label{sec:v4-typeI}

\begin{lemma}\label{lem:v4-typeI-first}
Let $z=T^3$, $T\ge6\cdot10^6$, $Q=3T^2/4$, and let
\[
 2\alpha\equiv a/q+\delta/z\pmod1,\qquad
 (a,q)=1,\quad 1\le q\le T/6,\quad |\delta|q\le z/Q .
\]
Put $d=\max(2,|\delta|/4)$, $t=dq$, $u=\log t$,
$F=q/\varphi(q)$, $X=2z/t$, $Y=T^{5/2}$. In the odd sums
$I_1,I_2$ of \eqref{eq:local-decomp} take
$U=\lfloor T^2/(9\sqrt t)\rfloor$, $V=\lfloor9T/2\rfloor$. Then
\begin{equation}\label{eq:v4-first-I}
 |I_1-I_2|\le 2.44\,z/\sqrt t+(F+1.75u+3)X+0.10Y .
\end{equation}
For $z\ge e^{56.64}$ and $t\ge1340$ the last term may be replaced
by $0.02Y$.
\end{lemma}

\begin{proof}
Fix a lift of $a\bmod q$ with $2\alpha=a/q+\delta/z$ in $\R$.
This preserves coprimality and fixes the phase in every mode.
We have $2\le t=\max(2q,q|\delta|/4)\le T/3$. Write
$\eta=\eta_2$, $\eta_{\log}(y)=\eta(y)\log y$ on $[1/4,1]$,
extending both by zero. Use $\widehat f(\theta)=\int f(y)e(-\theta y)\,dy$.
With $K=2.206$ put $P(b)=\min(1,K^2/b^2)$, taking $P(0)=1$.
Then
\begin{equation}\label{eq:v4-eta-Fourier}
 |\widehat\eta(b/2)|\le P(b),\qquad
 |\widehat{\eta_{\log}}(b/2)|\le\min(1.4,3P(b)).
\end{equation}
Indeed $\|\eta\|_1=1$ by direct integration, and
$\|\eta_{\log}\|_1\le\log4$. The derivative $\eta'$ is $4/y$ on $(1/4,1/2)$
and $-4/y$ on $(1/2,1)$. Its three jumps have magnitudes $16,16,4$,
and the variations between jumps are $8,4$, giving
$\operatorname{Var}(\eta')=48$ and $\|\eta'\|_1=8\log2$.
The derivative measure of $\eta_{\log}'$ on the support is
$(\log y)\,d\eta'+(2\eta'/y-\eta/y^2)\,dy$. Its total variation
is at most $48\log4+8\|\eta'\|_1+16\|\eta\|_1
=48\log4+64\log2+16<128$.
For $b\ne0$, two integrations by parts, the second against the
derivative measure, give
$|\widehat f(b/2)|\le\operatorname{Var}(f')/(\pi^2 b^2)$.
Together with the $L^1$ estimates, which also cover $b=0$, this
proves \eqref{eq:v4-eta-Fourier} since
$\pi^2K^2>(3.1415926)^2(2.206)^2>48$ and
$128<3\cdot48$.

For $f=\eta$ or $\eta_{\log}$ and a positive integer $D$, the Fourier
expansion over the odd integers is
\begin{equation}\label{eq:v4-odd-poisson}
 \sum_{n\ {\rm odd}}f(Dn/z)e(\alpha Dn)
 =\frac z{2D}\sum_{k\in\mathbb Z}(-1)^k
 \widehat f\left(\frac{(k-2\alpha D)z}{2D}\right).
\end{equation}
Periodizing $f(Dy/z)e(\alpha Dy)$ with period two gives a
continuous function whose $k$th Fourier coefficient is
$\tfrac12\int_{\mathbb R} f(Dy/z)e((\alpha D-k/2)y)\,dy$,
which by scaling is the transform on the right times $z/(2D)$.
By \eqref{eq:v4-eta-Fourier} the series converges absolutely, so
evaluation at $y=1$ gives \eqref{eq:v4-odd-poisson}. For $I_1$ take
$f=\log(z/D)\eta+\eta_{\log}$, using $\log n=\log(z/D)+\log(Dn/z)$.

Fix a positive integer $v$, take $D=mv$, and write
$g=(v,q)$, $q_v=q/g$. Set $h=kq_v-a(v/g)m$. The argument of
$\widehat f$ in \eqref{eq:v4-odd-poisson} is
$(hz/(q_vD)-\delta)/2$. Before restricting $m$ to odd integers,
each fixed $h$ selects one class of $m$ modulo $q_v$ since
$(a(v/g),q_v)=1$. Each $m$ in this class determines a unique $k$,
even for $q_v=1$. For $h\ne0$ we may retain the even $m$ in
nonnegative upper bounds.

For $M>0$ let $E_v(M)$ sum
$f_h(D)=\frac z{2D}P(hz/(q_vD)-\delta)$ over $h\ne0$ and all
positive $m$ in the corresponding class with $D=mv\le M$.
Put $w=|\delta|+K$, $H_v=\lceil2q_vMw/z\rceil$. We claim
\begin{equation}\label{eq:v4-typeI-nz}
 E_v(M)\le 2K M/v+q_v w(3+\log H_v).
\end{equation}
In fact $f_h(D)$ is unimodal. With $y=|h|z/(q_v D)$ and
$c=\operatorname{sgn}(h)\delta$ it equals
$q_v y P(y-c)/(2|h|)$. On $|y-c|\le K$ the factor $yP(y-c)$ is
$y$. Outside this interval its derivative has the sign of
$-(y+c)/(y-c)^3$. For $c\ge0$ the maximum is at $c+K$,
and for $c<0$ at $\max(c+K,-c)$. A superlevel interval of length
$a'$ contains at most $1+a'/(vq_v)$ points of the progression.
Integrating over all levels bounds the sum by
$\sup_{0<D\le M} f_h(D)+(vq_v)^{-1}\int_0^M f_h(D)\,dD$.

In the integral terms put $y=hz/(q_vD)$ with its sign retained.
For fixed $y\ne0$ the condition $D\le M$ allows precisely
$1\le|h|\le q_vM|y|/z$ with the sign of $y$. The Jacobian gives
$|dD|/D=|dy|/|y|$. Summing these nonnegative integrals gives
\[
 \frac{z}{2vq_v}\int_{\mathbb R}
  P(y-\delta)\,\frac{\lfloor q_vM|y|/z\rfloor}{|y|}\,dy
 \le \frac{M}{2v}\int_{\mathbb R}P(y)\,dy=2K M/v .
\]
Here the integrand can be set to zero at $y=0$, and the last
identity uses $\int_{\mathbb R}P(y)\,dy=4K$.
For $1\le|h|\le H_v$ the inequality
$|y|P(y-\delta)\le K+|\delta|=w$ bounds the supremum by
$q_vw/(2|h|)$. Both signs together cost at most $q_vw(1+\log H_v)$.
For $|h|>H_v$ one has $|y|>2w$, so $|y-\delta|\ge |y|/2$ and
$f_h(D)\le 2K^2q_v^2M/(zh^2)$. The integral test now bounds these
suprema by $4K^2q_v^2M/(zH_v)\le 2q_vw$.
This proves \eqref{eq:v4-typeI-nz}.

Put $\ell=\log T$. For $I_1$ take $v=1$, $M=U$. Since
$1\le D\le U\le z$, the factor $\log(z/D)$ lies in $[0,3\ell]$.
Thus \eqref{eq:v4-eta-Fourier} costs at most a factor $3\ell+3$
in front of $E_1(U)$. For $I_2$ take $M=Uv$ and use
$|\mu(m)|\le1$ before summing with weights $\Lambda(v)$.
In both applications $q_v w\le(4/3+K/6)T<2T$ and
$M\le UV\le z/(2\sqrt t)$. Hence $H_v\le 1+2T/\sqrt t\le5T$
and $3+\log H_v\le\ell+5$. Since $T\ge6\cdot10^6$ gives
$V=\lfloor9T/2\rfloor\ge27000000$, Lemma~\ref{lem:elementary-primes}
gives $\psi(V)\le1.106V$. The nonzero modes therefore cost at most
\begin{align*}
 &(3\ell+3+1.106V)\bigl(2KU+2T(\ell+5)\bigr)\\
 &\quad\le 2.44\,z/\sqrt t+
 T^2\left\{9.955(\ell+5)+(3\ell+3)
 \left(\frac{4.412}{9\sqrt t}+\frac{2(\ell+5)}{T}\right)\right\}.
\end{align*}
Here $1.106K=2.439836<2.44$ and $9(1.106)=9.954<9.955$.
Replacing $\sqrt t$ by a fixed lower bound, the braces divided by
$\sqrt T$ are a positive combination of $\ell^j e^{-\ell/2}$
($j=0,1$) and $\ell^j e^{-3\ell/2}$ ($j=0,1,2$), all decreasing
for $\ell\ge15$. At $T=6\cdot10^6$, use $\ell<16$ and $\sqrt t\ge1$
to bound the braces by $235<0.10\sqrt T$. For $t\ge1340$ and
$T\ge e^{18.88}$ use $\sqrt t\ge36$ and evaluate at the smaller
$T=1.5\cdot10^8$, where $\ell<19$ gives $240<0.02\sqrt T$.
Both checks are in \texttt{typeI.py}.

Return to the original odd sums. The equation $h=0$ means
$k=aD/q$, so a term occurs precisely when $q\mid D$. This
is impossible for even $q$, as $D$ is odd. Henceforth let $q$
be odd. When $q\mid D$ the quotient $D/q$ is odd, making
$(-1)^k=(-1)^a$ for every such term.

We first record two elementary bounds, for $b\ge1$ integral and $y>0$.
\begin{align*}
 M_b(y)&=\sum_{\substack{n\le y\\(n,b)=1}}\frac{\mu(n)}n,
 & |M_b(y)|&\le1,\\
 N_b(y)&=\sum_{\substack{n\le y\\(n,b)=1}}\frac{\mu(n)}n\log(y/n),
 & |N_b(y)|&\le b/\varphi(b)+3 .
\end{align*}
Both sums vanish for $y<1$. For $y\ge1$ let $\mathcal D_b$ consist
of the positive integers supported on primes dividing $b$.
For $j\ge1$ integral,
$\sum_{n\mid j,\,(n,b)=1}\mu(n)=\prod_{p\mid j,\,p\nmid b}(1-1)
=\mathbf1_{j\in\mathcal D_b}$. Summing over $j\le y$ gives
\[
 yM_b(y)=\#(\mathcal D_b\cap[1,y])+
          \sum_{\substack{n\le y\\(n,b)=1}}\mu(n)\{y/n\}.
\]
The term at $n=1$ in the last sum is $\{y\}$. The two sets
$\mathcal D_b\cap[1,y]$ and $\{2\le n\le y:(n,b)=1\}$ are disjoint,
so $|yM_b(y)|\le\lfloor y\rfloor+\{y\}=y$.
Weighting the divisor identity instead by $1/j$ gives, with
$H_i=\sum_{k=1}^i1/k$,
\[
 \sum_{\substack{n\le y\\(n,b)=1}}\frac{\mu(n)}n H_{\lfloor y/n\rfloor}
 =\sum_{\substack{j\le y\\j\in\mathcal D_b}}\frac1j
 \le\prod_{p\mid b}(1-1/p)^{-1}=b/\varphi(b).
\]
For $j=\lfloor r\rfloor\ge1$, Euler's constant satisfies
$H_j-\log(j+1)\le\gamma\le H_j-\log j$, so
$|H_j-\log r-\gamma|\le1/j\le2/r$. Taking $r=y/n$ replaces the
left side by $N_b(y)+\gamma M_b(y)$ with error at most
$\sum_{n\le y}2/y\le2$. Now use $|\gamma M_b(y)|\le1$.

For odd $l\ge1$, writing $m=ln$ and using
$\mu(ln)=\mu(l)\mu(n)\mathbf1_{(l,n)=1}$ gives
$\sum_{m\le U,\,m\ {\rm odd},\,l\mid m}\mu(m)/m
=\mu(l)M_{2l}(U/l)/l$, also for nonsquarefree $l$. Put
$M_0=M_{2q}(U/q)$, $N_0=N_{2q}(U/q)$,
$A_0=\widehat\eta(-\delta/2)$ and
$A_1=\widehat{\eta_{\log}}(-\delta/2)$. Define
\begin{align*}
 P_0&=\sum_{\substack{v\le V\\(v,2q)=1}}\frac{\Lambda(v)}v,\\
 E_0&=\sum_{\substack{p^j\le V,\ j\ge1\\p\mid q}}
 \frac{g_j\log p}{p^j}\,\mu(q/g_j)
 M_{2q/g_j}\bigl(Ug_j/q\bigr),\qquad g_j=(p^j,q).
\end{align*}
Here $p$ runs over primes. In $I_1$ write $m=qn$. Splitting
$\log(z/m)=\log(z/U)+\log((U/q)/n)$ gives
\[
 q\sum_{\substack{m\le U,\ m\ {\rm odd}\\q\mid m}}
       \frac{\mu(m)}m\log(z/m)
 =\mu(q)\bigl(M_0\log(z/U)+N_0\bigr).
\]
In $I_2$ put $g=(q,v)$. Since $q\mid mv$ means $q/g\mid m$,
the sum of $q\mu(m)/m$ over these odd $m\le U$ equals
$g\mu(q/g) M_{2q/g}(Ug/q)$. Summing with weights $\Lambda(v)/v$
over odd $v\le V$ gives $\mu(q)M_0P_0$ for $g=1$ and $E_0$ for
$g>1$. In particular $q=9,v=3$ give $\mu(q/g)=-1$ despite $\mu(q)=0$.
Thus the zero mode of $I_1-I_2$ is
\begin{equation}\label{eq:v4-typeI-zero}
 \frac{(-1)^az}{2q}
 \left\{A_0\left[\mu(q)\left(N_0+M_0(\log(z/U)-P_0)\right)-E_0\right]
          +A_1\mu(q)M_0\right\}.
\end{equation}
We estimate the difference $\log(z/U)-P_0$ as a single term.

If $p^b\Vert q$ then
$\sum_{j\ge1}(p^j,q)/p^j=b+1/(p-1)\le2b$.
Thus $|M_{2q/g_j}(Ug_j/q)|\le1$ gives
$|E_0|\le\sum_{p^b\Vert q}2b\log p=2\log q\le2u-1$
since $t\ge2q$ and $\log2>1/2$. For $q=1$ the sum is empty.
Since $V\sum_{v\le V}\Lambda(v)/v
=\log(V!)+\sum_{v\le V}\Lambda(v)\{V/v\}$, the bounds
$V\log V-V\le\log(V!)\le V\log V$ and $\psi(V)\le1.106V$
place the sum $\sum_{v\le V}\Lambda(v)/v$ between
$\log V-1$ and $\log V+1.106$. Removing powers of primes dividing
$2q$ costs at most $\sum_{p\mid 2q}\log p/(p-1)\le\log(2q)\le u$.
Thus $\log V-1-u\le P_0\le\log V+1.106$.
The relative loss from the two floors in $UV$ is at most
$9\sqrt t/T^2+2/(9T)\le1/T$, since $t\le T/3$ and $\sqrt T>2000$.
The product before taking floors is $z/(2\sqrt t)$. Consequently
\[
 0\le\log(z/(UV))\le u/2+\log2-\log(1-1/T)<u/2+0.7,
\]
using $-\log(1-1/T)\le2/T$. Subtracting $P_0$ now gives
$-1.106\le\log(z/U)-P_0\le1.5u+1.7$.

For $|\delta|\le8$ we have $2/d=1$. For $|\delta|>8$ we have
$2/d=8/|\delta|$, and $K^2/8<8$, $3K^2/8<1.4\cdot8$.
Hence \eqref{eq:v4-eta-Fourier} gives
$|A_0|\le2/d$ and $|A_1|\le1.4(2/d)$ in both cases.
Since $q$ is odd, $2q/\varphi(2q)=2F$ and $|N_0|\le2F+3$.
Using $|M_0|\le1$, the absolute value of \eqref{eq:v4-typeI-zero}
is at most
\[
 \frac zt\bigl(2F+3+1.5u+1.7+2u-1+1.4\bigr)
 \le (F+1.75u+3)X .
\]
Together with the nonzero modes this proves \eqref{eq:v4-first-I}
and its sharper variant.
\end{proof}

\subsection{A square average of M\"obius divisor sums}

The initial interval of the square average accounts for the additive
term in \eqref{eq:local-H2}. We use
\begin{equation}\label{eq:v4-moebius}
 |m_0(x)|\le\frac{0.03}{\log x}\quad(x\ge11815),\qquad
 m_0(x)=\sum_{n\le x}\frac{\mu(n)}n .
\end{equation}
For $x\ge617990$ this follows from the bound
$(0.010032\log x-0.0568)/\log^2 x$ of Ramar\'e and Zuniga Alterman
\cite[Corollary~1.2]{RZ}. For $n=\lfloor x\rfloor<617990$ the
certificate checks $|m_0(n)|\log(n+1)\le0.03$ if $n\ge11815$ and
$|m_0(n)|\sqrt{n+1}\le1.5$ if $1\le n<11815$. These cover
$[n,n+1)$ by monotonicity of the multipliers and constancy of $m_0$.
Rounding each term down in units of $10^{-30}$ gives an integer
sum $h$ with $10^{30}|m_0(n)|\le |h|+n$. The logarithm test is
automatic if $14(|h|+n)\le0.03\cdot10^{30}$ since $\log617990<14$.

For $v\ge1$ and $\sigma_1(a)=\sum_{d\mid a}d$ define
\[
 T_2(v)=\sum_{j\le v}c_j\big(1-\max(1/2,j/v)\big),\qquad
 c_j=\sum_{\substack{m\max(a,b)=j,\ (a,b)=1\\mab\ {\rm odd}}}
 \frac{\mu(a)\mu(b)}{m\sigma_1(a)\sigma_1(b)} .
\]
Put $k=4/\pi^2$, $\kappa_2=0.15107$, and let $H_2(v)=k\max(T_2(v),0)$
for $1\le v<16$ and $H_2(v)=\kappa_2$ for $v\ge16$.

\begin{lemma}\label{lem:v4-mobius-square}
Let $M\ge U>0$ and $v=M/U$. Then
\begin{equation}\label{eq:v4-square}
 \mathcal S_\mu(M,U):=\sum_{\substack{\max(U,M/2)<m\le M\\m\ {\rm odd}}}
 \left(\sum_{\substack{d\mid m\\d>U}}\mu(d)\right)^2
 \le M\left(H_2(v)+6\sqrt M/U\right).
\end{equation}
For $y\ge1$ one has
\begin{equation}\label{eq:local-H2}
 0\le H_2(y)\le 2/\pi^2,\qquad
 \int_1^y H_2(v)\,\frac{dv}{v}\le \kappa_2\log y+0.0231 .
\end{equation}
\end{lemma}

\begin{proof}
Write the two divisors as $ah,bh$ with $(a,b)=1$ and
$m=abhl$, all variables odd. Set $X=M/(lab)$ and
$w=\max(1/2,l\max(a,b)/v)$. The conditions $h>U/\min(a,b)$
and $m>M/2$ give $h>wX$ and already imply $m>U$. Thus only
$l\max(a,b)<v$ contributes. For fixed $l,a,b$ the sum is
\[
 \mu(a)\mu(b)\sum_{\substack{wX<h\le X\\(h,2ab)=1}}\mu^2(h),
\]
since $\mu(ah)\mu(bh)=0$ if $(h,ab)>1$. For odd $h$,
\[
 \mathbf1_{(h,ab)=1}\mu^2(h)
 =\left(\sum_{d\mid(h,ab)}\mu(d)\right)
  \left(\sum_{\substack{j^2\mid h\\(j,2ab)=1}}\mu(j)\right).
\]
Indeed the first factor vanishes unless the restriction on $j$ is
automatic. Since $(d,j)=1$, the count of odd multiples of $dj^2$
in $(wX,X]$ has main term $(1-w)X/(2dj^2)$.
With $A=\sqrt{X/d}$ the
error for $j\le A$ is at most one by counting a single residue
class in an interval. For $j>A$ the count vanishes and its
main term is at most $A^2/(4j^2)$, as $w\ge1/2$.
The sum of these bounds over odd $j$ is at most $17A/16$. Indeed
for $A<1$ their sum is at most $\pi^2A^2/32<17A/16$.
Otherwise let $j_0$ be the largest odd integer $\le A$ and
$u=(j_0+1)/A\in[2/3,2]$. There are $(j_0+1)/2$ short terms.
Applying the midpoint inequality for $t^{-2}$ on $[j-1,j+1]$
gives $\sum_{j>j_0,\ j\ {\rm odd}} j^{-2}\le 1/(2(j_0+1))$.
The ratio of the error to $A$ is therefore at most
$u/2+1/(8u)\le17/16$ by convexity and comparison of the endpoints.

Only odd coprime squarefree $a,b$ contribute, so
$\sigma_1(a)\sigma_1(b)=\prod_{p\mid ab}(1+p)$. Completing the
absolutely convergent sum in $j$ and summing over $d\mid ab$ gives density
\[
 \frac12\prod_{p\mid ab}(1-1/p)\prod_{p\nmid 2ab}(1-p^{-2})
 =\frac4{\pi^2}\frac{ab}{\sigma_1(a)\sigma_1(b)}.
\]
Here $\tfrac12\prod_{p>2}(1-p^{-2})=4/\pi^2$ and
$(1-1/p)/(1-1/p^2)=p/(p+1)$. Multiplication by
$(1-w)X\mu(a)\mu(b)$ and grouping by $j=l\max(a,b)$ gives
$k M T_2(v)$. For the error put
$Z_o=\sum_{j\ {\rm odd}}j^{-3/2}\le1+3^{-3/2}+1/\sqrt3<1.77$.
For each $l$, writing $d=d_1d_2$ with $d_1\mid a$, $d_2\mid b$,
and dropping coprimalities gives a bound of
\[
 \frac{17}{16}\sqrt{\frac Ml}
 \left(\sum_{\substack{ih<v/l\\ih\ {\rm odd}}}
                   \frac1{i\sqrt h}\right)^2
 \le\frac{17}{16}\sqrt{\frac Ml}\frac vl Z_o^2 .
\]
Indeed $a=d_1h_1,b=d_2h_2$ gives
$(abd)^{-1/2}=(d_1d_2\sqrt{h_1h_2})^{-1}$.
For $y\ge1$,
$\sum_{h\le y,\,h\ {\rm odd}}h^{-1/2}
\le1+\tfrac12\int_1^y t^{-1/2}\,dt=\sqrt y$,
and for $y<1$ the sum is empty. Taking $y=v/(li)$ bounds
the inner sum by $\sqrt{v/l}Z_o$. Summation over odd $l$ gives
$(17/16)Z_o^3 v\sqrt M<6M^{3/2}/U$.

It remains to prove $T_2(v)\le0.37273$ for $v\ge16$, since
$0.37273k<\kappa_2$. Let
\[
 g(x)=\sum_{\substack{a,b\le x,\ (a,b)=1\\ab\ {\rm odd}}}
       \frac{\mu(a)\mu(b)}{\sigma_1(a)\sigma_1(b)}.
 \quad\text{Then}\quad
 T_2(v)=\sum_{\substack{m\le v\\m\ {\rm odd}}}\frac1m
             \int_{1/2}^1g(uv/m)\,du .
\]
Indeed for fixed $m,a,b$ the interval of $u$ has length
$(1-\max(1/2,m\max(a,b)/v))_+$, giving the indicated
coefficient. Here $g(x)=0$ for $x<1$.
For $x\ge N_0=10^6$ we claim that
\begin{equation}\label{eq:v4-g-tail}
 |g(x)|\le1440x^{-0.9}+\frac{0.036}{\log^2 x}.
\end{equation}
Enforcing coprimality gives
\[
 g(x)=\sum_{d\le x,\ d\ {\rm odd}}\frac{\mu(d)}{\sigma_1(d)^2}
 \left(\sum_{\substack{n\le x/d\\(n,2d)=1}}
        \frac{\mu(n)}{\sigma_1(n)}\right)^2 .
\]
Indeed insert $\sum_{d\mid(a,b)}\mu(d)$ and write $a=dn_1,b=dn_2$.
For squarefree $d$ the nonzero terms require $(n_i,d)=1$, and
$\mu(d)^2=1$. The inner sum equals $\sum_{j\le x/d}b_{2d}(j)m_0(x/(dj))$,
where $b_D$ is multiplicative with $b_D(p^i)=p^{-i}$ for $p\mid D$
and $b_D(p^i)=p^{-i}/(p+1)$ otherwise, for $i\ge1$.
For $D=2d$ the convolution with $\mu(n)/n$ has local
coefficient $b_D(p^i)-b_D(p^{i-1})/p$. This is zero for $p\mid D$
or $i\ge2$, and equals $-1/(p+1)$ for $p\nmid D$, $i=1$,
which proves the assertion by multiplicativity.
By \eqref{eq:v4-moebius} and the small range checked there,
\[
 |m_0(t)|\le1.5\,t^{-0.45}+
          \frac{0.03}{\log x}(x/t)^{0.11}\qquad(1\le t\le x).
\]
For $t<11815$ use $t^{-1/2}\le t^{-0.45}$. Otherwise
$\log\log x-\log\log t=\int_t^x du/(u\log u)\le0.11\log(x/t)$.
For $s>1/2$ set
\[
 \mathcal F(s)=\sum_{d\ {\rm odd}}\frac{\mu^2(d)d^{2-2s}}{\sigma_1(d)^2}
     \left(\sum_{j\ge1} b_{2d}(j)j^{1-s}\right)^2.
\]
The Euler product is
\[
 \mathcal F(s)=(1-2^{-s})^{-2}
 \prod_{p>2}\big((1+h_p/p)^2+h_p^2\big),\qquad
 h_p=\frac{p^{-s}}{(1+1/p)(1-p^{-s})}.
\]
For an odd prime, put $y=p^{-s}$. When $p\nmid d$, each
inner series contributes $1+y/((p+1)(1-y))=1+h_p/p$.
When $p\mid d$, the outer weight contributes
$p^{2-2s}/(p+1)^2$ and the two inner factors contribute
$(1-y)^{-2}$, giving $h_p^2$. The prime $2$ never divides $d$
and always divides $2d$. This proves the product by monotone
convergence. The odd factors differ from one by
$O_s(p^{-1-s}+p^{-2s})$, which also proves finiteness.
To show $\mathcal F(0.55)<320$ and $\mathcal F(0.89)<20$, factor
out $\zeta(2s)\le1+1/(2s-1)$, including $1-p^{-2s}$ in every
remaining factor, even at $2$. For either exponent and $p>10^4$
we have $0<y=p^{-s}<10^{-2.2}<0.007$.
Writing $L_p=(1-y^2)((1+h_p/p)^2+h_p^2)$, we get
\begin{align*}
 \log L_p&\le L_p-1\\
 &=-y^2+\frac{2y(1+y)}{p(1+1/p)}
   +\frac{y^2(1+y)}{1-y}\frac{1+p^{-2}}{(1+1/p)^2}\\
 &\le\frac{2y(1+y)}p+\frac{2y^3}{1-y}
 \le \frac{3y}p+3y^3 .
\end{align*}
Replacing primes by all integers in this last positive upper
bound and integrating the decreasing powers from $10^4$ gives
\[
 \sum_{p>10^4}\log L_p\le
 \frac{3(10^4)^{-s}}s+\frac{3(10^4)^{1-3s}}{3s-1}<0.06 .
\]
Both terms are largest at $s=0.55$. With $e^{0.06}<1/0.94$,
enclosing $p^{-s}$ for $p\le10^4$ between consecutive multiples
of $10^{-12}$ by taking hundredth powers gives upper bounds
$270.094$ and $13.648$, respectively, in \texttt{typeII.py}.
In these products one uses the lower endpoint for $y$ in
$1-y^2$ and the upper endpoint for $y$ in $h_p$ and in
$(1-2^{-s})^{-2}$. To finish, insert the bound on $m_0(x/(dj))$
in the inner sum, extend the two nonnegative sums in $j$ to infinity
and apply $(a+b)^2\le2a^2+2b^2$. Taking absolute values in the
outer sum and extending it gives
\[
 |g(x)|\le 2(1.5)^2 x^{-0.9}\mathcal F(0.55)
         +\frac{2(0.03)^2}{\log^2 x}\mathcal F(0.89).
\]
The bounds $320,20$ yield \eqref{eq:v4-g-tail}.

For $C_0=1000$ we use the following finite bounds.
\begin{align*}
 \frac14\sum_{j\le C_0}g(j)\log(1+1/j)&<0.361,&
 \sum_{j\le C_0}|g(j)|&<20,\\
 (j+1)|g(j)|&<2.5 &&(C_0<j\le N_0),\\
 T_2(n)&<0.37273 &&(16\le n\le20000,\ n\in\mathbb Z).
\end{align*}
Put $a_n=\mu(n)/\sigma_1(n)$ for odd $n$, zero otherwise.
With $B_d=\sum_{j<n,\ d\mid j}a_j$ the increment is
$g(n)-g(n-1)=\mathbf1_{n=1}+2a_n\sum_{d\mid n}\mu(d)B_d$,
since $(1,1)$ is the only coprime diagonal pair. Then add $a_n$
to each $B_d$ with $d\mid n$. Rounding $a_n$ down to units of
$10^{-30}$ changes each product by at most $2\cdot10^{-30}+10^{-60}$,
so the $N_0^2$ possible ordered pairs give error at most
$E_g=3N_0^2\,10^{-30}$ in $g(n)$. Add $2E_g$ to each computed
difference in
\[
 c_j=\sum_{\substack{m\mid j\\m\ {\rm odd}}}
       \frac{g(j/m)-g(j/m-1)}m .
\]
Round divisions up even for negative numerators, since the weights
of $c_j$ in $T_2$ are nonnegative. For the resulting bounds
$\bar c_j$ set $B(n)=\sum_{j\le n}\bar c_j$,
$D(n)=\sum_{j\le n}j\bar c_j$. With $h=\lfloor n/2\rfloor$ we get
$T_2(n)\le B(n)-B(h)/2-(D(n)-D(h))/n$. The only breakpoints are
$j,2j$, with continuous matching. Since $T_2(v)$ is affine in $1/v$
between successive integers, the checks cover $[16,20000]$.

For logarithms \texttt{typeII.py} uses the series of
Section~\ref{sec:certificate}. After division by $2^j$, $j\ge0$,
to reach $[1,2]$, it rounds the first $33$ terms down in units
of $10^{-30}$. The tail is at most $2\cdot3^{-67}/(67(1-1/9))<10^{-30}$,
so the width including $j\log2$ is at most $34(j+1)$ units.

For $v\ge20000$ and $j\ge1$, measure $j\le uv/m<j+1$ in $u/m$.
The coefficient of $g(j)$ is the sum over all positive odd $m$ of
\[
 f_j(m)=\left(\min(1/m,(j+1)/v)-\max(1/(2m),j/v)\right)_+ .
\]
Here $m>v$ gives $f_j(m)=0$. For $\tau\ge0$, $f_j(m)>\tau$ holds precisely when
both upper entries exceed both lower entries by more than
$\tau$. These linear inequalities in $1/m$ define an interval,
possibly empty. Also $f_j\le1/v$, and by reversing integrations,
\[
 \int_0^\infty f_j(m)\,dm=
 \int_{j/v}^{(j+1)/v}\int_{1/(2y)}^{1/y}dm\,dy
 =\tfrac12\log(1+1/j)\qquad(j\ge1).
\]
On each level interval the number of positive odd integers differs
from half its length by at most one. Integrating in $\tau$ gives
coefficient $\tfrac14\log(1+1/j)$ with absolute error at most
$1/v$. Thus the signed sum for $j\le C_0$
contributes at most $0.361+20/v$. The range $C_0+1\le uv/m<N_0$
contributes at most $2.5(\log2)/C_0$. Indeed, with
$j=\lfloor uv/m\rfloor$ we have
$|g(uv/m)|/m\le2.5/((j+1)m)\le2.5/(uv)$ and $m<v/C_0$.
Integrate in $u$ and bound the number of indices by $v/C_0$.
The two terms of \eqref{eq:v4-g-tail} on $uv/m\ge N_0$ contribute
at most
\[
 \frac{1440}{0.9N_0^{0.9}}\int_{1/2}^1 u^{-0.9}\,du
   +\frac{0.018}{\log(N_0/2)} .
\]
Indeed we may sum over all positive $m\le v/N_0$, using the integral
bounds from zero for the decreasing functions $m^{-0.1}$ and
$1/(m\log^2(v/(2m)))$. For the first term use
$\int_0^{v/N_0}m^{-0.1}\,dm=(v/N_0)^{0.9}/0.9$.
For the second, $t=\log(v/(2m))\ge\log(N_0/2)>2$,
so its derivative in $m$ is $(2-t)/(m^2t^3)<0$.
The integral is $1/\log(N_0/2)$ and the $u$-interval has
length $1/2$. Adding all three ranges and using $20/v\le0.001$
gives an upper bound $0.369371<0.370$.

For $j<16$ the even coefficients vanish and
\[
 (c_1,c_3,\ldots,c_{15})=
 \left(1,-\frac16,-\frac1{20},-\frac1{336},-\frac1{18},
         \frac{23}{1584},\frac{17}{728},-\frac{571}{10080}\right).
\]
On $[1,2]$, $T_2(v)=1-1/v$. For $i<v<i+1$ and
$2\le i\le15$ integral, differentiation gives
$v^2T_2'(v)=\sum_{\lfloor i/2\rfloor<j\le i}jc_j$.
In increasing order of $i$ these sums, multiplied by $2016$, are
\[
 \begin{gathered}
 0,\ -1008,\ -1008,\ -1512,\ -504,\ -546,\ -546,\\
 -1554,\ -1050,\ -728,\ -728,\ -116,\ -74,\ -1787 .
 \end{gathered}
\]
Thus $0<T_2(v)\le1/2$ on $[2,16]$ by continuity and
$T_2(16)=8562121/23063040>0.37$. Hence $H_2=kT_2$ on $[1,16)$,
and $0\le H_2\le2/\pi^2$ everywhere since $\kappa_2<2/\pi^2$.
Put $D(y)=\int_1^y H_2(v)\,dv/v-\kappa_2\log y$ for $y\ge1$.
For $j\le y\le16$ the integral of the weight of $c_j$ from $j$
to $y$ against $dv/v$ is $K(y/j)$, where $K(u)=\log u+1/u-1$
on $[1,2]$ and $K(u)=(\log(2u)-1)/2$ on $[2,\infty)$, by splitting
at $2j$. The value at $16$ does not affect the integral.
Using $3.1415926<\pi<3.1415927$ gives
\begin{align*}
 D(15)&=k\sum_{j\le15}c_j K(15/j)-\kappa_2\log15<0.023043,\\
 0&<kT_2(15)-\kappa_2<0.00090,\qquad
 kT_2(31/2)-\kappa_2<0.00012 .
\end{align*}
For $1<y<16$, $yD'(y)=kT_2(y)-\kappa_2$ increases up to $2$
and is nonincreasing thereafter. Thus $D$ attains its maximum
on $[1,2]$ at an endpoint and increases on $[2,15]$ since
$kT_2(15)>\kappa_2$. Each half of $[15,16]$ has logarithmic length
at most $1/30$ by $\log(1+s)\le s$. The two derivative bounds give
$D(y)\le0.023043+(0.00090+0.00012)/30<0.0231$ there.
We have $D(1)=0$ and $D$ is constant for $y\ge16$.
For $15<y<16$, $T_2(y)=a_*-b_*/y$ is strictly decreasing, with
\[
 a_*=\tfrac12\sum_{j\le7}c_j+\sum_{8\le j\le15}c_j
     =\frac{113819}{360360},\qquad
 b_*=\sum_{8\le j\le15}jc_j=-\frac{1787}{2016}.
\]
Since $\pi>3.1415926$ gives $\kappa_2/k>a_*$, the stationary point
is $y_*=-b_*/(\kappa_2/k-a_*)$. The enclosures in \texttt{local.py} give
\begin{gather*}
 15.57774663<y_*<15.57774664,\\
 0.02305894831<D(y_*)<0.02305894832,\qquad D(4)>0.00676777 .
\end{gather*}
Here $K(y_*/j)$ uses its second branch for $j\le7$ and its first
for $8\le j\le15$. Since $D$ increases up to $y_*$ on $[15,16]$
and decreases thereafter on that interval, $D(y_*)$ is the global
maximum by the preceding endpoint comparisons.
\end{proof}

\begin{remark}\label{rem:T4}
For $v=2$, grouping by $j=m\max(a,b)$ identifies the triple sum
in \cite[(5.28)]{H} and \cite[(4.28)]{Hmin} with $T_2(S)$.
The main term in \cite[(5.19)]{H} is $4xT_2(S)/(\pi^2W)$.
Any $G_2$ serving as the stated majorant must therefore satisfy
$G_2(S)\ge T_2(S)$ for $1\le S<16$. Up to $4$ only $c_1=1$
and $c_3=-1/6$ contribute, giving
\[
 I:=\int_1^4 T_2(S)\frac{dS}{S}
 =K(4)-\tfrac16K(4/3)
 =\frac{7\log2+\log3}{6}-\frac{11}{24}
 >0.5334>0.37273\log4 .
\]
Thus no such majorant satisfies \cite[(5.32)]{H} or
\cite[(4.32)]{Hmin}. Since $T_2\ge0$ on $[1,16)$, the envelope
$H_2^{\rm old}$ built from any such $G_2$ by \cite[(5.35)]{H}
or \cite[(4.35)]{Hmin} dominates our $H_2$ there. Both equal
$\kappa_2$ on $[16,\infty)$. Accordingly the integrals in
\cite[(5.36)]{H} and \cite[(4.36)]{Hmin}
at $T=4$ are at least $4I/\pi^2>0.21619>0.20943>0.15107\log4$.
For every $T\ge16$ their excess over $\kappa_2\log T$ is at
least $D(16)>0.02305$, by the same sum with $K(16/j)$.
Using \eqref{eq:v4-square} with our $H_2$, the corresponding
integral in the normalization of \cite[(6.25)]{H} satisfies,
for $\beta>0$ and $T\ge1$,
\[
 \int_1^T\left(\frac\beta2+\frac{H_2(S)}\beta\right)\frac{dS}S
 \le \left(\frac\beta2+\frac{\kappa_2}\beta\right)\log T
       +\frac{0.0231}\beta
\]
by \eqref{eq:local-H2}. This estimate uses only the replacement
envelope $H_2$.
\end{remark}

\subsection{Separating the Type II variables}

For $U,V>0$ and $V\le W\le z/U$ put $M=z/W$, $W_0=\max(V,W/2)$,
$\mathcal I_M=\{m\ {\rm odd}:\max(U,M/2)<m\le M\}$ and
\[
 P(W)=\sum_{m\in\mathcal I_M}
      \left|\sum_{W_0<p\le W}(\log p)e(\alpha mp)\right|^2 .
\]

\begin{lemma}\label{lem:v4-type-bilinear}
Suppose $U>0$ and $10^7\le V\le z/U$. With
$K_1=0.203+6\sqrt{z/V}/U$ one has
\begin{equation}\label{eq:v4-bilinear}
 |J(U,V)|\le 4\int_V^{z/U}\sqrt{\mathcal S_\mu(z/W,U)P(W)}\,\frac{dW}W
       +20z\sqrt{\frac{K_1(1/4+1/U)}V}.
\end{equation}
For every $W\ge V\ge10^7$ let $W_0=\max(V,W/2)$ and
$h_V(W)=2(\psi(W)-\psi(W_0))/W$.
The first line below holds throughout this range. The integral
bound holds for $X\ge V\ge4.49\cdot1.5\cdot10^8$ and every
nonnegative, nonincreasing $R\in C^1[V,X]$.
\begin{equation}\label{eq:v4-primes-square}
\begin{aligned}
 \sum_{W_0<p\le W}(\log p)^2
   &\le \tfrac12 h_V(W) W\log W,\qquad 0\le h_V(W)\le1.388,\\
 \int_V^X h_V(W)R(W)\,\frac{dW}W
   &\le\int_V^X R(W)\,\frac{dW}W+0.06R(V).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Regrouping $\mu_{>U}*\mathbf1$ gives
\[
 J=\sum_{\substack{m>U,\ n>V\\mn\ {\rm odd}}}
 b(m)\Lambda(n)\eta_2(mn/z)e(\alpha mn),\qquad
 b(m)=\sum_{\substack{d\mid m\\d>U}}\mu(d).
\]
Taking $n/W$ as Mellin variable in $\eta_2=\eta_1*_M\eta_1$ and
ignoring the null set of window endpoints gives
\begin{equation}\label{eq:bilinear-window}
 \eta_2(mn/z)=4\int_0^\infty
 \mathbf1_{z/(2W)<m\le z/W}\mathbf1_{W/2<n\le W}\,\frac{dW}W.
\end{equation}
The sums are finite since $mn\le z$, and $m>U,n>V$ require
$V<W<z/U$. At fixed $W$ the prime contribution before the factor
$4$ is at most $\sqrt{\mathcal S_\mu(M,U)P(W)}$ by Cauchy--Schwarz,
as $\sum_{m\in\mathcal I_M}|b(m)|^2=\mathcal S_\mu(M,U)$ and $p>V>2$.
Including powers of two in the absolute bound for proper prime
powers, Lemma~\ref{lem:elementary-primes} gives
\[
 \psi(W)-\theta(W)
 \le2\sqrt W\left(1+W^{-1/6}+W^{-1/4}
             +((\log W)/\log2-4)W^{-3/10}\right)<2.5\sqrt W .
\]
We separated exponents $2,3,4$. The expression in parentheses
decreases for $W\ge10^7$ by differentiation in $\log W$.
Since $\#\mathcal I_M\le M/4+1$, $M\ge U$ and $2/\pi^2<0.203$,
\eqref{eq:v4-square} gives
\[
 \sum_{m\in\mathcal I_M}|b(m)|
 \le\sqrt{(M/4+1)K_1M}\le M\sqrt{K_1(1/4+1/U)}.
\]
Multiplying by $4(2.5)\sqrt W$ and using $M=z/W$ and
$\int_V^\infty W^{-3/2}\,dW=2/\sqrt V$ gives the second term
of \eqref{eq:v4-bilinear}.

For \eqref{eq:v4-primes-square} use $\log p\le\log W$. With
$n=\lfloor W\rfloor$, the binomial argument in
Lemma~\ref{lem:elementary-primes} bounds the contribution of
$(\lceil n/2\rceil,n]$ by $n\log2$. This misses at most one
integer of $(W/2,W]$. Thus for $W\ge10^7$,
\begin{equation}\label{eq:dyadic-lambda-local}
  \psi(W)-\psi(W/2)\le W\log2+\log W<0.694W,
\end{equation}
which gives $h_V(W)<1.388$. Assume henceforth $V\ge4.49\cdot1.5\cdot10^8$.
We prove
\begin{equation}\label{eq:v4-h-cumulative}
 \int_V^x h_V(W)\,\frac{dW}W\le\log(x/V)+0.06\qquad(x\ge V).
\end{equation}
Use $0.92y\le\psi(y)\le1.106y$ for $y\ge y_0=2.7\cdot10^7$
from Lemma~\ref{lem:elementary-primes}. For $V\le x\le2V$
and $s=\log(x/V)$ the integral is at most
$2.212s-1.84(1-e^{-s})\le s$, since
$1.212s-1.84(1-e^{-s})$ is convex and nonpositive at $0,\log2$.

For $x\ge2V$, reversing the finite sum and the integral gives
\[
 \int_V^x h_V(W)\,\frac{dW}W=G(x)-A_0(V),\quad
 G(x)=\sum_{n\le x}\frac{\Lambda(n)}n\min(1,2-2n/x),\quad
 A_0(v)=\sum_{n\le v}\frac{\Lambda(n)}n .
\]
Indeed $V<n\le x$ contributes
$2\Lambda(n)\int_n^{\min(x,2n)}W^{-2}\,dW$ and $n\le V$
has unit weight in $G(x)$ since $x\ge2V$. For $v\ge V$ put
\[
 B_0(v)=\frac2{v^2}\int_0^v\log(\lfloor u\rfloor!)\,du,\qquad
 C_0(v)=\frac1{v^2}\sum_{n\le v} n\Lambda(n).
\]
In $B_0(v)$ the main integral is
$2v^{-2}\int_0^v (u\log u-u)\,du=\log v-3/2$.
Integrating the error $1+\max(0,\log u)$ from
Lemma~\ref{lem:elementary-primes} gives
$|B_0(v)-\log v+3/2|\le2(1+\log v)/v<10^{-6}$.
Both $2(1+\log v)/v$ and $(y_0/v)^2$ decrease from
$v=4.49\cdot1.5\cdot10^8$ onwards. Partial summation gives
\[
 C_0(v)=\frac{\psi(v)}v-\frac1{v^2}\int_0^v\psi(t)\,dt
 \le\frac{\psi(v)}v-0.46\big(1-(y_0/v)^2\big)
 \le\frac{\psi(v)}v-0.459\le0.647 .
\]
With $b_0(u)=\{u\}(1-\{u\})\in[0,1/4]$, the identity
$\log(\lfloor u\rfloor!)=\sum_{n\le u}\Lambda(n)\lfloor u/n\rfloor$
and $2\int_0^t\lfloor s\rfloor\,ds=t^2-t+b_0(t)$ yield
\[
 B_0(v)=\sum_{n\le v}\frac{\Lambda(n)}n
 \left(1-\frac nv+\frac{n^2}{v^2}b_0(v/n)\right).
\]
Consequently $A_0(V)\ge B_0(V)+\psi(V)/V-C_0(V)/4\ge\log V-0.696$,
since $0.75(0.92)+0.459/4-1.5-10^{-6}=-0.695251$.
For $n\le x$ the coefficient of $\Lambda(n)/n$ in $2B_0(x)-B_0(x/2)$
apart from the $b_0$ terms is
$2(1-n/x)-(1-2n/x)_+=\min(1,2-2n/x)$.
The $b_0$ terms contribute at least $-C_0(x/2)/4$, so
\[
 G(x)\le2B_0(x)-B_0(x/2)+C_0(x/2)/4\le\log x-0.645
\]
since $\log 2-1.5+3\cdot10^{-6}+0.647/4<-0.645$.
Now $0.696-0.645<0.06$ gives \eqref{eq:v4-h-cumulative}.
Put $D_V(u)=\int_V^u(h_V(W)-1)\,dW/W$. Then $D_V(V)=0$ and
\[
 \int_V^X(h_V-1)R\,\frac{dW}{W}
 =R(X)D_V(X)+\int_V^X D_V(W)(-R'(W))\,dW
 \le0.06R(V),
\]
by nonnegativity of $R(X)$ and $-R'$. This proves the last claim.
\end{proof}

\subsection{A prime block estimate with two spacings}

\begin{lemma}\label{lem:v4-prime-block}
Let $z=T^3$, $T\ge1.5\cdot10^8$, $Q=3T^2/4$, and suppose
$2\alpha\equiv a/q+\delta/z\pmod1$, $(a,q)=1$,
$1\le q\le T/6$ with $q$ integral and $q|\delta|\le z/Q$.
Take $U\ge0.1924T^{3/2}$ and $4.49T\le V\le W\le z/U$.
Put $d=\max(2,|\delta|/4)$, $t=dq$, $F=q/\varphi(q)$.
Take $b=2q$ if $|\delta|<8$, and $b=t(1+z/(2UQ))$ otherwise. Then
\begin{equation}\label{eq:v4-prime-block}
 P(W)\le h_V(W)W\,\frac{\log W}{\log(W/b)}
       \left(\frac z{4d\varphi(q)}+\frac{1.001 F W}{2}\right).
\end{equation}
\end{lemma}

\begin{proof}
We have $t=\max(2q,q|\delta|/4)\le T/3$. In particular
\[
 W/Q\le\frac{4}{3(0.1924)\sqrt T}<0.003,\qquad
 1\le b/t\le1+\frac{2}{3(0.1924)\sqrt T}<1.0015.
\]
Thus $W>b$. Let $S(\beta)=\sum_{W_0<p\le W}(\log p)e(\beta p)$,
$D_p=\sum_{W_0<p\le W}(\log p)^2$. We may assume a nonempty
support interval of $N\le W/2+1$ consecutive integers.
For squarefree $r\le W_0$, the Ramanujan sum at $p>W_0$ is
$\mu(r)$ by inclusion-exclusion. Summing $S(\beta+h/r)$ over
reduced $h\bmod r$ thus gives $\mu(r)S(\beta)$, so
Cauchy--Schwarz yields
\[
 \frac{|S(\beta)|^2}{\varphi(r)}\le
 \sum_{\substack{h\bmod r\\(h,r)=1}}|S(\beta+h/r)|^2 .
\]
Also, for nonnegative nonincreasing weights $w$,
\begin{equation}\label{eq:v4-lift}
 F\sum_{\substack{r\le R\\(r,q)=1}}\frac{\mu^2(r)}{\varphi(r)}w(r)
 \ge \sum_{r\le R}\frac{\mu^2(r)}{\varphi(r)}w(r).
\end{equation}
Indeed split squarefree $r=r_0r_1$ with $r_0\mid{\rm rad}(q)$,
$(r_1,q)=1$. Replacing $w(r)$ by $w(r_1)$ and imposing only
$r_1\le R$ gives the left side since
$\sum_{r_0\mid{\rm rad}(q)}1/\varphi(r_0)
=\prod_{p\mid q}(1+1/(p-1))=F$.
Write $F_1(y)=\sum_{r\le y}\mu^2(r)/\varphi(r)$. Each squarefree $r$
contributes $\sum_{\operatorname{rad}(n)=r}1/n=1/\varphi(r)$
by geometric summation. Thus $F_1(y)\ge\sum_{n\le y}1/n\ge\log y$
for $y\ge1$, and $F_1(y)=0>\log y$ for $0<y<1$.

Let $|\delta|<8$. Split $\mathcal I_M$ into blocks of $q$
successive terms, allowing a shorter last block. There are at most
$(M/4+1+q-1)/q=M/(4q)+1$ blocks since $\#\mathcal I_M\le M/4+1$.
On a block $m=m_0+2j$, $0\le j<J_0\le q$, the angles satisfy
$\beta_j=\alpha(m_0+2j)\equiv\alpha m_0+ja/q+j\delta/z\pmod1$.
Shift each angle by every reduced $h/r$ with $r\le R\le W_0$ and
$(r,q)=1$, including $0/1$ once. A coincidence of rational parts
modulo one would give $j\equiv j'\pmod q$ on multiplying by $rr'$,
hence $j=j'$ and identical shifts. Distinct rational parts have
spacing at least $1/(qrr')$, and the perturbations differ by at
most $q|\delta|/z\le1/Q$. The distance is therefore at least
$\max(d_r,d_{r'})$ with $d_r=1/(qrR)-1/Q$.
All choices below have $rR\le X=W/q$, so $0<d_r\le1$ and
\[
 N+2/d_r\le\frac W2
 \left(1+\frac2W+\frac{4rR}{X-(W/Q)rR}\right)
 \le\frac W2\left(1+\frac2W+\frac{4rR}{X-0.003rR}\right).
\]
The reciprocal $w(r)$ of the last parenthesis is nonincreasing.
The Ramanujan sum bound and Lemma~\ref{lem:weighted-spaced} give
\[
 \left(\sum_{\substack{r\le R\\(r,q)=1}}
       \frac{\mu^2(r)w(r)}{\varphi(r)}\right)\sum_j |S(\beta_j)|^2
 \le \sum_{\substack{r\le R\\(r,q)=1}}\mu^2(r)w(r)
       \sum_j\sum_{h\bmod r}^{*}|S(\beta_j+h/r)|^2
 \le WD_p/2 .
\]
The star denotes reduced residues. By \eqref{eq:v4-lift},
with $X=W/q\ge26$, this bounds the block sum by
\[
 \frac{F W D_p}{2\,\mathcal B_W(R,X)},\qquad
 \mathcal B_W(R,X)=
 \sum_{r\le R}\frac{\mu^2(r)}{\varphi(r)}
   \left(1+\frac2W+\frac{4rR}{X-0.003rR}\right)^{-1}.
\]
We choose $R$ so that $2\mathcal B_W(R,X)\ge\log(X/2)$.
Take $(R,A,B)=(3,26,94)$ or $(6,94,500)$ and $A\le X\le B$.
For $r\le R$ put $\lambda_r=\mu^2(r)/\varphi(r)$ and $c_r=4.02rR$.
Since $rR\le R^2<X$ and $W\ge4.49T$, we have
$2X/(WrR)+4/0.997\le1000/(4.49\cdot1.5\cdot10^8)+4/0.997<4.02$.
It follows that
$2\mathcal B_W(R,X)\ge S_R(X):=2\sum_{r\le R}\lambda_r X/(X+c_r)$.
Put $D_R(X)=S_R(X)-\log(X/2)$ and $C=c_R\in(A,B)$. Then
\[
 XD_R'(X)=2\sum_{r\le R}\lambda_r f_r(X)-1,\qquad
 f_r(X)=Xc_r/(X+c_r)^2.
\]
Each $f_r$ increases up to $c_r$ and decreases thereafter.
On $[A,C]$, using $\min(f_r(A),f_r(C))$ for each term gives
$XD_R'>0.098299$ for $R=3$ and $XD_R'>0.203914$ for $R=6$.
On $[C,B]$ all $f_r$ decrease, so $XD_R'$ is nonincreasing.
Thus $t\mapsto D_R(e^t)$ is concave on $[\log C,\log B]$.
Since $D_R(C)\ge D_R(A)$ it suffices to check $A,B$.
At the four endpoints in order, $u=S_R(X)-0.23>0$ and
$\sum_{j=0}^{12}u^j/j!-X/2$ exceeds
$0.355271,0.279020,0.509702,7.004803$, respectively, by rational
arithmetic (\texttt{typeII.py}). Thus $D_R>0.23$ throughout.

For $X\ge500$ take $R=\sqrt{0.249X}>10$. Each denominator in
$\mathcal B_W$ is at most $1+r/R$ since $2R/W<0.001$, $r\ge1$ and
$4R^2/(X-0.003R^2)=4(0.249)/(1-0.003(0.249))<0.997$.
In all cases $R\le\sqrt X\le\sqrt W\le W_0$. For $X\ge500$ it suffices to show
\[
 \sum_{r\le R}\frac{\mu^2(r)}{\varphi(r)(1+r/R)}
      \ge\log R+0.36\qquad(R\ge10),
\]
since $\log(0.498)+0.72>0$.
For $10\le k<2000$ integral the sum at $k$ exceeds
$\log(k+1)+0.36$, which covers $[k,k+1)$ by monotonicity.
The program \texttt{typeII.py} checks these sums by rounding
summands down to multiples of $10^{-30}$.

For $R\ge2000$ we use $F_1(y)\ge\log y+1.2$ for $y\ge100$.
For $y\ge500000$ we need only the elementary
\eqref{eq:direct-sieve-approx} and \eqref{eq:direct-sieve-constants}
for modulus one, independent of the arc estimate, since
$1.33-10/(500000)^{1/3}>1.2$.
For the finite range start at $n=100$, set $n'=n+\max(1,\lfloor
n/1000\rfloor)$, check $F_1(n)>\log n'+1.2$, and repeat at $n'$.
Each comparison covers $[n,n')$, by monotonicity of $F_1$.
By partial summation the weighted sum is
\[
 \tfrac12 F_1(R)+\int_0^1\frac{F_1(Rs)}{(1+s)^2}\,ds
 \ge\log R+1.2-\log2-\frac{120}R>\log R+0.36 .
\]
Here $F_1(Rs)\ge\log(Rs)$ for $s>0$, with an extra $1.2$ for
$s\ge100/R$. The omitted constant costs at most $120/R$ and
$\int_0^1\log s\,(1+s)^{-2}\,ds=-\log2$ by parts with primitive
$s/(1+s)$.
Multiplying the block bound by $M/(4q)+1$ and using
\eqref{eq:v4-primes-square} gives
\[
 P(W)\le h_V(W)W\frac{\log W}{\log(W/(2q))}
       \left(\frac z{8\varphi(q)}+\frac{FW}2\right)
\]
since $MW=z$. This proves \eqref{eq:v4-prime-block} for this case.

Now let $|\delta|\ge8$. For $m=2j+1$ we have
$\alpha m\equiv\alpha+ja/q+j\delta/z\pmod1$. Put
\[
 \omega=q|\delta|/z,\qquad \Delta=|\delta|/(4W),\qquad
 R=(q(\omega+\Delta))^{-1/2}.
\]
Since $|j-j'|\le M/4$, the perturbations have span at most $\Delta$.
Also
\[
 q(\omega+\Delta)=\frac{t}W(1+4qW/z)\le b/W,
 \qquad 1<R\le\sqrt{W/t}\le W_0 .
\]
Here we used $4qW/z\le4q/U\le 2T/(3U)=z/(2UQ)$,
$t\le T/3$ and $W\ge4.49T$.
Use the same shifts $h/r$ as before. Distinct rational parts
have spacing at least $1/(qR^2)=\omega+\Delta$, leaving at least
$\omega$ after perturbation. Coincident rational parts force
$j\equiv j'\pmod q$ and identical shifts. For distinct indices
we then have $|j-j'|\ge q$, so the displacement difference has
absolute value in $[\omega,\Delta]$. This interval is empty if
$\Delta<\omega$, and otherwise $\Delta=t/(qW)\le t/W<1/2$ ensures
the same distance modulo one. Apply Lemma~\ref{lem:sharp-spaced}
with common spacing $0<\omega\le1/Q<1$. By \eqref{eq:v4-lift}
with $w=1$ and $F_1(R)\ge\log R\ge\tfrac12\log(W/b)$ we obtain
\[
 P(W)\le\frac{2F}{\log(W/b)}
       \left(\frac W2+1+\frac z{|\delta|q}\right)D_p .
\]
Now use \eqref{eq:v4-primes-square},
$W/2+1\le1.001W/2$ and
$Fz/(|\delta|q)=z/(4d\varphi(q))$ to obtain
\eqref{eq:v4-prime-block}. This argument includes $|\delta|=8$.
\end{proof}

\subsection{Integration for the first Type II estimate}
Adopt the hypotheses, cutoffs and notation of
Lemma~\ref{lem:v4-typeI-first} with $T\ge1.5\cdot10^8$.
Write $\ell=\log T$. Since $t\le T/3$,
\[
 U\ge0.1924T^{3/2},\quad V\ge4.49T,\qquad
 (1-1/T)\frac z{2\sqrt t}\le UV\le\frac z{2\sqrt t}.
\]
Indeed $U\ge(\sqrt3/9)T^{3/2}-1$ and the relative floor loss
in $UV$ is at most $9\sqrt t/T^2+2/(9T)\le1/T$ as above.
Set $\lambda=\log(z/(UV))$, $\xi=6\sqrt{z/V}/U$, $K_1=0.203+\xi$,
and take $b$ from Lemma~\ref{lem:v4-prime-block}. Then
$t\le b\le1.0015t$, $\xi\le6/(0.1924\sqrt{4.49T})<0.0061$
and $K_1<0.21$. Put $D=\log(9T/(2.004t))$. Use $V\ge4.5T-1$ to get
\[
 \log(V/b)\ge\log\frac{3(4.5-1/T)}{1.0015}>2.60119080,\qquad
 \frac{V/b}{e^D}\ge\frac{(4.5-1/T)2.004}{9(1.0015)}>1.00049 .
\]
Both lower bounds increase with $T$ and are checked at $1.5\cdot10^8$.
In particular $\log(V/b)>D+0.00048$ since $\log(1+s)\ge s/(1+s)$
for $s\ge0$.
Since $UV<z$ and $V\ge4.49\cdot1.5\cdot10^8$, we may apply
\eqref{eq:v4-primes-square} to $R(W)=\log W/\log(W/b)$.
Together with \eqref{eq:v4-square}, \eqref{eq:v4-bilinear} and
\eqref{eq:v4-prime-block} this gives
\begin{equation}\label{eq:v4-first-II}
\begin{aligned}
 |J|&\le\frac z{\sqrt{d\varphi(q)}}\sqrt{(A+0.06R(V))B}+E,\\
 A&=\lambda+\log b\,\log\left(1+\frac{\lambda}{\log(V/b)}\right),\\
 B&=0.60428\lambda+0.0924+8\xi,\\
 E&=8\sqrt{1.388\cdot1.001K_1F/2}\,\frac z{\sqrt U}
                 \sqrt{\frac{\log V}{\log(V/b)}}
       +20z\sqrt{\frac{K_1(1/4+1/U)}V}.
\end{aligned}
\end{equation}
To see this, set $H(W)=H_2(z/(WU))+6\sqrt{z/W}/U$ and split
the square root of the bound in \eqref{eq:v4-prime-block}.
Including the factor $4$ from \eqref{eq:v4-bilinear}, the first
term is at most $2z\sqrt{H(W)h_V(W)R(W)/(d\varphi(q))}$.
By Cauchy--Schwarz its integral against $dW/W$ is at most
\[
 \frac z{\sqrt{d\varphi(q)}}
 \left(\int_V^{z/U}h_V(W)R(W)\,\frac{dW}W\right)^{1/2}
\left(4\int_V^{z/U}H(W)\,\frac{dW}W\right)^{1/2}.
\]
Since $R(W)=1+\log b/\log(W/b)$ decreases, \eqref{eq:v4-primes-square}
bounds the first integral by $A+0.06R(V)$, where $s=\log(W/V)$
gives $A=\int_0^\lambda(1+\log b/(\log(V/b)+s))\,ds$.
For the second put $v=z/(WU)$ and apply \eqref{eq:local-H2} to obtain
\[
 4\int_V^{z/U} H(W)\frac{dW}{W}
 \le 4\int_1^{e^\lambda} H_2(v)\frac{dv}{v}+8\xi
 \le 4\kappa_2\lambda+4(0.0231)+8\xi=B .
\]
Here $(24\sqrt z/U)\int_V^\infty W^{-3/2}dW=8\xi$,
$4\kappa_2=0.60428$ and $4(0.0231)=0.0924$.
The second term of \eqref{eq:v4-prime-block} contributes at most
\[
 4\sqrt{1.388\cdot1.001K_1F R(V)z/2}
 \int_V^{z/U}\frac{dW}{\sqrt W}
 \le8\sqrt{1.388\cdot1.001K_1F R(V)/2}\frac z{\sqrt U},
\]
using $h_V(W)\le1.388$, $H(W)\le K_1$ and $R(W)\le R(V)$.
The remaining summand of $E$ is the proper prime power bound.

By Lemma~\ref{lem:elementary-primes}, $F\le f:=4.1+0.112\ell$.
Since $Y=z/\sqrt T$,
\[
 \frac EY\le
 8\sqrt{\frac{1.388\cdot1.001\cdot0.21 f}{2}}\,
 2.28\,T^{-1/4}\sqrt{\frac{\ell+1.51}{2.6}}
 +20\sqrt{\frac{0.21\cdot0.250001}{4.49}}<3 .
\]
We used $1/\sqrt{0.1924}<2.28$, $1/U<10^{-6}$ and
$\log V\le\ell+\log(4.5)<\ell+1.51$. The square of the first term
has logarithmic derivative $0.112/f+1/(\ell+1.51)-1/2<0$
in $\ell$ for $\ell\ge15.6$. At $T=1.5\cdot10^8$ we have
$f<6.5$, $\ell<19$ and $T^{1/4}>110$, giving bounds $0.50$ and
$2.17$ for the two terms.

Put $p=\log(4t)/2$ and $C=\log(1+p/D)$. Since $2\le t\le T/3$,
we have $\log(27/2.004)\le D<\ell+1$, so $D>2.6$ and $p>1$.
The floor estimates give $\lambda-p\le-\log(1-1/T)\le2/T$.
Also $2(D+1)/T<2(\ell+2)/T<0.00048$ by decrease from $T=1.5\cdot10^8$.
Hence $\lambda D\le pD+2D/T<p(D+0.00048)<p\log(V/b)$.
As $C\ge p/(D+p)\ge1/(D+1)$, we have $2/T<0.0005C$.
With $\log b\le u+0.0015$ and $\log2<0.693148$ this gives
\[
 A\le C(u+0.002)+p,\qquad B\le0.30214u+0.562 .
\]
For the second inequality the constant is at most
$0.60428(\log2+2/T)+0.0924+8(0.0061)<0.562$.
For $D\ge5$, $C\le p/D\le(u+1.4)/10$. For $D<5$ we have
$u>\ell+\log(9/2.004)-5>12.1$. The concave function
$\log(1+(u+1.4)/5.2)$ majorizes $C$ and has value below $1.35$
and derivative $1/18.7<0.1$ at $12.1$.
This proves $C\le0.1u+0.14$ throughout.
We will prove
\begin{equation}\label{eq:AM-v4}
 \sqrt{(A+0.06R(V))B}\le R_{z,t}u+0.78 .
\end{equation}
Put $A'=A+0.06R(V)$. We have
$A\le Cu+0.5002u+0.693428$ and
$R(V)\le1+(u+0.0015)/D$. For $C\le1$ we have
$u/D<2p/D\le2(e-1)$, whence
$0.06R(V)\le0.06(1+2(e-1)+0.0015/2.6)<0.267$.
For $v>0$ the arithmetic--geometric mean inequality gives
$\sqrt{A'B}\le A'/(2v)+vB/2$. Taking $v=46083/25000=1.84332$
gives the following bounds for the coefficients of $Cu,u,1$.
\begin{align*}
 \frac1{2v}&<0.271249702<0.27125,\\
 \frac{0.5002}{2v}+\frac{0.30214v}{2}&<0.414149454<0.41415,\\
 \frac{0.693428+0.267}{2v}+\frac{0.562v}{2}&<0.778488729<0.78 .
\end{align*}
The first gap is $0.27125-1/(2v)=11/36866400$.
For $C>1$ we use $D>2.6$ to get $A'\le Cu+0.5233u+0.7535$.
Here $0.5002+0.06/2.6<0.5233$ and
$0.693428+0.06(1+0.0015/2.6)<0.7535$.
Taking $v=2.1$ instead gives
\[
 \frac{C+0.5233}{4.2}+1.05\cdot0.30214
 <0.27125 C+0.41415,\qquad
 \frac{0.7535}{4.2}+1.05\cdot0.562<0.78 .
\]
At $C=1$ the right side of the first comparison exceeds the
left by $114713/21000000$, and $1/4.2<0.27125$ compares the slopes.
Since $u>0$ and $R_{z,t}=0.41415+0.27125C$, this proves
\eqref{eq:AM-v4}.

\subsection{Large denominators without a second approximation}
\label{sec:large-q}

Keep the same reduced fraction, but reset the cutoffs in \eqref{eq:local-decomp} as follows.
\[
 z=T^3,\quad T\ge1.5\cdot10^8,\quad \ell=\log T,\quad
 T/6<q\le Q=3T^2/4,\qquad U=400T,\quad V=T .
\]
Here $D=UV=400T^2$ with real cutoffs. We assume $(a,q)=1$ and
$\|2\alpha-a/q\|_{\mathbb R/\mathbb Z}\le1/(qQ)$.

\begin{lemma}\label{lem:high-I}
With these cutoffs, $|I_1-I_2|+3\log z\le(50000\ell+50\ell^2)T^2$.
\end{lemma}
\begin{proof}
Let $\eta=\eta_2$. For odd $m\le D$ set $X=z/m$,
$a_m=\mu(m)\mathbf1_{m\le U}$ and
$b_m=-(\mu_{\le U}*\Lambda_{\le V})(m)$.
The same formulas give zero coefficients for $m>D$, and
$|b_m|\le\sum_{d\mid m}\Lambda(d)=\log m$. Put
$f_m(t)=\eta(t)(a_m\log(Xt)+b_m)/\log z$ on $[1/4,1]$
and zero elsewhere. Grouping the truncated factors in $I_2$
by their product $m$ gives
\[
 (I_1-I_2)/\log z=\sum_{m\le D,\ m\ \mathrm{odd}}F_m,\qquad
 F_m=\sum_{n\ \mathrm{odd}}f_m(n/X)e(\alpha mn).
\]
On the support $Xt\ge X/4>1$ since $X\ge T/400\ge375000$.
Hence $|a_m\log(Xt)+b_m|\le\log(Xt)+\log m=\log(zt)\le\log z$.
The multiplier of $\eta$ and its first two derivatives are
bounded in modulus by $1,4/\log z,16/\log z$, respectively. Thus
\[
 \begin{aligned}
 \|f_m\|_1&\le1,\qquad
 \|f_m'\|_1\le 8\log2+4/\log z<6,\\
 \operatorname{Var}(f_m')&\le48+
    \frac{8\|\eta'\|_1+16\|\eta\|_1}{\log z}<50 .
 \end{aligned}
\]
The last estimate uses the second derivative measure, with all
jumps included in the variation $48$ from Section~\ref{sec:v4-typeI}.
Both derivative bounds decrease with $\log z$ and are below
$5.616001$ and $49.068752$ at $3\log(1.5\cdot10^8)$.

Put $h=2/X$, $y_j=(2j+1)/X$ for $j\in\mathbb Z$ and
$d_m'=\|2\alpha m\|_{\mathbb R/\mathbb Z}$.
On $[y_j,y_j+h]$ the difference between $|f_m(y_j)|$ and the
average of $|f_m|$ is bounded in modulus by the integral of
$|f_m'|$ on that interval. Summing gives
\[
 \sum_j|f_m(y_j)|\le\frac X2\|f_m\|_1+\|f_m'\|_1
                    \le X/2+6\le0.51X .
\]
Write $\Delta_h f(y)=f(y+h)-f(y)$. Integrating $f_m'$ over the
same intervals gives $\sum_j|\Delta_h f_m(y_j)|\le\|f_m'\|_1$.
Subtracting the integrals on consecutive intervals gives
\[
 \sum_j|\Delta_h^2 f_m(y_j)|
 \le\int_0^h\sum_j
    |f_m'(y_j+h+s)-f_m'(y_j+s)|\,ds
 \le h\,\operatorname{Var}(f_m').
\]
For almost every $s$ the sample points of $f_m'$ are ordered
and avoid its jumps. Shifting the index in $F_m$ shows that each
forward difference multiplies the sum by $e(-2\alpha m)-1$.
Thus $|1-e(2\alpha m)|^j|F_m|$ is bounded by $6$ for $j=1$ and
$100/X$ for $j=2$. Since $2\sin(\pi d_m')\ge4d_m'$,
\begin{equation}\label{eq:high-I-diff}
 |F_m|\le\min\left(0.51X,\frac{1.5}{d_m'},
                           \frac{6.25}{X(d_m')^2}\right),
\end{equation}
where terms with zero denominator are omitted.

Group the odd $m\le D$ in $(jq/2,(j+1)q/2]$, $j=0,1,\ldots$.
For integers $0<|h'|\le q/2$, $(a,q)=1$ and $q\le Q$ give
$\|2\alpha h'\|_{\mathbb R/\mathbb Z}\ge1/q-|h'|/(qQ)\ge1/(2q)$.
This separates each group, including zero as an extra point in
the first. An arc of radius $v\le1/2$ containing $k+1$ such
points has $2v\ge k/(2q)$ by lifting to the line.
Thus the $k$th smallest distance in the first group is at least
$k/(4q)$. The middle bound of \eqref{eq:high-I-diff} sums to at
most $6q\sum_{k\le q}1/k\le6q(1+\log q)$.

For a nonempty group with $j\ge1$ put $X_j=2z/(jq)$.
Then $X_j/2\le X\le X_j$. Bound the closest point by $0.51X_j$,
even if its distance is zero. The $(k+1)$st smallest distance
is at least $k/(4q)$ for $k\ge1$. By the first and last bounds
in \eqref{eq:high-I-diff} the remaining terms sum to at most
\[
 \begin{aligned}
 \sum_{k\ge1}\min\left(0.51X_j,\frac{200q^2}{X_j k^2}\right)
 &\le\int_0^\infty\min\left(0.51X_j,\frac{200q^2}{X_j v^2}\right)dv\\
 &=2\sqrt{102}\,q<20.5q .
 \end{aligned}
\]
Here $200=6.25\cdot2\cdot16$, the summand is decreasing, and
$\int_0^\infty\min(a',b'/v^2)\,dv=2\sqrt{a'b'}$ for $a',b'>0$.
For $1\le j<2D/q$ sum $0.51X_j$ by the harmonic bound
and $20.5q$ over at most $2D/q$ groups. Thus
\[
 \frac{|I_1-I_2|}{\log z}
 \le6q(1+\log q)+\frac{1.02z}{q}(1+\log(2D/q))+41D .
\]
Use $q\le3T^2/4$, $\log q\le2\ell$, $z/q<6T^2$ and
$\log(2D/q)\le\ell+\log4800<\ell+9$. Dividing the right side
by $T^2$ gives at most
$4.5(1+2\ell)+6.12(10+\ell)+16400$.
Multiply by $\log z=3\ell$ and allow a further $9\ell/T^2$
for the even terms. The coefficient of $\ell$ is bounded by
$3(4.5+61.2+16400)+9/T^2<50000$, and that of $\ell^2$ by
$3(9+6.12)<50$.
\end{proof}

\begin{lemma}\label{lem:high-II}
With the same cutoffs we have
$|J(400T,T)|\le1.8\ell^{3/2}z/\sqrt T$.
\end{lemma}
\begin{proof}
Use \eqref{eq:bilinear-window} with $M=z/W$ and $V\le W\le z/U$,
so $U\le M\le T^2$. Retain $\mathcal I_M$ and
$b(m)=\sum_{d\mid m,\ d>U}\mu(d)$ as in
Lemma~\ref{lem:v4-type-bilinear} and its proof. Let $c_n=\Lambda(n)$
for odd $n$ with $\max(V,W/2)<n\le W$, including prime powers,
and $c_n=0$ otherwise.
For $\mathcal J(W)=\sum_{m\in\mathcal I_M}b(m)\sum_n c_n e(\alpha mn)$
we have $J=4\int_V^{z/U}\mathcal J(W)\,dW/W$ with zero integrand
at both endpoints. By Cauchy--Schwarz,
\[
 |\mathcal J(W)|^2\le\mathcal S_\mu(M,U)
 \sum_{m\in\mathcal I_M}\left|\sum_n c_n e(\alpha mn)\right|^2 .
\]
As $\sqrt M/U\le1/400$ and $W\ge T>10^7$,
Lemma~\ref{lem:v4-mobius-square} and \eqref{eq:dyadic-lambda-local} give
\begin{align*}
 \mathcal S_\mu(M,U)&\le M(0.203+6/400)=0.218M<0.219M,\\
 \sum_n|c_n|^2&\le(\log W)(\psi(W)-\psi(W/2))\le0.694W\log W .
\end{align*}

Split $\mathcal I_M$ into blocks of $\lceil q/k\rceil$ successive
terms, allowing a shorter last block. Use $(k,c')=(1,1.001)$
for $q\le T^{3/2}$ and $(8,1.144)$ otherwise.
For distinct $m,m'$ in a block, $m-m'=2h$ with
$0<|h|\le\lceil q/k\rceil-1<q/k$. Hence
\[
 \|\alpha(m-m')\|_{\mathbb R/\mathbb Z}
 =\|2\alpha h\|_{\mathbb R/\mathbb Z}
 \ge\frac1q-\frac{|h|}{qQ}
 \ge\frac{1-q/(kQ)}q\ge\frac1{c'q}.
\]
For $k=1$ use $q/Q\le4/(3\sqrt T)$ and
$(1-4/(3\sqrt T))^{-1}<1.001$. For $k=8$ use $q\le Q$ and
$(1-1/8)^{-1}=8/7<1.144$.

Since $\#\mathcal I_M\le M/4+1$ and $M\ge400T$, there are at most
$1+k(M/4+1)/q\le1+0.25001kM/q$ blocks. The support of $(c_n)$
lies in at most $W/2+1\le0.50001W$ consecutive integers, including
intervening even integers, since $W\ge T$. Applying
Lemma~\ref{lem:sharp-spaced} to each block with spacing $1/(c'q)$ gives
\[
 \sum_{m\in\mathcal I_M}\left|\sum_n c_n e(\alpha mn)\right|^2
 \le(1+0.25001kM/q)(0.50001W+c'q)\,0.694W\log W .
\]
On dividing the first two factors by $z=MW$, we have
\[
 \frac{0.50001}{M}+\frac{c'q}{z}
     +\frac{0.25001\cdot0.50001 k}{q}+\frac{0.25001kc'}{W}
 \le\frac{0.501}{M}+\frac{0.86}{T}+\frac{2.29}{W}.
\]
In fact, multiplying the middle two terms by $T$, the two
respective upper bounds are
\[
 \frac{1.001}{\sqrt T}+6(0.25001)(0.50001),\qquad
 1.144\frac34+\frac{8(0.25001)(0.50001)}{\sqrt T}.
\]
Both are below $0.86$ for $T\ge1.5\cdot10^8$. For the last term
use $0.25001\cdot8\cdot1.144<2.29$.

In the bound for $|\mathcal J(W)|^2$, the factors $0.219M$ and
$0.694W\log W$ supply one factor $z=MW$ and the last comparison
supplies another. Subadditivity of the square root bounds $|J|/z$ by
\[
 4\sqrt{0.219\cdot0.694}\int_T^{T^2/400}
   \sqrt{\log W}\left(\sqrt{0.86/T}
            +\sqrt{0.501W/z}+\sqrt{2.29/W}\right)\frac{dW}W .
\]
Write $W_1=T^2/400$. The interval in $\log W$ has length
$\ell-\log400>0$ and midpoint $(3\ell-\log400)/2$.
By concavity the average of $\sqrt{\log W}$ in this variable is
at most $\sqrt{1.5\ell}$. Apply this to the first summand.
For the remaining two use $\sqrt{\log W}\le\sqrt{2\ell}$ and
\[
 \sqrt{T/z}\int_T^{W_1}W^{-1/2}\,dW
 \le 2\sqrt{TW_1/z}=\frac2{\sqrt{400}},\qquad
 \sqrt T\int_T^{W_1}W^{-3/2}\,dW\le2 .
\]
Thus the integral, without its prefactor and multiplied by
$\sqrt T$, is at most
\[
 \sqrt{0.86\cdot1.5\ell}(\ell-\log400)
  +2\sqrt{2\ell}\bigl(\sqrt{0.501/400}+\sqrt{2.29}\bigr)
 \le\sqrt{0.86\cdot1.5}\,\ell^{3/2}.
\]
Indeed $2\sqrt2(\sqrt{0.501/400}+\sqrt{2.29})
<\sqrt{0.86\cdot1.5}\log400$.
Since $4\sqrt{0.219\cdot0.694\cdot0.86\cdot1.5}<1.8$, the claim follows.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:corrected-pointwise}]
For $q\le T/6$ the approximation gives
$q|\delta|\le4T/3$, hence $s\le T/6$. Suppose $s\ge670$.
With $t=2s$, $u=\log t$, $F=q/\varphi(q)$ use the cutoffs of
Lemma~\ref{lem:v4-typeI-first}. Equations
\eqref{eq:local-decomp}, \eqref{eq:v4-first-I},
\eqref{eq:v4-first-II} and \eqref{eq:AM-v4} give
\[
\frac{|S_{\eta_2}(\alpha,z)|}z
 \le \frac{(R_{z,t}u+0.78)\sqrt F+2.44}{\sqrt t}
      +\frac2t(F+1.75u+3)+\frac4{\sqrt T}.
\]
Here $d\varphi(q)=t/F$ and $t=2s\ge1340$. With $Y=z/\sqrt T$ the
remaining errors total at most $0.02Y+3Y+3\log z<4Y$ since
$3\log z<0.01Y$. As $q\le s$, Section~\ref{sec:k1minor} gives
$F\le\nu^\sharp(s)\le\nu(s)$. Use the first bound under the square
root and the second in the term with $2/t$. Substitution of $t=2s$
now gives $g_z(s)$.

For $T/6<q\le Q_z$ take $U=400T,V=T$ in \eqref{eq:local-decomp}.
Lemma~\ref{lem:high-I} includes the even indices. Adding
Lemma~\ref{lem:high-II} and dividing by $z$ gives the second
estimate since $T^2/z=z^{-1/3}$ and $T^{-1/2}=z^{-1/6}$.
\end{proof}

\section{A large sieve for the expanding arcs}
\label{app:direct-prime-sieve}

For Section~\ref{sec:k1minor} we prove the following localized
estimate, in the role of \cite[Corollary~12.2.5]{H}.

\begin{proposition}\label{prop:direct-prime-sieve}
Let $x\ge e^{70}$, $150000\le r\le 0.32x^{3/10}$ and let $(a_n)$
be absolutely summable and supported on primes exceeding $\sqrt x$.
Then, for the arcs of Section~\ref{sec:setup},
\[
 \int_{\mathfrak M_{r,x}}\left|\sum_n a_n e(n\alpha)\right|^2
         \dd\alpha
 \le \frac{\log(r+1)+2.0532}{\tfrac12\log x+0.6394}
                  \sum_n |a_n|^2.
\]
For $r\le2000000$ one may replace $2.0532$ by $1.8932$, and
by $1.7232$ if also $\log x\ge850$.
\end{proposition}

The comparison of arc integrals reduces by character orthogonality
to a comparison of sums $F_d$ for even $d$. We also need $F_1$
for the prime blocks in Appendix~\ref{app:pointwise}.

\subsection{The normalized sums}
For any positive integer $d$ and real $u>0$ put
\[
 F_d(u)=\frac d{\varphi(d)}
       \sum_{\substack{j\le u\\(j,d)=1}}\frac{\mu^2(j)}{\varphi(j)}.
\]
Grouping integers $n$ by the product of their distinct prime factors
outside $d$ gives
\[
 F_d(u)=\sum_{\substack{n\ge1\\\prod_{p\mid n,\ p\nmid d}p\le u}}\frac1n.
\]
Indeed each $p\mid d$ contributes $\sum_{a\ge0}p^{-a}=p/(p-1)$
and each specified prime outside $d$ contributes
$\sum_{a\ge1}p^{-a}=1/(p-1)$. Adding prime divisors to $d$ relaxes
the constraint, so $F_d\ge F_2$ for even $d$. Every $n\le u$ occurs,
hence $F_d(u)\ge H_{\lfloor u\rfloor}\ge\log u$ for $u>0$, where
$H_j=\sum_{i=1}^j1/i$ and $H_0=0$. For $u<1$ the sum vanishes.

Here is the elementary approximation needed only for small $d$.
Write
\[
 C=\gamma+\sum_p\frac{\log p}{p(p-1)},\qquad
 K=\prod_p\left(1+\frac{p^{1/3}+p^{2/3}}{p(p-1)}\right),
\]
\[
 c_p=\frac{p}{p-1}\frac{1+p^{-2/3}}
           {1+(p^{1/3}+p^{2/3})/(p(p-1))}.
\]
We claim that for all $u>0$
\begin{equation}\label{eq:direct-sieve-approx}
 \left|F_d(u)-\log u-C-\sum_{p\mid d}\frac{\log p}{p}\right|
 \le K u^{-1/3}\prod_{p\mid d}c_p.
\end{equation}
Write $\mu^2(n)\mathbf1_{(n,d)=1}/\varphi(n)$ as the Dirichlet
convolution of $n\mapsto1/n$ with the multiplicative function $b$
whose local polynomials are
\[
 B_p(X)=\begin{cases}
 (1+X/(p-1))(1-X/p)=1+(X-X^2)/(p(p-1)),&p\nmid d,\\
 1-X/p,&p\mid d .
 \end{cases}
\]
Indeed division by $1-X/p$ recovers the required coefficients.
Taking absolute values of the coefficients and evaluating at
$X=p^{1/3}$ gives by monotone convergence
\[
 \frac d{\varphi(d)}\sum_{j\ge1}|b(j)|j^{1/3}
   = K\prod_{p\mid d}c_p<\infty .
\]
The factors of $K$ differ from one by at most $4p^{-4/3}$.
In particular $\sum_j|b(j)|(1+\log j)<\infty$, so we may expand
$\log j=\sum_p\nu_p(j)\log p$ and interchange sums, writing
$\nu_p(j)$ for the exponent of $p$ in $j$.
Since $\sum_jb(j)=\prod_p B_p(1)=\varphi(d)/d$, isolating one
prime gives
\[
 \frac{d}{\varphi(d)}\sum_{j\ge1} b(j)\nu_p(j)
 =\frac{B_p'(1)}{B_p(1)}
 =\begin{cases}
 -1/(p(p-1)),&p\nmid d,\\
 -1/(p-1),&p\mid d.
 \end{cases}
\]
For $p\mid d$ the difference from the first expression is
$-1/p$. Thus
\[
 -\frac d{\varphi(d)}\sum_j b(j)\log j
 =\sum_p\frac{\log p}{p(p-1)}+\sum_{p\mid d}\frac{\log p}{p}.
\]

We need $|H_{\lfloor v\rfloor}-\log v-\gamma|\le v^{-1/3}$.
For $n\ge1$, telescoping and strict convexity give
\[
 0<H_n-\log n-\gamma
 =\sum_{i=n}^\infty\left(\int_i^{i+1}\frac{dt}{t}-\frac1{i+1}\right)
 <\tfrac12\sum_{i=n}^\infty(1/i-1/(i+1))=\frac1{2n}.
\]
For $n\le v<n+1$ also use $H_n=H_{n+1}-1/(n+1)$.
The error lies between $-1/(n+1)$ and $1/(2n)$, hence has
modulus $<1/v\le v^{-1/3}$. For $0<v<1$ set $s=-\log v$.
Then $|s-\gamma|e^{-s/3}\le\max(\gamma,3e^{-1-\gamma/3})<1$
by the bounds for $\gamma$ below. Finally
\[
 F_d(u)=\frac d{\varphi(d)}\sum_{j\ge1}b(j)H_{\lfloor u/j\rfloor}.
\]
Replace each harmonic sum by $\log(u/j)+\gamma$, including for
$j>u$, where $H_{\lfloor u/j\rfloor}=H_0=0$.
The two moments give the main terms and the error is at most
$u^{-1/3}(d/\varphi(d))\sum_j|b(j)|j^{1/3}$, proving
\eqref{eq:direct-sieve-approx}.

\subsection{Small moduli and the numerical inputs}
The elementary bounds used below are
\begin{equation}\label{eq:direct-sieve-constants}
 \begin{gathered}
 1.33<C<1.34,\qquad K<10,\\
 (c_2,c_3,c_5,c_7,c_{11},c_{13})
 <\tfrac1{1000}(1346,1400,1362,1312,1242,1218),
 \end{gathered}
\end{equation}
where the vector inequality is componentwise.
In particular, if $z\ge 900000 y$ and $y\ge1$, then
\begin{equation}\label{eq:direct-sieve-lower}
 F_2(z)>\log z+
 \begin{cases}
 1.53,&1\le y<25,\\
 1.627,&y\ge25.
 \end{cases}
\end{equation}
Indeed use $C+\tfrac12\log 2>1.6765$ in
\eqref{eq:direct-sieve-approx}, with $Kc_2<13.46$ and
$96^3<900000$ and $280^3<25\cdot900000$. The two lower
bounds for $F_2(z)-\log z$ follow from
$1.6765-13.46/96>1.5362$ and $1.6765-13.46/280>1.6284$.

Let $m$ run over the 32 even divisors of $30030$. Put
$\kappa_y=0.12$ for $1\le y<2$ and $\kappa_y=0.30$ for $y\ge2$.
The bounds for these moduli are
\begin{align}
 F_m(y)&\le\log y+0.38\log m+1.54 &&(y\ge25),
     \label{eq:direct-sieve-long}\\
 F_m(y)&\le\log y+0.38\log m+1.48 \notag\\
 &\quad +(0.38-\kappa_y)\max\{0,\log(300000/(my))\}
     &&(1\le y<25).\label{eq:direct-sieve-short}
\end{align}
Also $F_2(y)\le\log y+2.1$ for $y\ge1$.
For $m=2,6$ set $t_m=128$, and for the other moduli set $t_m=64$.
Writing $\bar c_p$ for the respective rational upper bounds in
\eqref{eq:direct-sieve-constants}, the 32 inequalities
\[
 1.34+\sum_{p\mid m}\frac{\log p}{p}
           +\frac{10}{t_m}\prod_{p\mid m}\bar c_p
 < 1.54+0.38\log m
\]
prove \eqref{eq:direct-sieve-long} for $y\ge t_m^3$ by
\eqref{eq:direct-sieve-approx}. Below $t_m^3$, $F_m(y)$ is
constant on each $[j,j+1)$ for integral $j\ge1$. The right side
is continuous on each such interval with slopes $1$ or
$0.62+\kappa_y$ in $\log y$, so it suffices to test the left
endpoints, using the new formulas at $2$ and $25$. The extra bound
for $F_2$ needs testing only below $25$ since $1.54+0.38\log2<2.1$.
The same tests for $m=2$ give the additional bound
\begin{equation}\label{eq:F2-local}
 F_2(y)<\log y+1.70\qquad(50000\le y\le2000001).
\end{equation}
There are $2^5$ even divisors of $30030=2\cdot3\cdot5\cdot7\cdot11\cdot13$
and $2(128^3-1)+30(64^3-1)=12\,058\,592$ pairs $(m,j)$.

\subsection{Removing large prime factors}
Since $F_d=F_{\mathrm{rad}(d)}$, first suppose $d$ squarefree and
even. For its largest prime factor $p\ge17$, split the sum
defining $F_{d/p}$ into terms with $p\nmid j$ and $j=pj'$
with $p\nmid j'$. The prefactor changes by $(p-1)/p$ and the
latter terms have the additional divisor $p-1$ in $\varphi(j)$.
Thus
\[
 F_{d/p}(y)=(1-1/p)F_d(y)+F_d(y/p)/p,
\]
so
\[
 F_d(y)-F_{d/p}(y)
   =\frac{F_d(y)-F_d(y/p)}p
   \le \frac{d}{2p\varphi(d)}
               \big(F_2(y)-F_2(y/p)\big).
\]
The inequality follows by discarding coprimality conditions other than
oddness in the sum over $y/p<j\le y$. Moreover,
\[
 \frac{d}{2p\varphi(d)}
 \le\frac1{2p}\prod_{\ell\le p,\ \ell\ {\rm prime}}\frac{\ell}{\ell-1}
 \le\frac1{34}\prod_{\ell\le17,\ \ell\ {\rm prime}}\frac{\ell}{\ell-1}
 <0.164.
\]
For consecutive primes $p,p'$ the product bound changes by the
factor $p/(p'-1)\le1$, and at $17$ equals $510510/(34\cdot92160)$.
For $1\le y<2$ the difference of the two $F_2$ values is $2$.
For $y\ge2$ it is at most $\log p+2.1$, since
$F_2(y/p)\ge\log(y/p)$ even for $y<p$. By $\log17>2.83$,
\[
 0.328<0.12\log17,\qquad
 0.164(\log p+2.1)<0.30\log p\quad(p\ge17).
\]
Thus removing the largest prime repeatedly costs at most
$\kappa_y\log p$ per step. The surviving modulus is
$m=\gcd(d,30030)$. For general even $d$, apply this to
$\operatorname{rad}(d)$ and use $\operatorname{rad}(d)/m\le d/m$
to obtain
\[
 F_d(y)\le F_m(y)+\kappa_y\log(d/m),
 \qquad m=\gcd(d,30030).
\]

We now impose the hypotheses $x\ge e^{70}$ and
$150000\le r\le 0.32x^{3/10}$ of the proposition.
Let $A=2(r+1)$, $B=\sqrt x/2$ and
$\lambda=(\log A+1.36)/(\log B+1.333)$.
Put $L=\log x\ge70$. Since $0.64+2e^{-21}<0.641$, we have
$300000<A\le0.641x^{3/10}$ and $B/A\ge e^{L/5}/1.282>900000$.
Also $0<\lambda<0.62$ because
\[
 0.62(L/2-\log2+1.333)-(0.3L+\log(0.641)+1.36)
\]
exceeds $0.18$ at $70$ and has slope $0.01$.
For even $d$ and $1\le y\le A/d$, put
$h=\log(A/y)\ge\log d\ge\log m$, where $m=\gcd(d,30030)$.
We have
$\max\{0,\log(300000/(my))\}\le h-\log m$.
The cost of removing primes together with the $\log m$ term
and the short-range correction is bounded by
\[
 0.38\log m+\kappa_y(h-\log m)
 +(0.38-\kappa_y)(h-\log m)=0.38h .
\]
The last term is nonnegative so we can include it also for $y\ge25$.
Thus \eqref{eq:direct-sieve-long} and \eqref{eq:direct-sieve-short} give
\[
 F_d(y)\le\log y+0.38h+
 \begin{cases}1.48,&y<25,\\1.54,&y\ge25.\end{cases}
\]
By \eqref{eq:direct-sieve-lower}, $z=By/A>900000y$ satisfies
\[
 \lambda F_d(z)\ge\lambda F_2(z)>
 \log y+1.36+(1-\lambda)h+\lambda\Delta,\qquad
 \Delta=\begin{cases}0.197,&y<25,\\0.294,&y\ge25.\end{cases}
\]
Indeed $\log z=\log B-h$ and
$\lambda(\log B+1.333)=\log y+h+1.36$. Since $h\ge\log2>\Delta$,
replacing $\lambda$ by $0.62$ on the right decreases it, giving
$0.38h$ and constants $1.48214>1.48$ and $1.54228>1.54$. Thus
\begin{equation}\label{eq:direct-sieve-ratio}
 F_d(y)\le\lambda F_d(By/A)\quad(0<y\le A/d,\ d\ \mathrm{even}),
\end{equation}
including $0<y<1$, where the left side vanishes.

Suppose now that $r\le2000000$. Set
$(u,v)=(1.20,0.47)$ for $L\ge70$ and allow also
$(u,v)=(1.03,0.04)$ for $L\ge850$. Then
$\lambda_u=(\log A+u)/(\log B+1.333)<v$, since $A\le4000002$.
For $1\le y\le A/d$ the same lower bound and $h>\Delta$ give
\[
 \lambda_u F_d(z)>\log y+u+(1-v)h+v\Delta .
\]
If $h\ge\log6$, then $u+(0.62-v)\log6+0.197v>1.54$ for both
choices, so this exceeds $\log y+0.38h+1.54\ge F_d(y)$.
Otherwise $d\le e^h<6$ is $2$ or $4$, hence $F_d=F_2$ and
$50000<A/6<y\le A/2\le2000001$. Now $\Delta=0.294$ and
$u+(1-v)\log2+0.294v>1.70$ in both cases. Thus \eqref{eq:F2-local}
proves \eqref{eq:direct-sieve-ratio} with $\lambda_u$ in place of
$\lambda$ also in this case.

\subsection{Passage from the quotient to arc mass}
\begin{proof}[Proof of Proposition~\ref{prop:direct-prime-sieve}]
Write $S(\alpha)=\sum_n a_n e(n\alpha)$ and
$S_\chi(\beta)=\sum_n a_n\chi(n)e(n\beta)$.
For $q\le B=\sqrt x/2$ each index in the support is a prime
larger than $\sqrt x$, hence coprime to $q$.
Character orthogonality on the units gives
\begin{equation}\label{eq:direct-sieve-expansion}
 \sum_{a\bmod q}^{*}|S(a/q+\beta)|^2
 =\sum_{\substack{q=kj\\(k,j)=1}}
   \frac{k}{\varphi(k)}\frac{\mu^2(j)}{\varphi(j)}
       \sum_{\chi\bmod k}^{\rm prim}|S_\chi(\beta)|^2.
\end{equation}
Indeed, use the expansion of Section~\ref{sec:gauss} with $v=1$
and denote the Gauss sum modulo $q$ by $\tau_q$. Absolute convergence
permits summation over $n$. Parseval on the units assigns to each
character $\chi$ the factor $|\tau_q(\overline\chi)|^2/\varphi(q)$.
By the Chinese remainder theorem, taking the least exponent through
which $\chi$ factors at each prime gives the unique inducing primitive
character $\chi^*$ of conductor $k\mid q$. On our support
$S_\chi=S_{\chi^*}$, and for $j=q/k$ Section~\ref{sec:gauss} gives
$\tau_q(\chi)=\mu(j)\chi^*(j)\tau_k(\chi^*)$.

The finite Parseval argument in Section~\ref{sec:direct-explicit}
gives $|\tau_k(\chi^*)|^2=k$, including $k=1$ with Gauss sum $1$.
Now $(k,j)>1$ forces $\chi^*(j)=0$, and otherwise
$\varphi(q)=\varphi(k)\varphi(j)$. This gives
\eqref{eq:direct-sieve-expansion}.

For $0<R\le B$ integrate \eqref{eq:direct-sieve-expansion} over
$\mathfrak M_{R/2,x}$. To check disjointness it suffices by nesting
to take $R=B$. Odd $q\le B/2$ have half-width $1/(2Bq)$ and
even $q\le B$ have half-width $1/(Bq)$. Multiplying the sum of
two half-widths by $qq'$ gives at most $1/2$, $1$ or $2$ for
odd, mixed or even pairs, respectively. Distinct reduced centers
are separated modulo one by at least $1/(qq')$, and for even pairs
by $2/(qq')$, since $aq'-a'q$ remains even modulo $qq'$.
Thus arcs meet at most at their endpoints. Translation gives
$d\alpha=d\beta$, including at zero by periodicity.

Put $d_k=\operatorname{lcm}(2,k)$ and $v(\beta)=\max(1,x|\beta|/4)$.
Writing $b_q=q/\gcd(q,2)$, the conditions $b_q\le R/2$ and
$b_qx|\beta|<2R$ combine to give $b_q\le R/(2v(\beta))$
up to the finitely many width endpoints. When $x|\beta|<4$,
equality in the denominator cutoff must be retained throughout.
If $k$ is even then $(j,k)=1$ requires $j$ odd and the cutoff is
$j\le R/(k v(\beta))$. The coefficient sum over $j$ in
\eqref{eq:direct-sieve-expansion} is therefore $F_k(R/(k v(\beta)))$.
If $k$ is odd, only squarefree complementary factors contribute,
so we may pair $q=kj$ and $q=2kj$ for odd $j$ coprime to $k$.
They have the same half-width and common cutoff
$j\le R/(2k v(\beta))$. As $\mu^2(2j)=\mu^2(j)$ and
$\varphi(2j)=\varphi(j)$, the two contributions are equal.
Their sum replaces $k/\varphi(k)$ by
$2k/\varphi(2k)=d_k/\varphi(d_k)$ and the coprimality condition
is now $(j,d_k)=1$. Thus in both cases
\[
 \int_{\mathfrak M_{R/2,x}}|S(\alpha)|^2\dd\alpha
 =\sum_{k\le B}\sum_{\chi\bmod k}^{\rm prim}
   \int_{\mathbb R}|S_\chi(\beta)|^2
           F_{d_k}\left(\frac{R}{d_k v(\beta)}\right)\dd\beta .
\]
The sum over $k$ is finite and each integrand vanishes for
$d_kv(\beta)>R$. Use \eqref{eq:direct-sieve-ratio} pointwise
at $y=A/(d_kv(\beta))\le A/d_k$. Since $By/A=B/(d_kv(\beta))$,
the integral for $A$ is at most $\lambda$ times that for $B$.
The original arcs lie in $\mathfrak M_{A/2,x}$ since $A/2=r+1$,
and Parseval bounds the integral for $B$ by $\sum_n|a_n|^2$. Finally
\[
 \lambda=\frac{\log(r+1)+\log2+1.36}{\tfrac12\log x+1.333-\log2}
 \le\frac{\log(r+1)+2.0532}{\tfrac12\log x+0.6394}.
\]
For $r\le2000000$ the argument applies to $\lambda_u$ above.
The asserted constants follow from $\log2+1.20<1.8932$ and
$\log2+1.03<1.7232$.
\end{proof}

\subsection{Integer certificate for the elementary bounds}
In the embedded \texttt{sieve.py}, with $M=10^{14}$ we have
$\mathtt L[n]/M\le\log n$ for $1\le n\le128^3$ and the error is less
than $1/50000$ up to $n=10000$. Indeed expand
$\log(i/(i-1))$ as twice the inverse hyperbolic tangent at
$z=1/(2i-1)$. After the terms of degrees $1,3,5,7$ the omitted
positive sum is at most $2z^9/(9(1-z^2))\le z^9/4$ for $i\ge2$.
Bounding the sum from $i=3$ onwards by the integral from $2$ to
infinity, and allowing four downward roundings per increment, gives
\[
 \tfrac14(3^{-9}+3^{-8}/16)+40000/M<1/50000.
\]
For $10000<n\le128^3$ the lower bound follows inductively from
$2\lfloor n/2\rfloor\le n$. No upper bound from this recursion
is needed. The array $\mathtt{phi}$ is the
totient sieve and $\mathtt{w}$ marks squarefree integers. At
$i\ge2$ the unchanged value $\mathtt{phi}[i]=i$ identifies a
prime because every composite already has a smaller prime divisor.

Put $\mathtt h=\sum_{i=1}^{10000}\lfloor M/i\rfloor-\mathtt L[10000]$.
Downward rounding of the harmonic sum costs at most $10000/M$.
The bound for $H_n-\log n-\gamma$ at $n=10000$ gives
\[
 \frac{\mathtt h}{M}-\frac1{50000}-\frac1{20000}
 <\gamma<
 \frac{\mathtt h}{M}+\frac{10000}{M}.
\]
Thus the asserted bounds on $\mathtt h$ imply $0.5771<\gamma<0.5773$.
The prime loop gives $\mathtt S/M$ below the partial sum of
$(\log p)/(p(p-1))$ through $4096$ by less than $1/50000+4096/M$,
since $\sum_{n\ge2}1/(n(n-1))=1$. For $p>4096$ use
$1/(p(p-1))\le(1+1/4096)/p^2$ and sum over all integers.
Integral comparison bounds the omitted part by
$(1+1/4096)(1+\log4096)/4096<0.0024$.
Together with $0.754<\mathtt S/M<0.756$ this gives $1.33<C<1.34$.

The rational numbers $v,u$ satisfy $v<p^{1/3}\le u$ by their
construction. The loop uses $u$ in the numerator and $v$ in the
denominator of the bound on $c_p$, with $p^{-2/3}=p^{1/3}/p$.
For the partial product $\mathtt K/M$ the program uses $u$ and
rounds up after multiplication. The omitted part of $\log K$ is
bounded by integrating $(1+1/4096)(t^{-5/3}+t^{-4/3})$ from $4096$
to infinity, giving
\[
 (1+1/4096)\left(3/16+3/(2\cdot16^2)\right)<1/5 .
\]
Hence $K<8e^{1/5}<10$. For comparison, the integer computations give
\[
 \mathtt h/M=0.57727821128614,\qquad
 \mathtt S/M=0.75511503717403,\qquad
 \mathtt K/M=7.94037046017753 .
\]

In the last loop, the comparison for $y\ge t_m^3$ uses upper bounds
$(\mathtt L[p]+M/50000)/M$ for $\log p$ on the left and the lower
bound $\mathtt L[m]/M$ for $\log m$ on the right.
In the finite ranges, $\mathtt Z/M$ bounds the unnormalized sum
from above by rounding every included reciprocal upwards. Thus
$m\mathtt Z/(M\varphi(m))$ bounds $F_m(j)$ from above.
The right sides use lower bounds for all logarithms, in particular
$\mathtt L[\lfloor300000/(mj)\rfloor]/M$ for the positive part,
with $\mathtt L[0]=0$ when $mj>300000$.
For $1\le300000/(mj)<2$ the table gives $\mathtt L[1]=0$.
In all cases the index is at most $150000$ because $m\ge2$.
Multiplying by $100M\varphi(m)$ gives the integer comparisons.
The arrays store values at most $M\log(128^3)$ and $128^3$,
respectively, within unsigned $64$- and $32$-bit ranges. Intermediate
calculations use arbitrary-precision integers or exact fractions.
For \eqref{eq:F2-local}, after updating $Z$ for $m=2$, we check
$100(2Z-\mathtt L[j])<170M$ at all $1\,950\,002$ integers
$50000\le j\le2000001$ in the same loop. The largest value of
$(2Z-\mathtt L[j])/M$ is $1.67974853469876$ at $j=50767$.
The program checks both the number of moduli and the number of pairs.

\section*{Acknowledgements}

This work is supported by the National Natural Science Foundation of China
(Grant Nos.\ 12571002, 12501007 and 12526407), Young Elite Scientists
Sponsorship Program by Henan Association for Science and Technology
(Grant No.\ 2026HYTP001), High-level Talent Research Start-up Project
Funding of Henan Academy of Sciences (Grant Nos.\ 241819033, 252019083 and
242019104) and High-level Achievement Award and Cultivation Project Funding
of Henan Academy of Sciences (Grant Nos.\ 20262319007, 20262319001 and
20262319003).
\subsection*{Declarations}

ChatGPT 6.3 was used to polish the presentation and check the errors.

\phantomsection

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\small
\textbf{Tianze Wang}\quad
\href{mailto:wtz@ncwu.edu.cn}{\texttt{wtz@ncwu.edu.cn}}\\
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.\ R.\ China\\
School of Mathematics and Statistics, North China University of Water Resources and Electric Power,\\
Zhengzhou 450046, Henan, P.\ R.\ China\\
\textbf{Xiaodong Zhao}\quad
\href{mailto:\authormail}{\texttt{\authormail}}\\
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.\ R.\ China
\end{minipage}

\addcontentsline{toc}{section}{References}
\begingroup
\small
\begin{thebibliography}{DERZ97}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}
\setlength{\parskip}{0pt}
\raggedright

\bibitem[Bor56]{Bor}
K.~G.~Borozdkin, \emph{On I.~M.~Vinogradov's constant} (in Russian),
in \emph{Proc. Third All-Union Mathematical Congress}, vol.~1,
Moscow, 1956, p.~3.

\bibitem[BKLNW21]{BKLNW}
S.~Broadbent, H.~Kadiri, A.~Lumley, N.~Ng and K.~Wilk,
\href{https://doi.org/10.1090/mcom/3643}{\emph{Sharper bounds for the
Chebyshev function $\theta(x)$}}, Math. Comp. \textbf{90} (2021),
2281--2315. We cite \href{https://arxiv.org/abs/2002.11068v2}{arXiv:2002.11068v2}.
\bibitem[CW89]{CW89}
J.~R.~Chen and T.~Z.~Wang,
\href{https://doi.org/10.12386/A1989sxxb0075}{\emph{On the Goldbach problem}}
(in Chinese), Acta Math. Sinica \textbf{32} (1989), no.~5, 702--718.

\bibitem[CW91]{CW91}
J.~R.~Chen and T.~Z.~Wang,
\href{https://doi.org/10.12386/A1991sxxb0018}{\emph{A note on the Goldbach problem}}
(in Chinese), Acta Math. Sinica \textbf{34} (1991), no.~1, 143--144.
\bibitem[CW96]{CW96}
J.~R.~Chen and T.~Z.~Wang,
\href{https://doi.org/10.12386/A1996sxxb0030}{\emph{On the odd Goldbach problem}}
(in Chinese), Acta Math. Sinica \textbf{39} (1996), no.~2, 169--174.

\bibitem[DERZ97]{DERZ}
J.-M.~Deshouillers, G.~Effinger, H.~te Riele and D.~Zinoviev,
\href{https://doi.org/10.1090/S1079-6762-97-00031-0}{\emph{A complete
Vinogradov 3-primes theorem under the Riemann hypothesis}},
Electron. Res. Announc. Amer. Math. Soc. \textbf{3} (1997), 99--104.

\bibitem[Gol42]{Goldbach}
C.~Goldbach, Letter to L.~Euler, 7 June 1742, no.~51 in
\href{https://link.springer.com/book/9783034808927}{\emph{Correspondence of
Leonhard Euler with Christian Goldbach}}, vol.~1,
M.~Mattm\"uller and F.~Lemmermeyer (eds.), Birkh\"auser, Basel, 2015.

\bibitem[HL23]{HL}
G.~H.~Hardy and J.~E.~Littlewood,
\href{https://doi.org/10.1007/BF02403921}{\emph{Some problems of
\lq Partitio numerorum\rq. III. On the expression of a number as a sum of
primes}}, Acta Math. \textbf{44} (1923), 1--70.

\bibitem[Hel13]{Hmin}
H.~A.~Helfgott, \emph{Minor arcs for Goldbach's problem},
preprint (2013), \href{https://arxiv.org/abs/1205.5252v4}{arXiv:1205.5252v4}.

\bibitem[Hel14a]{Hmaj}
H.~A.~Helfgott, \emph{Major arcs for Goldbach's problem},
preprint (2014), \href{https://arxiv.org/abs/1305.2897v4}{arXiv:1305.2897v4}.

\bibitem[Hel14b]{Hproof}
H.~A.~Helfgott, \emph{The ternary Goldbach conjecture is true},
preprint (2013, revised 2014),
\href{https://arxiv.org/abs/1312.7748v2}{arXiv:1312.7748v2}.

\bibitem[Hel15]{H}
H.~A.~Helfgott, \emph{The ternary Goldbach problem},
manuscript (27 January 2015),
\href{https://arxiv.org/abs/1501.05438v2}{arXiv:1501.05438v2}.

\bibitem[HP13]{HP}
H.~A.~Helfgott and D.~J.~Platt,
\href{https://doi.org/10.1080/10586458.2013.831742}{\emph{Numerical
verification of the ternary Goldbach conjecture up to
$8.875\cdot10^{30}$}}, Exp. Math. \textbf{22} (2013), 406--409.
See also \href{https://arxiv.org/abs/1305.3062v2}{arXiv:1305.3062v2},
Theorem~4.1.

\bibitem[Hub26]{Hub}
S.~Hubbard,
\href{https://hexagonmath.org/pdf/2612.02416v2}{\emph{On the proof of
Theorem 1.1 of Helfgott's Major arcs for Goldbach's problem}},
Hexagon preprint 2612.02416v2 (15 December 2026).

\bibitem[LW02]{LW}
M.~C.~Liu and T.~Z.~Wang,
\href{https://doi.org/10.4064/aa105-2-3}{\emph{On the Vinogradov
bound in the three primes Goldbach conjecture}},
Acta Arith. \textbf{105} (2002), 133--175.

\bibitem[MV73]{MVlarge}
H.~L.~Montgomery and R.~C.~Vaughan,
\href{https://doi.org/10.1112/S0025579300004708}{\emph{The large sieve}},
Mathematika \textbf{20} (1973), 119--134.

\bibitem[MV74]{MVhilbert}
H.~L.~Montgomery and R.~C.~Vaughan,
\href{https://doi.org/10.1112/jlms/s2-8.1.73}{\emph{Hilbert's inequality}},
J. London Math. Soc. (2) \textbf{8} (1974), 73--82.

\bibitem[Pla16]{P}
D.~J.~Platt,
\href{https://doi.org/10.1090/mcom/3077}{\emph{Numerical computations
concerning the GRH}}, Math. Comp. \textbf{85} (2016), 3009--3027.

\bibitem[PT21]{PT}
D.~J.~Platt and T.~S.~Trudgian,
\href{https://doi.org/10.1112/blms.12460}{\emph{The Riemann hypothesis
is true up to $3\cdot10^{12}$}}, Bull. Lond. Math. Soc.
\textbf{53} (2021), 792--797.
See also \href{https://arxiv.org/abs/2004.09765}{arXiv:2004.09765}.

\bibitem[Pre84]{Pre}
E.~Preissmann, \href{https://doi.org/10.5169/seals-53823}{\emph{Sur une
in\'egalit\'e de Montgomery--Vaughan}}, Enseign. Math. (2)
\textbf{30} (1984), 95--113.
\bibitem[RZ26]{RZ}
O.~Ramar\'e and S.~Zuniga Alterman,
\href{https://doi.org/10.7169/facm/250121-19-5}{\emph{From explicit
estimates for the primes to explicit estimates for the M\"obius
function~II}}, Funct. Approx. Comment. Math. \textbf{74} (2026),
no.~2, 193--211. We use Corollary~1.2 of
\href{https://arxiv.org/abs/2408.05969v2}{arXiv:2408.05969v2} (2024).

\bibitem[RH26]{Reams}
C.~Reams and H.~A.~Helfgott,
\href{https://github.com/calr3/ternary-goldbach}{\emph{Ternary Goldbach in Lean~4}},
software project (2026), \href{https://github.com/calr3/ternary-goldbach/commit/393d56d4bc4502a2e613e06cf8e13cc28d2a819c}{revision \texttt{393d56d4bc45}}.
See \href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/HYPOTHESES.md}{\texttt{HYPOTHESES.md}}
(findings 1 and 3), \href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/README.md}{\texttt{README.md}},
\href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/TernaryGoldbach/Statement.lean\#L49-L69}{\texttt{Statement.lean}, lines~49--69},
and the files in \texttt{TernaryGoldbach/Helfgott/},
\href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/TernaryGoldbach/Helfgott/Defs.lean\#L24-L84}{\texttt{Defs.lean}, lines~24--50 and~72--84},
\href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/TernaryGoldbach/Helfgott/Inputs.lean\#L115-L117}{\texttt{Inputs.lean}, lines~115--117},
and \href{https://github.com/calr3/ternary-goldbach/blob/393d56d4bc4502a2e613e06cf8e13cc28d2a819c/TernaryGoldbach/Helfgott/Main.lean\#L26-L27}{\texttt{Main.lean}, lines~26--27}.

\bibitem[Sao98]{Saouter}
Y.~Saouter,
\href{https://doi.org/10.1090/S0025-5718-98-00928-4}{\emph{Checking the odd
Goldbach conjecture up to $10^{20}$}}, Math. Comp. \textbf{67} (1998),
no.~222, 863--866.

\bibitem[Sel47]{Selberg}
A.~Selberg, \emph{On an elementary method in the theory of primes},
Kgl. Norske Vid. Selsk. Forh. \textbf{19} (1947), no.~18, 64--67.

\bibitem[Vau80]{Vau}
R.~C.~Vaughan,
\href{https://doi.org/10.4064/aa-37-1-111-115}{\emph{An elementary
method in prime number theory}}, Acta Arith. \textbf{37} (1980), 111--115.

\bibitem[Vin37a]{VinNote}
I.~M.~Vinogradov, \emph{Representation of an odd number as a sum of
three primes}, Dokl. Akad. Nauk SSSR \textbf{15} (1937), nos.~6--7,
291--294.

\bibitem[Vin37b]{Vin}
I.~Vinogradow,
\href{https://www.mathnet.ru/eng/sm5565}{\emph{Some theorems concerning
the theory of primes}}, Rec. Math. [Mat. Sbornik] N.S.
\textbf{2(44)} (1937), no.~2, 179--195.

\bibitem[Yan23]{Yangjit}
W.~Yangjit,
\href{https://doi.org/10.1090/bproc/199}{\emph{On the
Montgomery--Vaughan weighted generalization of Hilbert's inequality}},
Proc. Amer. Math. Soc. Ser. B \textbf{10} (2023), 439--454.
\end{thebibliography}
\endgroup
\end{document}